\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Zeros and prescribed values of zeta sums in vertical intervals}
\newcommand{\TitleLines}{Zeros and prescribed values of zeta sums\\[.12em]in vertical intervals}
\newcommand{\ShortTitle}{Zeros and prescribed values of zeta sums}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\usepackage{tikz}
\newcommand{\dd}{\,d}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\half}{\tfrac12}
\newcommand{\cA}{\mathcal A}

\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cK}{\mathcal K}
\newcommand{\cP}{\mathcal P}

\newcommand{\cR}{\mathcal R}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\Lp}{\log^+}
\newcommand{\wt}{\widetilde}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\Xt}{X^{1-\eta}}
\newcommand{\ET}{\EE_{\T}}
\newcommand{\PT}{\PP_{\T}}
\newcommand{\Et}{\EE_t}
\newcommand{\Prt}{\PP_t}

\newcommand{\Xrel}{Y_\dagger}
\newcommand{\sg}{\operatorname{sgn}}
\newcommand{\Arg}{\operatorname{Arg}}

\newcommand{\cV}{\mathcal V}
\newcommand{\Ve}{V_0}
\newcommand{\gcost}{J_s(w)}

\begin{document}
\frontmatterRMF
\begin{abstract}
Consider the points where $\sum_{n\le X}n^{-z}=w$ to the right of
a fixed $s\in(1/2,1)$. How many can lie in one vertical interval
of length $Y$? Write $L=\log X$, $Y_*=X^{2-2s}/L^2$ and $y=Y/Y_*$
for fixed $w$. As $X,Y$ tend to infinity, the maximum over the
position of the interval is asymptotic to $YL/(2\pi)$ if $y\to0$
and is $o(YL)$ if $y\to\infty$.

For $w\ne0$ we obtain the order of the maximum at every length.
For $y\ge2$ it is
\[
                 Y\big(1+L y^{-2/3}(\log y)^{1/3}\big).
\]
The density given by the random Euler product holds uniformly
in the position of the interval precisely when
$y/(L^{3/2}\sqrt{\log L})\to\infty$.
This threshold also holds for an absolute error uniform over
the plane. The factor $(\log y)^{1/3}$ comes from passages
near $w$ at different speeds.

At zero the order above the first threshold is governed by
the depth and duration of unusually small values of the product.
We determine it up to constant factors for
$H=\log y\to\infty$ with $H\log H\le c_s L$, for some $c_s>0$.
For moving targets we give a logarithmic estimate involving
the two real coordinates of the logarithm of the product.
We find the asymptotic density as $w$ tends to zero or
infinity, and in a range of such targets the length required
for uniform relative error. We treat also the coefficients
of $\zeta^\alpha$ for fixed $\alpha>0$.

For the full zeta function we obtain a relative asymptotic
for the number of solutions of $\zeta(z)=w$ when
$|\log|w||\to\infty$ and $|\log|w||=o((\log Y)^{1-s}/\log\log Y)$.
This holds, for example, in every interval $(U,U+Y]$ with
$U^{2(1-s)/3+\epsilon}\le Y\le U$ for fixed $\epsilon>0$.
We locate the neighbouring solutions to second order.
\end{abstract}
\begingroup\small\linespread{.95}\selectfont
\tableofcontents
\endgroup
\section{Two lengths for points of a nonzero value}\label{sec:question}

At a fixed distance to the right of the critical line, zeros of
a long partial sum of the Riemann zeta function are rare in
vertical mean. Yet an interval can be so rich in these zeros
that, to first order, it contains the usual count for \emph{all}
real parts. How long can such an interval be? If we ask where
the sum takes the value $2$, say, instead of where it vanishes,
how long must we wait before \emph{every} interval has the usual
density of these points?

For example, take the line $\Re z=3/4$, put $L=\log X$ and
consider
\[
                  1+2^{-z}+\cdots+\lfloor X\rfloor^{-z}=2.
\]
There are two lengths to distinguish, up to constant factors,
\[
               \frac{\sqrt X}{L^2}
          \qquad\text{and}\qquad
               \sqrt{\frac{X\log L}{L}} .
\]
If $Y$ divided by the first length tends to zero, we can
place nearly $YL/(2\pi)$ solutions to the right of the line
in an interval of length $Y$. If $Y$ divided by the second
tends to infinity, we get the same positive density per unit
length in every interval. Between these lengths we will
count the extra solutions made possible by choosing the origin. Almost all
of the extra solutions we construct have real part within
$O(1/L)$ of the line.

\subsection{The sums and the maximum}
Fix $\alpha>0$, $1/2<s<1$ and $0<b\le\infty$. Write $d_\alpha(n)$
for the coefficients of $\zeta^\alpha$, defined multiplicatively by
\[
             \sum_{j\ge0}d_\alpha(p^j)u^j=(1-u)^{-\alpha}.
\]
In particular $d_1(n)=1$. We consider
\[
 P_{X,f}(z)=\sum_{n\le X} d_\alpha(n) f(n)n^{-z},
 \qquad P_X=P_{X,1},
\]
where $f$ is completely multiplicative and $|f(n)|=1$. With
multiplicities, let
\begin{align*}
 n_f(w;U,Y)&=\#\{z:P_{X,f}(z)=w,\ s\le\Re z\le s+b,\
                                U<\Im z\le U+Y\},\\
 Z(w;Y)&=\sup_{U\in\R} n_1(w;U,Y).
\end{align*}
The parameters $X,s,b,\alpha$ are suppressed. When $b=\infty$
there is no upper restriction on the real part.
Unless specified otherwise, both $X$ and $Y$ tend to infinity.
All logarithms are natural. Use the parameters
\begin{equation}\label{eq:parameters}
 M=\max(1,|w|),\qquad L=\log X,\qquad
 Y_*=\frac{X^{2-2s}}{M^2 L^2},\qquad y=\frac{Y}{Y_*},
 \qquad Y_{**}=Y_*L^{3/2}\sqrt{\log L}.
\end{equation}
We include $M$ in the lengths from now on. For fixed $w$ this
only changes the convention of the abstract by a fixed factor.

To specify the ordinary density, let $U_p$ be independent uniform
variables on the unit circle, extended completely multiplicatively
to $U_n$. We use the holomorphic product
\begin{equation}\label{eq:steinhaus}
 G(z)=\prod_p (1-U_p p^{-z})^{-\alpha},\qquad \Re z>1/2,
\end{equation}
with logarithms defined by their series. Its law is stationary under
vertical translation. Put
\[
 \cD_b(w)=\EE\#\{z:G(z)=w,\ s\le\Re z\le s+b,\ 0<\Im z\le1\}.
\]
This is positive and finite for $w\ne0$. We use $A\asymp B$
for bounds in both directions by positive constant multiples,
and $A\sim B$ for a ratio tending to one.

\begin{thm}[Nonzero values]\label{thm:nonzero}
Let $0<r_0<r_1<\infty$. Uniformly for $r_0\le|w|\le r_1$,
\begin{equation}\label{eq:nonzero}
             Z(w;Y)\asymp Y\left(1+
             L\,\frac{(1+\Lp y)^{1/3}}{(1+y)^{2/3}}\right),
       \qquad \Lp y=\max(0,\log y).
\end{equation}
The upper bound holds for every $f$ and every origin.
If $y\to0$, then $Z(w;Y)\sim YL/(2\pi)$.
The following conditions are equivalent for any sequence of
such targets.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Y/Y_{**}\to\infty$.
\item $\displaystyle\sup_{f,U}|n_f(w;U,Y)/Y-\cD_b(w)|\to0$.
\item $Z(w;Y)/Y-\cD_b(w)\to0$.
\end{enumerate}
More precisely, if $y\to\infty$ and $Y/Y_{**}$ stays bounded,
\begin{equation}\label{eq:excess}
       Z(w;Y)/Y-\cD_b(w)\asymp L y^{-2/3}(\log y)^{1/3}.
\end{equation}
The constants may depend on $s,b,\alpha,r_0,r_1$ and, in
\eqref{eq:excess}, on the bound for $Y/Y_{**}$.
\end{thm}

The second length also gives the threshold for an absolute
error uniform over the whole plane. Here the natural comparison
uses a common length for all targets.
\begin{thm}[Uniformity in the target]\label{thm:absolute}
Put
\[
              Y_0=\frac{X^{2-2s}}{L^2},\qquad
              Y_{00}=Y_0 L^{3/2}\sqrt{\log L}.
\]
Then
\begin{equation}\label{eq:absolute}
 \sup_{w\in\C,\,f,U}
 \left|n_f(w;U,Y)/Y-\cD_b(w)\right|\to0
              \quad\Longleftrightarrow\quad Y/Y_{00}\to\infty .
\end{equation}
If $y_0=Y/Y_0\to\infty$ with $Y/Y_{00}$ bounded, the
supremum in \eqref{eq:absolute} has order
$L y_0^{-2/3}(\log y_0)^{1/3}$.
\end{thm}

For finite $b$ the density is continuous on $\C$. It vanishes
at zero and tends to zero at infinity. This is why a relative
error will lead to a different question in
Section~\ref{sec:moving}.
For the half-strip one must retain the current target in the
density. In Section~\ref{sec:one} we show that
\begin{equation}\label{eq:jump}
      \lim_{\substack{w\to1\\w\ne1}}\cD_\infty(w)
                  =\cD_\infty(1)+\frac{\log 2}{2\pi}.
\end{equation}
The missing points recede to the right as $w$ approaches 1.

Two features of the quantifiers matter. We can take the
origins in all our lower bounds arbitrarily large, with no
bound on how far one has to go. Also, the uniformity in $f$
in the upper estimates allows us to choose all the prime
phases in response to $X,w,Y$. The phases in a construction
will be common to the whole interval.

\section{The first transition and the two outer ranges}
\label{sec:extremes}

Here we allow the target to move to zero or infinity. Assume
\begin{equation}\label{eq:target}
               \frac{\log M}{L}\longrightarrow a,\qquad
               0\le a<1-s,\qquad d_0=2(1-s-a).
\end{equation}
Thus $Y_*=X^{d_0+o(1)}$ with $0<d_0<1$. The first length works
throughout this range. Write $F=2\pi Z(w;Y)/(YL)$.

\begin{thm}[The first transition]\label{thm:first}
Under \eqref{eq:target},
\[
 \begin{array}{c|c}
     \text{range} & \text{conclusion}\\ \hline
     y\to0 & F\to1\\
     y=O(1) & \liminf F>0\\
     y\to\infty & F\to0 .
 \end{array}
\]
In fact $\limsup F\le1$ for arbitrary targets, with no condition
on the two lengths other than $X,Y\to\infty$. All upper estimates
hold also with arbitrary phases.

When $y\to0$ we can retain $(1-o(1))YL/(2\pi)$ simple points
strictly inside the strip with local spacing $2\pi\ii/L$. If
$\log Y/L\to d<d_0$, we can arrange that their real parts tend
uniformly to any prescribed
\[
                s<\sigma_*<\min(s+b,1-a-d/2).
\]
\end{thm}

We use the following meaning of local spacing. Around each retained
point translate that point to zero and multiply the differences by
$L$. For every fixed positive integer $m$ and $\eps\in(0,1)$,
the disc of radius $(2m+1)\pi$ then contains just one simple
point within $\eps$ of each $2\pi\ii j$, $|j|\le m$, and no other
point. The assertion is for all sufficiently large $X$ depending
on $m,\eps$. The neighbours need not themselves be retained.
The same convention applies below.

There is a range where saturation continues for a fixed positive
ratio $Y/Y_*$. We state exactly what we use about short intervals
of primes, so that stronger information on primes can be used
independently of the counting argument.

\begin{thm}[Saturation at a fixed fraction]\label{thm:plateau}
Suppose \eqref{eq:target} holds. Suppose also that for some
$0<\theta<1-d_0$ and $\kappa>0$, for all but $o(X)$ integers
$n\in[X/2,X]$,
\begin{equation}\label{eq:primecondition}
   \pi(n+\lfloor X^\theta\rfloor)-\pi(n)\ge\kappa X^\theta/L.
\end{equation}
There is a constant $c>0$ such that $F\to1$ for $Y\le cY_*$.
The conclusion on simple points with local spacing still holds.
\end{thm}

Guth and Maynard's almost-all result gives
\eqref{eq:primecondition} for our purpose when $s+a>17/30$.
Using the lower bounds stated in two preprints of R.~Li
extends this to $s+a>45/86$ and $s+a>25/48$, respectively. We give the precise dependence
on the preprint statements in Section~\ref{sec:shortprimes}.
Under the Riemann hypothesis one can use Theorem~\ref{thm:plateau}
for every $s>1/2$. None of these short-interval lower bounds
is needed for the other theorems.

\subsection{The depth that can be used at zero}
Suppose $y\to\infty$ and set
\begin{equation}\label{eq:scales}
           H=\log y,\qquad B=H\log H,\qquad R=\log B,\qquad
           V=B^{1-s}/R .
\end{equation}
Consider the part of $-\log|G(s)|$ which is linear in the prime
phases. Its logarithmic moment generating function is
\[
 \Phi(u)=\sum_p\log I_0(\alpha u p^{-s}),\qquad
 I_0(v)=\frac1{2\pi}\int_{-\pi}^{\pi}\exp(v\cos\vartheta)\dd\vartheta .
\]
A value of the linear part reached at exponential cost $H$ is
specified by
\begin{equation}\label{eq:k}
             k\Phi'(k)-\Phi(k)=H,\qquad \tau=\Phi'(k),\qquad k>0 .
\end{equation}
The solution is unique. Section~\ref{sec:saddle} gives
\begin{equation}\label{eq:tauscale}
 \tau\sim \alpha(1-s)^{-(1-s)}(C_s/s)^s V,\qquad
 C_s=\int_0^\infty\log I_0(v^{-s})\dd v .
\end{equation}
In the following result $\tau$ must be evaluated by \eqref{eq:k}.
The equivalent alone would miss the effect of the duration
of a small value.

\begin{thm}[Small and large targets]\label{thm:outer}
Assume \eqref{eq:target} and $H\to\infty$. There are constants
$c>0$ and $C>1$ such that, when $B\le cL$,
\begin{align}
  |w|\le C^{-1}\e^{-\tau}\quad &\Longrightarrow\quad
         Z(w;Y)\asymp Y_* L\,\frac{\e^{2\tau}}{R\sqrt V},
                                                    \label{eq:zero}\\
  |w|\ge C\e^\tau\quad &\Longrightarrow\quad
         Z(w;Y)\asymp Y_* L\,R^{2\alpha}.          \label{eq:large}
\end{align}
If $a>0$, the conclusion $Z(w;Y)\asymp Y_*L\,R^{2\alpha}$
already holds for $H\le cL$, with a possibly smaller $c$.
All constants may depend on $s,\alpha,b,a$.
The upper bounds hold for every $f$. The lower bounds can be
obtained with simple points of real part $s+O(1/L)$ strictly
inside the strip.
\end{thm}

For $w=0$ the density of points of the limiting product is zero.
The factor $\exp(2\tau)$ in \eqref{eq:zero} measures how many
more ordinates can be used by working where the product is small.
Only a time of order $1/(R\sqrt V)$ can be used near each such
ordinate. For \eqref{eq:large}, the size of the target itself
determines how much cancellation is needed. We can then use
small primes to increase the contribution from large indices.
Between these ranges we will have to account for the
probability of coming close to the specific value $w$,
including its argument.

\section{The cost of reaching a moving value}\label{sec:moving}

A small nonzero target can give points by two quite different
means. Near a deep minimum of the modulus, the product may be
small enough to let the last primes decide the count. It may
also come much closer to the target itself than to zero.
The second possibility depends on an angle. We introduce a
cost for it that will occur both in vertical mean and in the
maximum over intervals.

\subsection{The two real coordinates of the logarithm}
Put $g=\log G$, with the branch in \eqref{eq:steinhaus}. For
$1/2<\sigma<1$ and $z,\lambda\in\C$ write
\begin{equation}\label{eq:cumulants}
 \lambda\cdot z=\Re(\overline\lambda z),\qquad
 \Psi_\sigma(\lambda)=\log\EE\exp(\lambda\cdot g(\sigma)),\qquad
 I_\sigma(z)=\sup_{\lambda\in\C}
                    \{\lambda\cdot z-\Psi_\sigma(\lambda)\}.
\end{equation}
For $w\ne0$ let
\[
 t_w=\log|w|,\quad T=|t_w|,\quad
 \theta=|\Arg w|\in[0,\pi],\quad z_w=t_w+\ii\Arg w,\quad
 J=\gcost=I_s(z_w).
\]
Use $T=J=\infty$ for $w=0$. Convexity and symmetry in the
imaginary coordinate make $J$ the least cost among the branches.
We use the full sum over prime powers in \eqref{eq:cumulants}.
By comparison, \eqref{eq:k} uses just the first powers and
a real parameter.

\begin{thm}[All target sizes]\label{thm:loglaw}
Suppose \eqref{eq:target} holds and $H\to\infty$ with
$B\le c L$ for a sufficiently small fixed $c>0$. Put
\[
       H'=H-2\min\{\max(0,-\log |w|),\tau\},
\]
taking $H'=H-2\tau$ at zero. Then
\begin{equation}\label{eq:loglaw}
 \log\frac{2\pi Z(w;Y)}{YL}
       =-\min\left\{H',\,\frac{2H'+J}3,\,J+\log L\right\}
                                   +O(\log H).
\end{equation}
The upper estimate holds for every $f$ and every origin.
The constants may depend on $s,\alpha,b,a$.
\end{thm}

The first term allows a contribution at the expense of the
last primes even without aiming at the exact value. The second
comes from visits to the value on the boundary line, and the
third from the interior points of the slow part. For instance
if $T/\tau\to t_0$ and $(\log L)/H\to r$ in $[0,\infty]$, then
\[
     \frac1H\log\frac{2\pi Z(w;Y)}{YL}
        \longrightarrow-\min\{1,(2+\lambda_0)/3,\lambda_0+r\},
     \qquad \lambda_0=t_0^{1/(1-s)} .
\]
Indeed $J/H\to\lambda_0$ by Section~\ref{sec:complex}.
The error in \eqref{eq:loglaw} allows factors polynomial in
$H$. In particular we still need Theorems~\ref{thm:nonzero}
and~\ref{thm:outer} to obtain the orders stated there.

\subsection{The ordinary count at extreme values}
Now suppose $w\ne0$ and $T\to\infty$. Let $u$ be the modulus
of the maximizing parameter in $I_s(t_w)$, taken at the
\emph{real} logarithm of the modulus. Put
\begin{equation}\label{eq:targetscale}
             D=(\alpha u)^{1/s},\qquad R_w=\log D .
\end{equation}
The maximum is attained uniquely, $T\asymp D^{1-s}/R_w$,
$J\asymp uT$ and $u/T\to\infty$, as we show in
Section~\ref{sec:complex}. These scales depend on the target
alone. In particular $R_w$ and $R$ need not be comparable.

\begin{thm}[The density at zero and infinity]\label{thm:density}
For $w\ne0$ and $T\to\infty$, uniformly in the argument,
\begin{equation}\label{eq:density}
 \cD_b(w)\sim \frac{R_w}{2\pi}\sqrt{\frac{s}{1-s}}\,
      \e^{-J}\left(1+\exp\left(-\frac{2\pi u}{T}
                                      (\pi-\theta)\right)\right).
\end{equation}
\end{thm}

Two branches of the logarithm contribute equally on the
negative real axis. The second contribution becomes negligible
once the angular distance from that axis is large compared
with $T/u$. There is also an angular dependence in $J$ itself.
We will show that
\begin{equation}\label{eq:angular}
             J-I_s(t_w)=(1+o(1))\frac{u\theta^2}{2T}.
\end{equation}
This equivalent alone need not have the precision to be used
in the first exponential of \eqref{eq:density}.

\subsection{A threshold for relative error}
To compare each interval with a density as small as
\eqref{eq:density}, a change in the length is necessary.

\begin{thm}[Relative error at extreme values]\label{thm:relative}
Let $w\ne0$, $T\to\infty$ and suppose
\begin{equation}\label{eq:relrange}
                     D=o(L),\qquad \log L=O(u).
\end{equation}
Set
\begin{equation}\label{eq:reldef}
    G_0=R_w^{\alpha\one_{\{|w|>1\}}},\qquad
    \Xrel=\frac{X^{2-2s}}{|w|^2 L^2}\,\e^J
                  \frac{L^{3/2}\sqrt u\,G_0^2}{T^{3/2}R_w^{5/2}}.
\end{equation}
Then
\[
  \frac{Y}{\Xrel}\to\infty
   \quad\Longleftrightarrow\quad
     \sup_{f,U}\left|\frac{n_f(w;U,Y)}{Y\cD_b(w)}-1\right|\to0
   \quad\Longleftrightarrow\quad
           \frac{Z(w;Y)}{Y\cD_b(w)}\to1 .
\]
For each fixed $a_1\in(0,\infty)$, if $Y/\Xrel\to a_1$, then
\begin{equation}\label{eq:relexcess}
 c a_1^{-2/3}+o(1)
 \le \frac{Z(w;Y)}{Y\cD_b(w)}-1
 \le C a_1^{-2/3}+o(1)
\end{equation}
with $c,C>0$ independent of $a_1$. They may depend on
$s,\alpha,b$ and the bound for $(\log L)/u$.
\end{thm}

Take $s=3/4$, $\alpha=1$ and $T=L^{1/8}$, for example.
Then $u\asymp(T\log T)^3$ and $D\asymp (T\log T)^4$, so
\eqref{eq:relrange} holds. After the common form of the factor
$X^{2-2s}\e^J/(|w|^2\sqrt L)$, the multiplier in
\eqref{eq:reldef} has order $1/R_w$ towards zero and $R_w$
towards infinity. The difference comes from the phases of
the small primes at the places where the product is near
the target. The two assumptions in \eqref{eq:relrange}
will allow us to resolve a visit much shorter than a typical
visit for a fixed target and to control returns to the same
value during one excursion.

\subsection{An application to the Riemann zeta function}
Take $\alpha=1$. The density just calculated also describes
solutions of $\zeta(z)=w$ when the target becomes very small
or very large. The points concentrate at distance about
\[
                      \ell=\frac{1}{u T R_w}\asymp\frac1D
\]
from the left boundary. On this scale a shift in the boundary
changes even the leading term. We count the solutions with
multiplicity.

\begin{thm}[Extreme values of the full function]\label{thm:full}
Let $U,Y\to\infty$, $Y\le U$, $w\ne0$, $T\to\infty$ and
\begin{equation}\label{eq:fullrange}
 D=o(\log Y),\qquad\text{equivalently}\qquad
        T=o\left(\frac{(\log Y)^{1-s}}{\log\log Y}\right).
\end{equation}
For fixed real $\rho$, uniformly in the argument of $w$,
\begin{equation}\label{eq:full}
 \#\left\{z:\ \zeta(z)=w,\ 
        \begin{array}{l}
          s+\rho\ell\le\Re z\le s+b,\\
          U<\Im z\le U+Y
        \end{array}\right\}
            \sim \e^{-\rho}Y\cD_b(w)
\end{equation}
in each of the following settings.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every interval with
$Y\ge U^{2\nu(1-s)+\epsilon}$, where $\nu=1273/4053$
and $\epsilon>0$ is fixed.
\item Under the Lindel\"of hypothesis, every interval with
$Y\ge U^\epsilon$ for fixed $\epsilon>0$.
\item Under the Riemann hypothesis, every interval with
$Y\ge(\log U)^A$ for fixed $A>4(1-s)/(2s-1)$.
\item Without any hypothesis, for $V\to\infty$ and any
$Y_{\min}\to\infty$ with $Y_{\min}\le V$, simultaneously for
$Y_{\min}\le Y\le V$ and all $U\in[V,2V]$ outside a set
of measure $O(VY_{\min}^{-c})$ for some $c>0$ depending on $s$.
This set is independent of the targets.
\end{enumerate}
Part \textup{(i)} uses a short mean square of Bourgain and
Watt. We also give a proof with $\nu=1/3$ independent of that
estimate.
\end{thm}

Here is one more scale visible in the solutions. The distance
to a neighbour is of order $1/(T R_w)$, larger than $\ell$
by a factor $u$. Even the horizontal displacement can be
much larger than $\ell$.

\begin{thm}[Neighbouring solutions]\label{thm:curve}
In Theorem~\ref{thm:full}, for all but $o(Y\cD_b(w))$ of
the points $a$ in \eqref{eq:full}, the following assertions
hold. The point is simple. Write $e_w=\sg(t_w)$ and take
$\phi$ in $\Arg w+2\pi\mathbb Z$ nearest to
$-\Im(\zeta'(a)/w)/R_w$. Then
\begin{equation}\label{eq:label}
          -\Im(\zeta'(a)/w)/R_w=\phi+o(1),\qquad |\phi|\le2\pi .
\end{equation}
For any fixed integer $m\ge1$ the disc of radius
$(2m+1)\pi/(T R_w)$ about $a$ contains just $2m+1$
solutions of $\zeta(z)=w$. They are simple and can be
labelled $a_k$, $|k|\le m$, with $a_0=a$, so that
\begin{equation}\label{eq:curve}
 \begin{split}
   T R_w\,\Im(a_k-a)&=-2\pi e_w k+o(1),\\
   T^2 R_w\,\Re(a_k-a)&=-2\pi k(\phi+\pi k)+o(1).
 \end{split}
\end{equation}
The fraction with $\phi=\Arg w$ is
\[
       \left(1+\exp\left(-\frac{2\pi u}T(\pi-\theta)\right)
                                                    \right)^{-1}+o(1).
\]
The remaining fraction, up to $o(1)$, uses the second
nearest determination to zero. At ties in this convention
take $\Arg w=\pi$ on the negative axis and either second
choice on the positive axis. The neighbours are counted
in the plane, without the restrictions in \eqref{eq:full}.
\end{thm}

For $w$ positive, the two first neighbours are typically
to the left by about $2\pi^2/(T^2R_w)$. Since $u/T\to\infty$,
both usually fall outside the strip. For $w$ negative the
leading horizontal displacement vanishes for one of the
two neighbours. Formula~\eqref{eq:curve} alone then does
not say whether this neighbour remains inside.

\section{How to spend the contribution of the last primes}
\label{sec:passages}

On the scale $1/L$ a term with $n$ between $X/2$ and $X$
changes almost like $\exp(-v)$ when the argument changes by $v/L$.
A bounded index barely changes at all. To see what that means
for counting, consider
\[
                        B_0+A_0\e^{-v}=0,\qquad B_0 A_0\ne0 .
\]
The solutions have real part $\log|A_0/B_0|$ and differ by
multiples of $2\pi\ii$. They are to the right of zero if
$|A_0|>|B_0|$. For instance $B_0=1/4$ and $A_0=-1/2$ put
them at $\log 2+2\pi\ii j$. In the full problem $B_0$ will
include the subtraction of the target.

For the moment take the coefficient of $\e^{-v}$ only from
primes in $(X/2,X]$ and divide both coefficients by $M$.
As a function of the central ordinate $t$, its modulus is that of
\[
             A(t)=\frac{\alpha}{M}\sum_{X/2<p\le X}
                       f(p)p^{-s}\e^{\ii t\log(X/p)}.
\]
Only primes at distance $O(X/Y)$ interact after a smooth
majorization of an interval of length $Y$ with compactly
supported Fourier transform. There are $O(X/L)$ choices of
the first prime and $O(X/(YL))$ choices of its partner when
$X/Y$ exceeds a fixed power of $X$. Thus
\begin{equation}\label{eq:budget}
         \int_0^Y |A(t)|^2\dd t
            \ll \frac{Y}{M^2 X^{2s}}\frac{X}{L}\frac{X}{YL}
            =Y_* .
\end{equation}
The coefficient varies on a scale of order one. If we need it
to have size $a_1$ at one point we should expect to pay about
$a_1^2$ out of \eqref{eq:budget}. The main use of the primes in
our lower bounds will be to meet many such requirements at once.

\subsection{Why the speed matters}
Suppose $w$ is fixed and nonzero. On an interval of unit length
suppose the slow part passes at distance $a_1$ from zero with
speed $b_1$. In a linear approximation it remains within
distance $2a_1$ for a time of order $a_1/b_1$. This calculation
already distinguishes two visits which cost the same. At
$a_1=10^{-4}$, a speed of $10^{-2}$ gives a hundred times
the duration at speed one. At still lower speeds the quadratic
term may matter. If the second derivative stays bounded, a
sufficient condition to use the linear calculation is
$a_1=o(b_1^2)$.

Per unit of squared amplitude spent, the duration is of order
$1/(a_1 b_1)$. We are led to compare visits with
\[
                      a_1 b_1=\Delta
\]
for a small parameter $\Delta$. The value and derivative
are two complex coordinates. A regular joint density near
$(w,0)$ assigns order $a_1^2 b_1^2=\Delta^2$ of the time to
each dyadic pair of sizes. Figure~\ref{fig:visits} shows why
the condition on the second derivative still leaves order
$\log(1/\Delta)$ pairs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=9.0cm,y=4.55cm,>=stealth]
 \fill[link!6] (0,0)--(0,1.08)--(.54,1.08)--cycle;
 \draw[->,ink] (0,0)--(.765,0) node[below] {$u$};
 \draw[->,ink] (0,0)--(0,1.15) node[left] {$v$};
 \draw[ink!65] (0,0)--(.54,1.08);
 \node[ink,anchor=west] at (.54,1.06) {\small $v=2u$};
 \draw[link!70,line width=.7pt] (0,1)--(.72,.28);
 \node[link,anchor=west] at (.72,.28) {\small $u+v=1$};
 \draw[dashed,ink!50] (.25,0)--(.25,.75) (.33333,0)--(.33333,.66667);
 \draw[link,line width=2.0pt] (0,1)--(.25,.75);
 \foreach \x in {0,.05,.10,.15,.20,.25}
    {\fill[link] (\x,{1-\x}) circle (1.55pt);}
 \draw[ink] (.33333,.66667) circle (2pt);
 \node[below] at (0,0) {\small $0$};
 \node[below] at (.25,0) {\small $1/4$};
 \node[below] at (.33333,0) {\small $1/3$};
 \node[left] at (0,1) {\small $1$};
 \node[anchor=west,link] at (.025,.63) {\small $a_1<b_1^2$};
\end{tikzpicture}
\caption{Write $b_1=\Delta^u$ and $a_1=\Delta^v$. The heavy
segment is used for the construction. Halving the speed moves
one step of size $\log 2/\log(1/\Delta)$ to the right.
The open circle is where the linear and quadratic estimates
for the duration meet.}\label{fig:visits}
\end{figure}

Each pair uses squared amplitude of order $\Delta^3$ per
unit of time, since the cost per unit of duration is $\Delta$.
Thus for $H=\log y\to\infty$ we choose
\begin{equation}\label{eq:balance}
       \Delta=(\e^{-H}/H)^{1/3},\qquad
       H\Delta^3=\frac{Y_*}{Y},\qquad
       L H\Delta^2=L H^{1/3}\e^{-2H/3}.
\end{equation}
The last quantity is the extra count per unit height in
Theorem~\ref{thm:nonzero}. It reaches order one at $Y\asymp Y_{**}$.

Several issues remain even if one accepts this calculation.
For an upper bound, a prime $p$ well below $X/2$ occurs with
every cofactor $m\le X/p$. The corresponding coefficient can
be large precisely where the slow part is small. For a lower
bound, the visits may overlap and the same $f(p)$ must serve
all of them. Also, the slow part can have zeros of its own.
We separate these issues as follows.

\begin{itemize}
\item Sections~\ref{sec:counts}--\ref{sec:transition} give the
absolute limit on the count, the constructions at the first
scale and the decomposition by a large prime.
\item Sections~\ref{sec:joint}--\ref{sec:surplus} prove the
two-sided calculation of \eqref{eq:balance}. The upper bound
uses a joint small-ball estimate with a weight that absorbs
the cofactors. It covers even the visits for which the linear
approximation breaks down.
\item Sections~\ref{sec:friable}--\ref{sec:large} estimate the
gain possible from the cofactors alone. Sections~\ref{sec:saddle}
--\ref{sec:countzero} determine how much of that gain survives
where the slow part is exceptionally small.
\item Sections~\ref{sec:complex}--\ref{sec:realize} give
the extreme density and \eqref{eq:loglaw}. We vary
a block of primes under an exponential change of measure
to resolve very short distances from the target.
\item Sections~\ref{sec:tilt}--\ref{sec:slow} establish a
relative count for the slow part alone. In
Sections~\ref{sec:neighbours}--\ref{sec:window} we use that
count to study the full zeta function.
\item Sections~\ref{sec:returns}--\ref{sec:realizerel} return
to $P_X$ and prove the relative threshold. They require a
bound on the number of returns to a small disc around the
target.
\end{itemize}

\section{Relation to vertical means and large values}
\label{sec:history}

\subsection{Which zeros are counted}
For $\alpha=1$, the full count up to height $T$, with no
restriction on real parts, is $T\log\lfloor X\rfloor/(2\pi)+O(X)$
by Gonek and Ledoan \cite[Theorem~2]{GonLed}. For certain
rectangles at a fixed cutoff see also Mora and Sepulcre
\cite[Remark~1 and Theorem~2]{MoraSep}. An error $O(X)$
would be larger than our main term near $Y_*$. We obtain
the upper estimate for a bounded interval of real parts by
taking a limit of logarithmic potentials. The extension to the
whole right half-strip needs a separate argument at $w=1$.

Questions about the possible real parts of zeros include
the far-right zeros of Montgomery \cite{MontZeros}, as recalled
in \cite[after (5)]{RoyVat}, and the projection results of
Dubon et al.\ \cite[Theorem~26]{DubonEt} with the sign of
the variable reversed. For the count to the right
of a line, Roy and Vatwani \cite[Theorems~1.3 and~2.2]{RoyPartial}
recall Gonek and Ledoan's density estimate in a form involving
$\min(X,T/X)^{1-2s}$ when $X=o(T)$, with logarithmic factors,
and extend it to Dedekind zeta sums. In our first transition $Y$ is smaller than $X$ by
a power and the origin is free.

Jessen and Tornehave \cite{JesTor} developed the theory of zeros
in vertical mean for almost periodic functions. In particular
one can first average at fixed $X$. Dubon
\cite[Theorems~2.2 and~2.4]{Dubon} proves concentration at
$1/2$ of the normalized vertical zero density for the zeta
sums as $X$ increases. The isolation of prime coordinates
near the cutoff plays a role there as well. Here these
coordinates will be chosen jointly across many short pieces
of a single interval.

The long-interval problem for the same sums is studied in
\cite{PoulySections}. Its Theorem~1.1 gives a logarithmic
asymptotic for the very small density of zeros in intervals
whose logarithmic length exceeds a specified constant times
$L^{1/(1-s)}$. Its Theorem~24.1 gives the ordinary value density
with absolute error $o(1)$ on a fixed strip when
$\liminf(\log Y)/L>2-2s$. For targets in a compact annulus
we determine the length for uniform convergence, including
the logarithmic factors, and prove a converse by placing extra
roots next to the boundary. We give the needed arguments
independently.

\subsection{Random Euler products}
For the full zeta function the positive density of points
of a fixed nonzero value between two fixed abscissae in
$(1/2,1)$ is due to Borchsenius and Jessen \cite{BorJes}.
See \cite[(1.2) and Theorem~1.3]{LamLR} for the formula in
terms of the random Euler product and an effective error.
Our use of characteristic functions is related to
\cite[Theorem~2.1 and its proof]{LamLR}. We need a comparison
in four real coordinates, with polynomial weights involving
the same phases and uniformly in a translate. The finite
sums allow us to prove this comparison directly. The
exponential change of measure at zero is related to the
random product estimates of Lamzouri
\cite[(1.5), Theorem~1.9 and Remarks~4--5]{Lam} and the earlier
work of Hattori and Matsumoto \cite{HatMat}. The calculation
leading to \eqref{eq:tauscale} is included to fix the
normalization. The extra estimates here concern the time
spent near a large inverse value and the cancellation among
the cofactors at those ordinates.

\subsection{The interval for the full function}
Lamzouri, Lester and Radziwi\l\l\ also compare large values
of $\log|\zeta|$ on a vertical line with a random model
\cite[Theorem~1.2]{LamLR}. For fixed $1/2<\sigma_1<\sigma_2<1$
and fixed $w\ne0$, \cite[Theorem~1.3]{LamLR} gives an
error $O((\log U)^{-\sigma_1/2}\log\log U)$ in the count
per unit height on $[U,2U]$. In Theorem~\ref{thm:full} we allow the expected
number per unit height to go to zero much faster than every
negative power of $\log Y$. We retain the dependence on the
angle and count in a strip with a moving left edge.

For a fixed nonzero value in the same strip, Gonek, Lester
and Milinovich \cite[Theorem~4]{GonLesMil} prove a positive
lower density of simple points. Nagoshi
\cite[Theorem~9 and Corollary~1]{Nagoshi} obtains simultaneous
occurrences in translated discs and lower bounds also for
the derivatives. In Theorem~\ref{thm:curve} we prove
simplicity for a proportion tending to one as the modulus
of the value tends to zero or infinity, and locate the
neighbours of such points.

For universality on short intervals Andersson et al.\
\cite[Theorems~1--4]{AnderssonShort} discuss both mean
squares and conditional estimates. Lee and Pa\'nkowski
\cite[Theorems~1.1--1.2]{LeePan} use approximation to
the logarithm for intervals of polylogarithmic length.
Our count requires errors small relative to a rare event.
We compare with a short section in two steps, allowing the
first smoothed cutoff to exceed the length of the interval.
The resulting exponents depend on the distance of $s$ from 1.
The precise mean square input is in Section~\ref{sec:window}.

\subsection{Choosing signs}
The difference between a positive proportion and saturation
at a fixed fraction of $Y_*$ will come from a choice of signs.
The existence of Littlewood polynomials bounded above and
below on the circle by constant multiples of the square root
of their degree is the theorem of Balister, Bollob\'as, Morris,
Sahasrabudhe and Tiba \cite[Theorem~1.1]{Flat}. Their proof
also uses discrepancy estimates. Our problem has a varying
lower requirement in the time variable and a uniform upper
requirement in the frequency variable. We will arrange that
the lower requirement holds for \emph{every} choice of certain
signs. Spencer's theorem \cite{Spencer}, in the matrix form
specified below, then lets us meet the upper requirement.

\section{A bound on every interval}\label{sec:counts}

We write $\ll$ for an inequality up to a constant, with the
same parameter conventions as in the theorems unless indicated
otherwise. Constants may change from one occurrence to the
next. We use $p$ for a prime. For a fixed real $\beta$, the
coefficients of $\zeta^\beta$ satisfy
$|d_\beta(n)|\le d_{|\beta|}(n)\ll_{\beta,\epsilon}n^\epsilon$
for every $\epsilon>0$, by the local series and the divisor
bound. Products of the majorants use
$d_\alpha*d_{\alpha'}=d_{\alpha+\alpha'}$, where $*$ denotes
Dirichlet convolution.

\subsection{An anchor for logarithms}
For real $r$ sufficiently large, uniformly in $t$ and $X\ge2$,
\[
 |P_{X,f}(r+\ii t)-P_{X,f}(r+1+\ii t)|
                       \ge \alpha 2^{-r}/4 .
\]
Indeed the term at 2 has difference of modulus $\alpha2^{-r}/2$
and the remaining tail from 3 onwards is $o(2^{-r})$ as
$r\to\infty$. For bounded $w$ at least one point therefore
gives $|P_{X,f}-w|/M\gg1$, with a constant depending on $r$
and the bound. For large enough $|w|$ both points do.
Jensen's formula about the chosen point in two sufficiently
large fixed discs now gives $O(L)$ points per unit of height
in any fixed bounded strip, since on fixed compact sets
\begin{equation}\label{eq:upperpotential}
 v_t(z)=\frac1L\log\left|\frac{P_{X,f}(z+\ii t)-w}{M}\right|
                  \le (1-\Re z)_++o(1).
\end{equation}
Here $(x)_+=\max(x,0)$. The error is uniform in $w,t,f$ by
absolute summation. We use this argument also for shorter
sections, with the same two first terms.

\subsection{The total change of slope}
Average $v_t$ over $U<t\le U+Y$. We justify taking limits
even if the phases and target are changed at every $X$.
On a large disc about either possible anchor, the integral
of the positive part is bounded by \eqref{eq:upperpotential}.
On the disc about the chosen anchor, the sub-mean inequality
bounds the integral of the negative part by a constant as
well. Increasing the radii gives uniform local $L^1$ bounds
for $v_t$. Thus the averages admit subsequential distributional
limits by local weak compactness of measures.

Every such limit is invariant under vertical translation.
In a test against a fixed smooth function, a fixed translation
changes the average by $O(1/Y)$ from the endpoints. The limit
is therefore a distribution $v(x)$ in the real part alone.
Its second derivative is a positive measure by subharmonicity.
It has a convex representative, as one sees locally by
integrating this measure against $|x-u|/2$ and adding an
affine function. The bound $v(x)\le(1-x)_+$ holds on the whole
line. Each supporting line must obey this bound at both ends,
so all its slopes belong to $[-1,0]$. In particular
\[
                             \int_{\R} v''\le1 .
\]

The Laplacian of a logarithm of modulus is $2\pi$ times
the counting measure of its zeros, including multiplicity.
Thus along this subsequence the averaged counting measure
divided by $L$ converges on compact tests to
$v''(\dd x)\dd u/(2\pi)$, with $u$ the ordinate. Majorize the
indicator of the required real interval by a smooth compactly
supported function between 0 and 1, and use a nonnegative
smooth vertical test of integral one with compact support.
Only $O(L)$ points in total need be allowed for at the
two endpoints by the unit bound. This proves, on every
fixed bounded strip,
\begin{equation}\label{eq:universal}
              n_f(w;U,Y)\le (1+o(1))YL/(2\pi) .
\end{equation}
The argument applies to every sequence of parameters and
hence is uniform.

\subsection{The tail near the value 1}\label{sec:one}
For $\Re z\ge r$ write
\[
                  P_{X,f}(z)-1=\alpha f(2)2^{-z}(1+Q(z)),
 \qquad \sup(|Q|+|Q'|)=o_{r\to\infty}(1).
\]
This follows by absolute convergence and also holds for the
infinite product in \eqref{eq:steinhaus}. Fix $r$ large.
There are no points of value 1 here. For
$0<|w-1|<\eta_0$ with $\eta_0$ sufficiently small, the points
$z_j$ of the binomial $\alpha f(2)2^{-z}=w-1$ have real part
$\log(\alpha/|1-w|)/\log 2>r+2$. The full equation is
\[
                z=z_j+\frac{\log(1+Q(z))}{\log 2}
\]
for some $j$, with the branch close to zero. Each disc
$|z-z_j|<1/2$ contains exactly one simple solution by
Rouch\'e's theorem. There are no other solutions in $\Re z\ge r$.
The count there is $Y\log 2/(2\pi)+O(1)$, uniformly, by the
spacing of the $z_j$. If $|w-1|\ge\eta_0$, a larger fixed real
part excludes all solutions. This proves \eqref{eq:universal}
and the unit bound on the right half-strip as well.

For $0<|w-1|<\eta_0$ the product has exactly $\log 2/(2\pi)$
expected points per unit height in this tail, by stationarity
and letting $Y$ grow. For $w=1$ the tail is empty. This proves
\eqref{eq:jump} once continuity on a bounded strip is established.
In the remaining proofs we work on bounded strips, extending
the results by this calculation. In particular for a moving
target close to 1 we use the fixed strip $[s,r]$.

\subsection{From phases to translations}
If a finite set of counts inside contours is stable under
small changes of the prime phases, one may realize these
counts for $P_X$ in a translate. Indeed
$(p^{-\ii U})_{p\le X}$ is dense on the product of circles
even for $U$ above any fixed bound. For fixed $X$ this follows
by averaging each nonconstant character over $U$ and using
unique factorization. The contours used for lower bounds
will lie strictly inside the required rectangle. Finitely
many at a time can be preserved by a single translation.
We use no assertion that counts on the boundary are stable.

\section{Two mean squares and a choice of phases}
\label{sec:primes}

For a function $F$ analytic on a neighbourhood of a fixed compact
set $K$, we repeatedly use
\begin{equation}\label{eq:sub}
     \sup_K |F|^q\le C_{K,K'}\int_{K'}|F(z)|^q\dd x\dd u,
     \quad z=x+\ii u,\quad q>0,
\end{equation}
where a compact $K'$ contains a fixed neighbourhood of $K$.
The sub-mean inequality gives a constant independent of $q$.
We take $\Et,\Prt$ with $t$ uniform on a specified interval
of length $Y$ and $\ET,\PT$ on the torus of independent phases.
Subscripts on norms will indicate the measure when needed.

\subsection{The product and its sections}
On any compact subset of $\Re z>1/2$, the linear part
$\alpha\sum_p U_p p^{-z}$ of $\log G$ converges almost surely
locally uniformly. Indeed on a slightly larger bounded open
set with closure in the half-plane the sum of the expected
squared area norms of its terms is finite. The partial sums
are a bounded $L^2$ martingale with values in that Hilbert
space. Use its convergence and \eqref{eq:sub}. The remaining
prime powers converge absolutely. This constructs $G$ without
zeros there.

For every fixed positive integer $j$, and every
$\sigma>1/2$,
\begin{equation}\label{eq:torus}
 \ET\left|\sum_{n\in I}d_{\pm\alpha}(n)U_n n^{-\sigma-\ii t}
                         \xi_n\right|^{2j}
      \le \sum_{m\in I^{(j)}}d_{j\alpha}(m)^2 m^{-2\sigma},
                      \qquad |\xi_n|\le1,
\end{equation}
where $I^{(j)}$ consists of all products of $j$ integers
from $I$. Expand the $j$th power and use orthogonality.
The series on the right converges and its tail after $D$
is $O_{j,\sigma}(D^{-c})$ for some $c>0$. Thus the sums
over all integers with $\xi_n=1$ converge in every fixed
moment of the compact supremum to $G$ and $1/G$, respectively.
To identify the limits, use products on finite sets of primes
and the same tail estimate. Derivatives on a smaller compact
satisfy the corresponding estimates by Cauchy's formula.

\subsection{Mean squares in height}
For arbitrary complex $b_n$,
\begin{equation}\label{eq:mean}
        \Et\left|\sum_{n\le D}b_n n^{-\ii t}\right|^2
                    \ll (1+D/Y)\sum_{n\le D}|b_n|^2 .
\end{equation}
To see this, majorize the normalized indicator by a positive
integrable function of mass $O(1)$ with Fourier transform
supported in $[-1/Y,1/Y]$. A translate and dilate of a
squared sinc function, centred on the interval and bounded
below there by $1/Y$, suffices. The pairs left after expansion
have $|\log(n/m)|\le 1/Y$ and there are $O(1+D/Y)$ partners
per integer. Use $2|b_n b_m|\le |b_n|^2+|b_m|^2$.

We write $n\sim D$ under a sum to mean $D\le n<2D$, allowing
a further restriction to a subinterval. For a dyadic range
$D\le X$ with $D/Y\ge X^\epsilon$ for some fixed $\epsilon>0$,
the same proof gives
\begin{equation}\label{eq:bt}
  \norm{\sum_{p\sim D} b_p p^{-\ii t}}_{2,t}
       \ll_\epsilon \frac{D}{L\sqrt Y}\max_p |b_p| .
\end{equation}
Here the number of pairs of primes is $O_\epsilon(D^2/(YL^2))$.
We use Brun--Titchmarsh in the form
$\pi(x+h)-\pi(x)\ll h/\log h$ for $h\ge2$, $x\ge0$,
on the original range and on an interval of length $O(D/Y)$
about each prime. See Montgomery and Vaughan \cite{MV} and the
form recalled in \cite[p.~1, (1)]{Yam} at modulus one.

We also use \eqref{eq:bt} for coefficients depending holomorphically
on a parameter $z$ in a fixed rectangle. If their moduli
are $\le B_1$ on a slightly larger rectangle, the $L^2$ norm
of the supremum over the smaller one is
$\ll B_1 D/(L\sqrt Y)$ by \eqref{eq:sub}. If the ordinates
$t_j$ are separated by at least 1 in the same interval, then
\begin{equation}\label{eq:sample}
       \sum_j\sup_z\left|\sum_{p\sim D} b_p(z)p^{-\ii t_j}\right|^2
                        \ll B_1^2 D^2/L^2 .
\end{equation}
Indeed, remove $D^{-\ii t_j}$ and extend the ordinate to
complex discs of radius $1/4$ about the $t_j$. The effect
on each coefficient from $(p/D)^{-\ii t}$ is bounded. Apply
\eqref{eq:sub} in both variables, use disjointness and apply
\eqref{eq:bt} on a height $Y+1$. The same estimates apply
to derivatives on a smaller rectangle.

\subsection{A weighted choice on separated ordinates}
To spend \eqref{eq:budget} on prescribed visits, we will use
the following finite observation. Fix $r>0$ and write
$A_j(z)=\sum_p\omega_p c_{jp}(z)$ on $|z|\le r$, with a
finite set of indices $j$ and primes $p$ and with
$\omega_p\in\T$. Put $A_j^*=\sup_{|z|\le r}(|A_j|+|A'_j|)$.

\begin{lem}\label{lem:align}
Suppose $a_j>0$, $S=\sum_j a_j^2$, and
\[
    \sum_j(A_j^*)^2\le C Q^2 \quad\text{for all phases},\qquad
    \sum_p\left(\sum_j a_j^2 |c_{jp}(0)|^2\right)^{1/2}
                         \ge c Q\sqrt S .
\]
There is a choice of phases and a set of indices $\cI$ with
$\sum_{j\in\cI}a_j^2\gg S$ on which
\[
            Q a_j/\sqrt S\ll |A_j(0)|\le A_j^*
                       \ll Q a_j/\sqrt S.
\]
All comparison constants depend only on $c,C$.
\end{lem}

\begin{proof}
For independent random signs $\epsilon_j$ one has
$\EE|\sum_j\epsilon_j z_j|\gg(\sum_j|z_j|^2)^{1/2}$ by
the second and fourth moments and H\"older. Apply this for
each $p$ to $z_j=a_jc_{jp}(0)$. Sum the moduli in $p$ and
fix signs giving at least the mean. One can choose $\omega_p$
to make every resulting summand real and nonnegative. Hence
$\sum a_j |A_j(0)|\gg Q\sqrt S$. In the probability measure
giving mass $a_j^2/S$ to $j$, the mean of
$|A_j(0)|\sqrt S/(Q a_j)$ is bounded below, and the second
moment with $A_j^*$ in place of $|A_j(0)|$ is bounded above.
Truncating the latter at a sufficiently large constant and
then the former from below gives the assertion.
\end{proof}

\subsection{From a visit to many roots}
Here is the local analytic fact for the lower bounds above
the first threshold. Suppose
\[
                       B_0(z)+\e^{-Lz} A_0(z)
\]
is holomorphic for $|\Re z|\le C_0/L$, $|\Im z|\le 2h$,
where $hL\to\infty$. Suppose both coefficients are nonzero
there,
\begin{equation}\label{eq:local}
 2\le |A_0/B_0|\le C,\qquad |(\log(A_0/B_0))'|=o(L).
\end{equation}
Take $C_0>10+\log C$. For each $\zeta_m=2\pi\ii m/L$ with
$|\Im\zeta_m|\le h$, choose the logarithm of $-A_0/B_0$ with
imaginary part at $\zeta_m$ in $[-\pi,\pi]$. The equation
\[
              L(z-\zeta_m)=\log(-A_0(z)/B_0(z))
\]
has a unique simple solution within $o(1/L)$ of the point
obtained by freezing the right-hand side at $\zeta_m$.
Indeed on a circle of any sufficiently small fixed radius
divided by $L$ about the latter point, the variation of the
logarithm is $o(1)$. Apply Rouch\'e's theorem and then decrease
the radius. The real part is between two positive constant
multiples of $1/L$. Keeping every third $m$ makes the discs
disjoint, giving $\gg hL$ simple roots with stable contours.
These conclusions are uniform for uniform hypotheses.

\section{Saturation by grouping the last primes}
\label{sec:groups}

We first make the local model of Section~\ref{sec:passages}
accurate at a real part $\sigma_X$ chosen so that the two
terms have comparable size. Use
\[
            \cP_X=\{p:X/2<p\le X\}.
\]
Every such $p$ occurs alone among the indices divisible by
it. In the sum over the other indices the phases at all
primes $\le X/2$ will be independent and uniform. Write
$P^+(n)$ for the largest prime factor, with $P^+(1)=1$.

\subsection{Balancing the two terms}
Partition $(X/2,X]$ into $m$ equal intervals $I_j$,
$n_j=\#(\cP_X\cap I_j)$, and let $Q^2=\sum n_j^2$. Give all
primes in $I_j$ one common phase $\eta_j$, with these phases
independent and uniform, independent also of the other primes.
We use $m\to\infty$ with $m\le X^{1-\epsilon}$ for fixed
$\epsilon>0$. By the prime number theorem on $(X/2,X]$,
Cauchy--Schwarz and Brun--Titchmarsh on each $I_j$,
\begin{equation}\label{eq:Q}
          Q\asymp\frac{X}{\sqrt m L},\qquad
          \max n_j/Q\ll m^{-1/2}.
\end{equation}
For $y\to0$ take, rounding up to an integer,
\[
       m=\max\big(\sqrt{YY_*},\, Y_* X^{-\epsilon_1}\big),
       \qquad 0<\epsilon_1<\min(b,d_0/2).
\]
Then $Y/m\to0$, $m/Y_*\to0$, and
\begin{equation}\label{eq:sigmaX}
      \sigma_X=\frac{\log(\alpha Q/M)}L
          =s+\frac{\log(Y_*/m)}{2L}+O(1/L)
\end{equation}
satisfies $(\sigma_X-s)L\to\infty$ and
$\sigma_X\le s+b-\epsilon_2$ for some $\epsilon_2>0$.
To prescribe $\sigma_*$ as in Theorem~\ref{thm:first},
take $m=\lceil X^{2(1-\sigma_*-a)}\rceil$ instead.
Then the same inequalities hold and $\sigma_X\to\sigma_*$.

For $0\le t\le Y$ and $v$ in a fixed compact set, we have
\begin{equation}\label{eq:binomial}
       \frac{P_{X,f}(\sigma_X+\ii t+v/L)-w}{M}
          =B_t+A_t\e^{-v}+o_{\PP}(1),
\end{equation}
where
\begin{align*}
 B_t&=\frac1M\left(\sum_{\substack{n\le X\\P^+(n)\le X/2}}
          d_\alpha(n) f(n)n^{-\sigma_X-\ii t}-w\right),\\
 A_t&=\frac1Q\sum_j\eta_j
             \sum_{p\in I_j}(X/p)^{\sigma_X}p^{-\ii t}.
\end{align*}
The error tends to zero in probability in the compact
supremum, uniformly for the chosen $t$. For $B_t$ use
\eqref{eq:torus} and Cauchy's formula on a fixed disc
with real parts $>1/2$. For $A_t$ the omitted factor
$(X/p)^{v/L}$ differs from 1 by $O(1/L)$, so the second moment
of the error is $O(L^{-2})$ by independence and the definition
of $Q$. Apply \eqref{eq:sub} in $v$.

The variance of $A_t$ is bounded above and below by positive
constants since the arguments in a group vary by $O(Y/m)=o(1)$.
Each coefficient of $\eta_j$ is $O(n_j/Q)=o(1)$. Along any
subsequence on which the variance converges, $A_t$ therefore
converges to a nondegenerate circular complex Gaussian. For
example, expand the characteristic function of each summand
at the origin to second order. The sum of the fourth order
errors is bounded by a constant times the largest squared
coefficient times the variance.

Independently, along $\sigma_X\to\sigma$ and $w\to w_0\in\C$,
$B_t$ converges in law to $(G(\sigma)-w_0)/\max(1,|w_0|)$
by \eqref{eq:torus}. This law has no atom at zero, since
$G$ never vanishes and varying one prime alone is a nonconstant
analytic function of its phase. When $|w|\to\infty$ we have
$|B_t|\to1$ in probability. Thus for each $\epsilon>0$,
with probability at least $1-\epsilon$,
\begin{equation}\label{eq:tight}
                       1/C\le |B_t|,|A_t|\le C
\end{equation}
for a fixed $C$ and all large $X$. The subsequence argument
gives this uniformly for the choice of $t$.

\subsection{Counting and retaining neighbours}
Fix $K>1$. Use successive intervals of length $2K/L$ and
take $t$ at their midpoints. On \eqref{eq:tight} the model
zeros have real parts in $[-2\log C,2\log C]$ in the
$v$-plane. Keep those with imaginary parts in $[-K+1,K-1]$.
For any fixed accuracy and number of neighbours, take a compact
rectangle large enough to include the required neighbourhoods,
with a margin of two units. On this rectangle, away from
small discs about its zeros, $B_t+A_t\e^{-v}$ is bounded away
from zero uniformly by compactness of the coefficient range.
On each of the required discs Rouch\'e's theorem gives one
simple zero and excludes additional zeros on the rest of
the neighbourhood as soon as the error in \eqref{eq:binomial}
is small enough. The discs for the retained points are
strictly inside the vertical interval and to the right of $s$.

The expected fraction of successful intervals is at least
$1-2\epsilon$ for all large $X$. Choose phases attaining at
least this fraction and preserve the finite set of contours
by translation, also keeping the strict bounds away from
the discs. Each success gives at least $K/\pi-O(1)$ simple
points. The discarded terminal interval costs $O(K)$ in the
comparison with $YL/(2\pi)$. Let $K$ grow and $\epsilon$
decrease after taking $X$ large. A diagonal choice also
lets the number of neighbours grow and the tolerances
decrease, with $\log C=o(L)$. Together with
\eqref{eq:universal}, this proves saturation when $y\to0$.

\subsection{At a bounded ratio}
For $y$ bounded above and away from zero take
$m=\lceil20Y\rceil$ and $\sigma_X=s$. The coefficient $A_t$
in \eqref{eq:binomial} must now be multiplied by
$\alpha QX^{-s}/M\asymp1$. The variation of phase in any
group is at most $1/10$, so the variance is still bounded
above and below. By independence and the same limits there
are fixed $c,C>0$ and a probability bounded away from zero
that
\[
                c<|B_t|<C,\qquad 2C<|A_t|<3C
\]
with the adjusted $A_t$. In particular the model zeros
are strictly to the right of $s$, by at least $(\log 2)/L$.
Take $K$ fixed sufficiently large and repeat the count.
This proves the positive lower bound in Theorem~\ref{thm:first}
by extraction, including ratios tending to zero.

\section{A prescribed lower bound throughout an interval}
\label{sec:signs}

For $Y$ a small fixed multiple of $Y_*$, the Gaussian
coefficient of Section~\ref{sec:groups} has a positive
probability of being too small. To avoid this loss we will
first observe the part of the sum outside $\cP_X$. We then
construct the last-prime contribution to dominate that
part in modulus at almost every ordinate. We need a function
which can exceed varying requirements in time while its
Fourier transform obeys a single bound.

\subsection{A choice of signs}
Fix $0<\omega<\log 2$ and $\delta>0$ with
$[\omega-\delta,\omega+\delta]\subset(0,\log 2)$.

\begin{lem}\label{lem:envelope}
There are $d,c_1>0$ such that whenever $b_j\ge1$,
$0\le j\le J$, and $\sum b_j^4\le C(J+1)$, we can find
\[
        g(t)=\int_0^{\log 2} h(u)\e^{\ii tu}\dd u,\qquad
        \|h\|_\infty\ll_{C,\delta}\sqrt{J+1}
\]
with $h$ supported in $[\omega-\delta,\omega+\delta]$ and
$|g(t)|\ge c_1 b_j$ for $|t-dj|\le d/2$.
\end{lem}

\begin{proof}
Set $\beta_j=\max_k b_k/(1+|k-j|)^2$. Then
$\sum\beta_j^4\ll C(J+1)$ by summing the fourth powers,
and $\beta_k\le(1+|k-j|)^2\beta_j$. Take $6\pi/d<\delta$,
\[
 \phi(t)=\left(\frac{\sin(\pi t/d)}{\pi t/d}\right)^6,\qquad
 g(t)=\e^{\ii\omega t}\sum_{j=0}^J
                 \epsilon_j\ii^j\beta_j\phi(t-dj).
\]
Give $\phi$ its continuous value at zero. For $|t-dj|\le d/2$
the terms at odd distance from $j$ are perpendicular to
the $j$th term in the complex plane. The sum of moduli of
the remaining terms other than $j$ is bounded, relative
to the $j$th term, by
\[
               2\sum_{l\ge1}\frac{(1+2l)^2}{(4l-1)^6}<\half .
\]
Indeed the numerators of the shifted sines agree in modulus,
and $1+2l\le3l\le4l-1$. Since $\phi(t-dj)\ge(2/\pi)^6$,
this proves the lower bound independently of the signs.

The Fourier transform of $\phi$ is bounded and supported
in $[-6\pi/d,6\pi/d]$, by taking six convolutions of an
interval indicator. The remaining requirement is
\begin{equation}\label{eq:spencer}
            \sup_{\vartheta\in\R}\left|\sum_{j=0}^J
               \epsilon_j\beta_j\e^{\ii j\vartheta}\right|
                           \ll_C\sqrt{J+1}.
\end{equation}
For $l\ge0$, let $n_l$ be the number of $j$ with
$2^l\le\beta_j<2^{l+1}$. Omit empty classes. Use the matrix
form of Spencer's theorem in \cite[Theorem~1.1]{JSS}. For
a real $m$ by $n$ matrix with entries of modulus at most
one it gives a sign vector whose image has maximum norm
$O(\sqrt{n\log(2+m/n)})$. Only existence from the stated
algorithm is needed. Take the real and imaginary parts
of the $l$th class of our polynomial on a uniform grid
of $100(J+1)$ points of the circle, dividing columns by
$2^{l+1}$. Choose these signs separately for each class.
The resulting bound on the grid is
\[
          \ll \sum_l 2^l
             \sqrt{n_l\log(2+200(J+1)/n_l)}
          \ll_C\sqrt{J+1}.
\]
Use $n_l\ll C(J+1)2^{-4l}$ and monotonicity of
$x\log(2+200/x)$. The grid controls the supremum to a
constant factor. Indeed for a polynomial of degree at most
$J$, Cauchy's derivative bound at radius $1/(J+1)$ is at
most $\e(J+1)$ times its supremum on the unit circle,
using the reversed polynomial outside the circle. This
proves \eqref{eq:spencer} and the lemma.
\end{proof}

\subsection{Realizing the integral by primes}
Suppose $y$ is bounded below by a positive constant and
$y\le c$, with $c$ small. Put $J=\lceil Y/d\rceil$.
For any $g$ as in Lemma~\ref{lem:envelope} and any fixed
$K>0$ we can, under \eqref{eq:primecondition}, choose the
phases in $\cP_X$ so that
\begin{equation}\label{eq:realize}
           \frac1Y\int_0^Y |A(t)-K g(t)|^2\dd t=o(1)
\end{equation}
for $A$ of Section~\ref{sec:passages}. The choice of $c$
may depend on $K$ and the bound on $\|h\|_\infty/\sqrt{J+1}$.

Indeed let $m=\lfloor X^\theta\rfloor$ and divide $(X/2,X]$
into intervals $(n,n+m]$ using one residue class of $n$
modulo $m$, with two possible incomplete end pieces. Average
over the $m$ classes to obtain one with $o(X/m)$ exceptions
to \eqref{eq:primecondition}. Under $u=\log(X/p)$ each
interval has length $O(m/X)$, and the exceptions and end
pieces cover a set of measure $o(1)$.

On each good interval the available mass
$\alpha\sum p^{-s}/M$ is $\gg \sqrt{Y_*}m/X$. The integral
of $Kh$ over the corresponding $u$ interval has modulus
$O(K\sqrt{Y}m/X)$. Choose $c$ so that the former dominates
the latter. Give the phases in that interval a common
expectation in the closed unit disc so that the expected
mass is exactly the required integral. Use expectation zero
on the other intervals. Independent phases with these means
exist, for example by mixing two antipodal values. At every
$t$ the variance of $A(t)$ is
$O(X^{1-2s}/(M^2L))=o(1)$.

It remains to estimate the error in the mean. The omitted
part of $Kh$ has squared $L^2$ norm $o(Y)$, so Plancherel
gives the required estimate for that part. On each good
interval the expected discrete measure minus $Kh(u)\dd u$
has total mass zero. The primitive of the difference on
the union, extended by zero, has supremum
$O(K\sqrt Y m/X)$, since on an interval all expected
discrete masses have the same direction. Multiplying the
Fourier transform of this primitive by $-\ii t$ gives the
error in the convention of the lemma. By Plancherel, its
mean square on $[0,Y]$ is $O_K((Ym/X)^2)=o(1)$, since
$Y=X^{d_0+o(1)}$. Taking the expectation and then fixing
the phases gives \eqref{eq:realize}.

\subsection{The choice of the envelope}
For the other primes start with independent uniform phases.
Let $B(t)$ be $B_t$ of \eqref{eq:binomial} with $\sigma_X=s$.
Take $b_j$ equal to one plus the supremum of $|B|$ in
a small fixed complex neighbourhood of $[dj-d/2,dj+d/2]$.
By \eqref{eq:torus} and \eqref{eq:sub},
$\EE\sum b_j^4=O(J+1)$. We can fix these phases with
$\sum b_j^4\le C(J+1)$ and with $\log|B(t)|$ tight for
$t$ uniform in $[0,Y]$. Here is a justification of the
simultaneous choice. The limits used for \eqref{eq:tight}
give thresholds $\eta_l\downarrow0$ with
$\PP(|B(t)|\le\eta_l)\le2^{-3l-5}$ for every $t$ and all
$X$ sufficiently large depending on $l\ge1$. Require a
fraction at most $2^{-l}$ of such ordinates, for every
$l$ up to a cutoff increasing sufficiently slowly. By
Markov's inequality, the sum of the failure probabilities
and that for the fourth moment is less than one for $C$
large and fixed. This proves the claim.

Take $Kc_1>5$ in \eqref{eq:realize}. Outside a set of
relative measure $o(1)$, $|A(t)|\ge4(1+|B(t)|)$. The
suprema of $A$ and $A'$ on a fixed disc about $t$ are
bounded in mean square over $t$ by \eqref{eq:bt}, since $y$
stays bounded below. For $B,B'$ the analogous bounds follow
from the $b_j$. Consequently for uniform $t$ and bounded $v$,
uniformly on compact sets,
\[
 \frac{P_{X,f}(s+\ii t+v/L)-w}{M}
         =B(t)+\e^{-\ii tL}A(t)\e^{-v}+o_{\Prt}(1).
\]
Here the analytic continuations of the two coefficients
are evaluated at $t-\ii v/L$ before freezing. The real
parts of the model roots in $v$ are now bounded below by
$\log 4$ except on a set of vanishing relative measure,
and they are tight. Use the counting argument of
Section~\ref{sec:groups}, averaging the offset of the
partition over one mesh length to choose good midpoints
from the measure estimate. Translation again preserves
the contours. This proves Theorem~\ref{thm:plateau} for
$y$ separated from zero. The other subsequential case
$y\to0$ was already proved.

\subsection{The prime input}\label{sec:shortprimes}
The condition on the interval exponent is $\theta<2(s+a)-1$.
Guth and Maynard \cite[Corollary~1.4]{GuthMay} allow
$\theta>2/15$ sufficiently close to $2/15$. Apply
their estimate on $[X/2,X]$ with length $\lfloor X^\theta\rfloor$
and a positive exponent margin smaller than $\theta-2/15$.
Their main term then implies \eqref{eq:primecondition}. The lower bound in \cite[Theorem~1.1]{LiPrimes}
uses intervals $[n,n+n^\theta]$ with
$\theta=2/43+\epsilon$ for small fixed $\epsilon>0$.
These have comparable length and we may drop the initial
integer. The extension using \cite[Theorem~1.1]{LiThird}
depends on the lower bound as stated there for
$[n-n^\theta,n]$ with $\theta=1/24+\epsilon$. Apply it
at the right endpoint $n+\lfloor X^\theta\rfloor$ of
the desired interval, omitting $O(X^\theta)$ endpoints
near $X$ and allowing one integer for rounding.
These are separate sufficient inputs for the three ranges
following Theorem~\ref{thm:plateau}.

For completeness we deduce \eqref{eq:primecondition} under
the Riemann hypothesis for every fixed $0<\theta<1$.
Put $\delta=X^{\theta-1}/4$, choose a nonnegative nonzero
smooth $\phi$ compactly supported in $(0,1)$ and write
$\Psi(z)=\int\phi(v)\e^{zv}\dd v$. With $\Lambda$ the
von Mangoldt function and $\sigma=1/2+\epsilon$,
$0<2\epsilon<\theta$, Mellin inversion gives
\[
 \sum_n \Lambda(n)\phi\big(\log(n/x)/\delta\big)
  =x\delta\Psi(\delta)
     +\frac{\delta}{2\pi\ii}\int_{\Re z=\sigma}
        -\frac{\zeta'(z)}{\zeta(z)}\Psi(\delta z)x^z\dd z .
\]
Shift from the line at 2. For large $|t|$ the logarithmic
derivative on the intervening strip is $O_\epsilon(\log |t|)$.
Indeed the disc about $2+\ii t$ of radius $3/2-\epsilon/2$
is free of zeros and poles under the hypothesis. Apply
Harnack and the gradient estimate to the positive harmonic
function $C\log|t|-\log|\zeta|$ there, using polynomial
growth in the strip and the Euler product at the centre.
Polynomial growth here also follows by summing to
$\lceil|t|\rceil$ and one application of Euler summation.
The rapid decay of $\Psi$ justifies the shift.

By Plancherel in $\log x$ the mean square of the integral
term, including its prefactor, on $[X/2,X+1]$ is
\[
            O_\epsilon(X^{1+2\epsilon}\delta L^2)
                         =o((X\delta)^2).
\]
The mean contribution of prime powers of exponent at least
two is $O(X^{1/2}\delta L^2)$ by their number and the
length on which each can contribute. Thus for all but
$o(X)$ integers $m\in[X/2,X]$ we can find $x\in[m,m+1]$
where the primes alone contribute $\gg X\delta$. They all
lie in $(m,m+\lfloor X^\theta\rfloor]$ for large $X$,
as required.

\section{Separating one very large prime}\label{sec:split}

The first length $Y_*$ came from primes alone. To see why all
other indices cannot move the transition to a larger scale,
we have to distinguish two ways of building a number close
to $X$. It can have a prime factor almost as large as $X$,
or it can be split into two factors which are both large.
The second case gives a power saving in the first absolute
moment. In the first we must keep track of the other factor.

Throughout this section assume \eqref{eq:target} and
\begin{equation}\label{eq:range}
       y\ge c_0>0,\qquad X^{d_0-o(1)}\le Y\le X^{d_0+c_1}
\end{equation}
with $c_1>0$ small. Constants in estimates with $y$ bounded
below may depend on $c_0$. Fix an integer $k_0\ge2$.
Take $\eta>0$ with $k_0\eta<d_0/2$ and $2\eta<1-d_0$,
reducing $c_1$ to have $d_0+c_1<1-2\eta$.
Set $\delta=\eta/4$ and
\begin{equation}\label{eq:parts}
 \begin{split}
 \frac{P_{X,f}(s+\ii t+z)-w}{M}
       &= B_t(z)+\e^{-Lz} C_t(z),\\
 C_t(z)&=\frac{\alpha}M
     \sum_{\substack{p>\Xt\\mp\le X}}d_\alpha(m)f_t(m)f_t(p)
                (mp)^{-s}\left(\frac X{mp}\right)^z,\\
 D_{\pm,t}(z)&=\sum_{n\le X^\delta} d_{\pm\alpha}(n)
                                    f_t(n)n^{-s-z},
 \qquad f_t(n)=f(n)n^{-\ii t}.
 \end{split}
\end{equation}
Thus $B_t$ includes the subtraction of the target. Each
$p>\Xt$ is the only such factor of $mp\le X$ and cannot
divide $m$, which explains the factor $\alpha=d_\alpha(p)$.
The earlier $B_t,A_t$ in \eqref{eq:binomial} were used only
in the construction there.

\begin{prop}\label{prop:parts}
Let $b_0,u_0>0$ be fixed. For sufficiently small $\gamma>0$
there exists $c_2>0$ such that, writing $z=x+\ii u$ and
$\rho=2k_0/(k_0+1)$, we have
\begin{align}
 \norm{\sup_{|x|\le\gamma}|C_t(z)|}_{\rho,t}
                                &\ll y^{-1/2},\label{eq:Cfixed}\\
 \Et\sup_{-\gamma\le x\le b_0}
       \left|B_t(z)-\frac{D_{+,t}(z)-w}M\right|
                                &\ll X^{-c_2},\label{eq:Bshort}\\
 \Et\sup_{\gamma\le x\le b_0}|\e^{-Lz} C_t(z)|
                                &\ll X^{-c_2},\label{eq:Caway}\\
 \Et\sup_{-\gamma\le x\le b_0}
              |D_{+,t}(z)D_{-,t}(z)-1|
                                &\ll X^{-c_2}.\label{eq:inverse}
\end{align}
All suprema also impose $|u|\le u_0$. The two sections
have bounded moments of order $2k_0$ of the supremum on
the rectangle of \eqref{eq:inverse}. In \eqref{eq:Cfixed}
the part with $m>T$ has the extra factor
$T^{-1/2+\epsilon}$ for each fixed $\epsilon>0$.
These bounds are uniform in the initial ordinate and in $f$.
\end{prop}

\subsection{Separating inequalities}
We use two ways to remove a cutoff while preserving the mean
value estimates. On $m\sim A$ with $A$ a power of two, write
\begin{equation}\label{eq:df}
   \one_{m\le X/p}=\sum_{j=0}^{A-1} c_j(p)\e^{2\pi\ii jm/A},
       \qquad |c_j(p)|\ll (1+\min(j,A-j))^{-1}.
\end{equation}
This is the discrete Fourier expansion of an initial segment
on the $A$ consecutive integers, with the geometric sum
bound. A cutoff $m\le X/(dp)$ for fixed $d$ works as well.
The cost in absolute sums is $O(\log(2A))$.

Alternatively, to compare two integers of size $O(X^2)$,
use their difference modulo an integer larger than twice
the range of differences. The sign condition is an interval
on that cyclic group, with Fourier coefficients of total
modulus $O(L)$. To compare $uv$ with a fixed real $q$
we may compare $u$ with $\lfloor q/v\rfloor$ instead,
for $u,v\ge1$, capping the latter at a sufficient upper
bound. Equalities and strict inequalities work in the same
way. Each resulting multiplier separates into factors of
modulus at most one on the two variables, with no dependence
on the ordinate.

\subsection{A small cofactor}
For $m\sim A$, $p\sim D$ with $AD\le X$, separate $mp\le X$
by \eqref{eq:df}. Before taking suprema apply the estimates
on a slightly larger rectangle. In the $m$ variable use
\[
 \norm{\sum_{m\sim A}d_\alpha(m) f_t(m)m^{-s}
                 (A/m)^z\xi_m}_{2k_0,t}
                  \ll A^{1/2-s}(\log(2A))^{C_{k_0,\alpha}},
                       \qquad |\xi_m|\le1
\]
for factors independent of $t$. The power $k_0$ has length
$(2A)^{k_0}\ll Y$. Apply \eqref{eq:mean} and bound its
coefficients as in \eqref{eq:torus}. For fixed $\beta>0$,
$\sum_{n\le v} d_\beta(n)^2\ll_\beta v(\log(2v))^{O_\beta(1)}$
by evaluating the Euler product at $1+1/\log(2v)$.
In $p$ use \eqref{eq:bt}, since $D/Y$ exceeds a fixed power
of $X$. H\"older and the triangle inequality give a bound
in $L^\rho$ of
\[
       \ll y^{-1/2} A^{-1/2}(\log(2A))^{C}
                  (AD/X)^{1-s-x}
\]
including the factor $(X/(AD))^x$ from \eqref{eq:parts}.
Take $2\gamma<1-s$. The sum in $D$ is geometric and the
sum in $A$ gives the stated tail even with a partial first
dyadic interval. Use \eqref{eq:sub} to obtain \eqref{eq:Cfixed}.

\subsection{Two large factors}
For \eqref{eq:Bshort} we can ignore the target, which cancels.
For $X^\delta<n\le X^{1-\delta}$ the mean absolute value
on a dyadic range $D$ is at most
\begin{equation}\label{eq:meansplit}
 M^{-1}X^{o(1)}
 \left(D^{1/2-s-x}+\frac{D^{1-s-x}}{\sqrt Y}\right)
\end{equation}
by \eqref{eq:mean}. At $x\ge0$ the first term saves a
power by $s>1/2$, and the second by
$X^{1-s}/(M\sqrt Y)=L/\sqrt y$ and $D\le X^{1-\delta}$.
Both savings persist for $x\ge-2\gamma$ if $\gamma$ is
sufficiently small.

For $X^{1-\delta}<n\le X$ all of whose prime factors are
$\le\Xt$, take prime factors in descending order, including
multiplicities, until their product $u$ first reaches
$X^\delta$. Write $n=uv$. Then
\[
        X^\delta\le u\le X^{1-3\delta},\qquad v>X^{2\delta}.
\]
Writing $P^-$ for the smallest prime factor, the precise
conditions in addition to the bounds on $n$ and its primes are
\[
              u/P^-(u)<X^\delta\le u,\qquad P^-(u)\ge P^+(v).
\]
These determine the pair uniquely, even if the last prime
is repeated. In the strict case $d_\alpha(uv)$ factors.
In case of equality, split according to the multiplicities
$i,j$ of the common prime in the two factors. Multiply
$d_\alpha(u)d_\alpha(v)$ by
\[
                    \frac{d_\alpha(p^{i+j})}
                         {d_\alpha(p^i)d_\alpha(p^j)} .
\]
This ratio depends only on $i,j$ and is at most a fixed
power of $1+L$ since $d_\alpha(p^i)\asymp_\alpha(1+i)^{\alpha-1}$.
There are $O(L^2)$ pairs. The conditions on the product
and the two extreme prime factors separate as above at a
total cost of a power of $L$.

On dyadic ranges $u\sim D_1,v\sim D_2$ apply Cauchy--Schwarz
in $t$ and \eqref{eq:mean} separately. The bound is
\[
    M^{-1}X^{o(1)}\prod_{j=1}^2
       \left(D_j^{1/2-s-x}+\frac{D_j^{1-s-x}}{\sqrt Y}\right).
\]
At $x=0$ the product of the first terms saves a power as
before. Including the normalization, the product of the
second terms is $\ll X^{o(1)}L/\sqrt{yY}$ and the cross
terms are $\ll X^{o(1)}L/\sqrt{y\min(D_1,D_2)}$.
All save powers uniformly on a slightly enlarged rectangle
after decreasing $\gamma$. This proves \eqref{eq:Bshort}
by \eqref{eq:sub}.

For \eqref{eq:Caway} apply \eqref{eq:meansplit} to the
original indices with $n>\Xt$ and $x\ge\gamma/2$.
For \eqref{eq:inverse} the convolution is exact through
$X^\delta$, and the remaining coefficients up to
$X^{2\delta}$ are bounded by $d_{2\alpha}$. The mean square
saves a power since $X^{2\delta}\ll Y$ and $s-2\gamma>1/2$.
The moments of the individual sections follow in the same
way from $X^{k_0\delta}\ll Y$ and \eqref{eq:torus} applied
to the coefficient majorant. This finishes the proof of
Proposition~\ref{prop:parts}.

\subsection{The logarithm before truncation}\label{sec:logsection}
A second cancellation will let us work directly with
the logarithm of either section. Put $N=X^\delta$ and write
\[
     \cJ_{A,t}(z)=\alpha\sum_{p^l\le A,\ l\ge1}
                 \frac{f_t(p)^l}{l p^{l(s+z)}} .
\]
On each fixed rectangle in $\Re z>1/2-s$, except with
probability $O(X^{-c})$ for some $c>0$, there are logarithms
such that
\begin{equation}\label{eq:logsection}
       \log D_{\pm,t}(z)=\pm\cJ_{N,t}(z)+O(X^{-c}),
\end{equation}
also after any fixed number of derivatives, decreasing $c$
if necessary. Only $N^2/Y\ll1$ is needed here.

Indeed the coefficients of
$D_{\pm,t}'\mp \cJ_{N,t}'D_{\pm,t}$ vanish through $N$ by
logarithmic differentiation of the Euler factors. The rest
have indices at most $N^2$ and are bounded by
$d_\alpha(n)\log n$ after removal of $f_t(n)n^{-s-z}$.
For this bound use the same identity with positive
coefficients for the absolute majorant. Thus
\eqref{eq:mean} and \eqref{eq:sub} give a power saving in
the second moment of the supremum on any slightly enlarged
rectangle. The proof of \eqref{eq:inverse} gives the same
saving for the inverse relation there. We can therefore
divide by $D_{\pm,t}$ and retain a power saving off an
exceptional set as stated, using also the bounded second
moment of the supremum of $D_{\mp,t}$.

Extend the rectangle to a large fixed real part on the
right. On this edge absolute convergence gives
\eqref{eq:logsection}, by comparison with the full product
with phases $f_t$ and its logarithm. Continue these logarithms
to the rectangle, where the inverse relation precludes
zeros. Integration of the derivative estimate along
horizontals proves the formula. Cauchy's estimates give
the derivative assertions.

\section{A local law at the first transition}
\label{sec:transition}

The argument so far also describes positions on the scale
$1/L$. It is useful to know precisely what remains to be
optimized at a fixed value of $y$.

\subsection{The slow part on a unit interval}
Under \eqref{eq:range}, the random analytic function $D_{+,t}$
converges in law on compact subsets of $\Re z>1/2-s$ to
$G(s+z)$, uniformly with respect to the origin and $f$.
Indeed first truncate to a fixed length. The prime phases
up to that length converge jointly to Haar measure by the
character argument of Section~\ref{sec:counts}, uniformly
in the starting phases. Then use \eqref{eq:mean} and
\eqref{eq:sub} up to $X^\delta$, and \eqref{eq:torus} for
the limit. On each compact set the tails tend to zero in
mean square of the supremum in this order of limits.

Passing to a subsequence, $w$ has a finite limit $w_0$ or
$|w|\to\infty$ with $w/|w|$ convergent. By
\eqref{eq:Bshort}, $B_t$ converges on the relevant rectangles
to
\begin{equation}\label{eq:slowlimit}
     B_\infty(z)=
        \frac{G(s+z)-w_0}{\max(1,|w_0|)}
          \quad\text{or}\quad -\lim w/|w|,
\end{equation}
respectively. We will use the almost sure absence of zeros
of this limit on any fixed line segment in its domain.
For a nonzero finite target, $\PP(|G(z)-w_0|\le r)\ll r^2$
for small $r$, uniformly on compacts. A joint version and
proof are given in Lemma~\ref{lem:joint}. On the event that
the derivative is bounded by $K$, a mesh of step $r$ on
the segment thus gives probability $O_K(r)$ of a zero.
Let $r$ tend to zero and then $K$ to infinity. The other
targets follow from nonvanishing or the constant limit.

\subsection{Distribution of the real parts}
Let $t$ be uniform on $[U,U+Y]$. The pair
$(B_t(0),C_t(0))$ is tight by Proposition~\ref{prop:parts}.
The following statement concerns any subsequential law
$(B,A)$ of that pair. In particular $\PP(B=0)=0$.
Set $\Lambda=\log|A/B|$, with $\Lambda=-\infty$ for $A=0$.

\begin{prop}\label{prop:boundarylaw}
Under \eqref{eq:range}, along such a subsequence, for any
continuous compactly supported $\chi$ on $\R$,
\begin{equation}\label{eq:boundarylaw}
 \frac{2\pi}{YL}\sum_{\substack{P_{X,f}(z)=w\\U<\Im z\le U+Y}}
          \chi\big(L(\Re z-s)\big)
             \longrightarrow \EE\big[\chi(\Lambda)\one_{A\ne0}\big].
\end{equation}
Moreover, on every bounded strip of width $b>0$ to the right,
\begin{equation}\label{eq:ties}
 \PP(|A|>|B|)\le\liminf\frac{2\pi n_f(w;U,Y)}{YL}
 \le\limsup\frac{2\pi n_f(w;U,Y)}{YL}\le\PP(|A|\ge|B|).
\end{equation}
\end{prop}

\begin{proof}
For $v$ in a fixed compact set, \eqref{eq:parts} evaluated
at $z=v/L$ differs from $B_t(0)+C_t(0)\e^{-v}$ by a term
tending to zero in probability in the supremum norm.
Indeed both slow coefficients have tight suprema on a fixed
disc, so Cauchy's estimate applies. Thus the functions on
the $v$ scale converge in law locally uniformly to
$B+A\e^{-v}$, which is almost surely not identically zero.
Counting measures of zeros converge on continuous compact
tests by the argument principle on small circles about the
finitely many relevant zeros.

Take a nonnegative continuous compactly supported $\psi$ of
integral one on $\R$ with
$\sum_{j\in\Z}\psi(u+2\pi j)=1/(2\pi)$, for example the
convolution of the uniform density on $[0,2\pi]$ with a
continuous compactly supported probability density. Test in
the $v$-plane with $\chi(\Re v)\psi(\Im v)$. The limiting
integral is $\chi(\Lambda)/(2\pi)$ if $A\ne0$ and zero
otherwise.

We justify taking expectations. For each $\eps>0$, apart
from a set of centres $t$ of probability $<\eps$, the moduli
of $B_t,C_t$ on a small fixed rectangle are at most a fixed
$K$, and $|B_t(\ii u)|\ge1/K$ for $|u|\le2$. The same
assertion holds with a larger rectangle and $|u|\le 4$
by \eqref{eq:slowlimit} and \eqref{eq:Cfixed}. Choose $K$
using the larger rectangle. On the first good set the number
of roots meeting the test is bounded in terms of $K$ and the
support. For example, choose a centre at a sufficiently large
fixed positive real $v$, where the constant term dominates
by Cauchy's estimate and the exponential decay, and apply
Jensen on two fixed discs in $v$.

If the first bounds fail at $t$, the enlarged ones fail at
every $t'$ with $|t-t'|\le1$. Indeed vertical shifts translate
$B_t$ and translate $C_t$ up to a unit scalar. On any unit
interval of centres the integral of the absolute test sum
is $O(1)$, since each of $O(L)$ zeros in a fixed strip can
enter for at most $O(1/L)$ time. Cover the bad centres by
unit intervals meeting them, on a fixed unit grid. These
intervals lie inside the enlarged bad set, except for the
two endpoint intervals. The contribution to the expectation
is $O(\eps+1/Y)$. This proves uniform integrability. Averaging
the test in $t$ weights each point away from the two endpoints
by $\chi(L(\Re z-s))/(YL)$. The endpoints contribute
$O(1/Y)$, proving \eqref{eq:boundarylaw}.

No positive fraction of the normalized count can escape to
the right of every compact set on the $L$ scale. To see this,
use the same high-probability bounds for $B_t,C_t$ on the
unit cell and Cauchy's estimate on a slightly larger rectangle.
For some $\delta_K\in(0,\gamma)$ the slow part is then
bounded below by $1/(2K)$ up to real displacement $\delta_K$.
A root with $0\le x\le\delta_K$ must have
$Lx\le\log(2K^2)$. Farther right, on the fixed rectangle
$\delta_K\le x\le b$, the full normalized function converges
in law to \eqref{eq:slowlimit} by \eqref{eq:Cfixed} and
\eqref{eq:Caway}. Its count is tight by the absence of
boundary zeros. The unit bound $O(L)$ and averaging in $t$
give a normalized contribution $o(1)$ there, and the bad
cells contribute $O(\eps)$. Approximate the desired interval
by continuous functions from inside and outside in
\eqref{eq:boundarylaw} and let $\eps$ decrease. This gives
\eqref{eq:ties}, including the possible tie at zero displacement.
\end{proof}

When $y\to\infty$ within \eqref{eq:range}, $A=0$ almost surely
by \eqref{eq:Cfixed}. This proves the last line of
Theorem~\ref{thm:first} in that range. If $Y$ exceeds it,
partition into intervals of lengths between $Y_*L$ and $2Y_*L$.
The estimates just proved hold uniformly on this family
by extraction. Section~\ref{sec:one} handles the unbounded
strip. This completes the proof of Theorem~\ref{thm:first}.
At a bounded positive ratio the joint law in
\eqref{eq:boundarylaw} may depend on the phases. We have
made no assumption of independence between its coordinates.

\section{The joint law of a value and its velocity}
\label{sec:joint}

We turn to Theorem~\ref{thm:nonzero}. All constants in this
part may depend on the compact annulus $r_0\le |w|\le r_1$.
We work on a fixed bounded strip as explained in
Section~\ref{sec:one}. A derivative is the complex derivative,
so its modulus is also the speed of the value under vertical
translation.

\begin{lem}\label{lem:joint}
Fix a compact set $K$ in $\Re z>1/2$.
There is a finite set of primes $S$ such that conditionally
on all the phases outside $S$, for $z\in K$,
\begin{equation}\label{eq:jointupper}
 \PP\big(|G(z)-w|\le a_1,\ |G'(z)|\le b_1\mid U_{p\notin S}\big)
                  \ll a_1^2\min(1,b_1^2)
\end{equation}
for $0<a_1\le r_0/2$ and $b_1>0$. The condition on the
derivative can be omitted with the factor 1.

For a fixed $z_0$ with $1/2<\Re z_0<1$, there are constants
$T_0,c_0>0$ such that for $0<a_1,b_1\le c_0$,
\begin{equation}\label{eq:jointlower}
 \begin{split}
 \PP\big(&5a_1/4<|G(z_0)-w|<7a_1/4,\
          5b_1/4<|G'(z_0)|<7b_1/4,\\[-2pt]
          &\hspace{42mm}\sup_K|G|\le T_0\big)
                                  \gg a_1^2 b_1^2 .
 \end{split}
\end{equation}
The lower bound also holds with $G'(z_0)$ replaced by
$G'(z_0)-v_0$ for any fixed complex $v_0$, with constants
allowed to depend on it.
\end{lem}

\begin{proof}
Work first with $(\log G,(\log G)')\in\C^2$. Absorb the
imaginary part of $z$ in the phases and put $\sigma=\Re z$.
Choose twelve primes with $\log p_j$ between $jD$ and
$jD+1$, $1\le j\le12$, for large fixed $D$. In a unit real
direction represented by $(\lambda,\mu)\in\C^2$ the projection
from $p$ has leading term
\[
              \alpha p^{-\sigma}
               \Re\big((\lambda-\mu\log p)\e^{\ii\vartheta}\big).
\]
The remainder has $C^2$ norm in $\vartheta$ at most
$C_K p^{-2\sigma}(1+\log p)$. All but at most one of the
numbers $|\lambda-\mu\log p_j|$ exceed a small absolute
constant. Indeed two exceptions of size $<c$ imply
$|\mu|\le 2c/(D-1)$ and hence $|\lambda|=O(c)$, contradicting
unit norm for small $c$.

For each of these eleven primes the error in $C^2$ is
small compared with the amplitude of the sinusoid. On a
bounded number of arcs either the first derivative is bounded
away from zero, with second derivative bounded, or the second
derivative is bounded away from zero. The constants here may
depend on $S=\{p_1,\ldots,p_{12}\}$ and $K$. Integration by
parts on the former arcs and the second derivative estimate
on the latter give decay $O((1+|\xi|)^{-1/2})$ of a single
characteristic function along this direction. For the latter
estimate one can remove the set where the first derivative
of the projection is smaller than $|\xi|^{-1/2}$ in modulus,
then integrate by parts using monotonicity. The product has
decay $O((1+|\xi|)^{-11/2})$, integrable in four dimensions.
Thus the contribution of $S$ has bounded density on a fixed
compact set. This proof remains valid if the local expansions
at the primes of $S$ are truncated at any degrees at least
one, a fact we will need below.

Conditionally on the other phases the log pair just translates
this law. Exponentiation in the first coordinate requires
only a bounded number of branches on the translated compact
set. When $|G-w|\le a_1$ the second coordinate is multiplied
by $G$ of modulus at least $r_0/2$ in passing to $G'$.
This proves \eqref{eq:jointupper}.

For the lower bound we need support as well as a regular
density. Reserve four large primes, two between $P$ and
$2P$ and two between $P^2$ and $2P^2$, for a sufficiently
large fixed $P$. Give the two phases in each pair the
values $1,\ii$ after rotation by the ordinate of $z_0$.
The real Jacobian of their sum in the two log coordinates
is invertible. Indeed, after division of each column by
$\alpha p^{-\Re z_0}$ and of the second complex coordinate
by $\log P$, the limiting columns are $(v,-v),(v,-2v)$
for $v=\ii,-1$. By local inversion these four primes give
a density bounded below on an open ball.

The sum from the remaining primes has full support in $\C^2$.
Fix its first primes up to a very large $Q$. Beyond $Q$ the
terms of order at least two have arbitrarily small absolute
sum and the linear terms have arbitrarily small sum of
squared norms. On the other hand the sum of the discs
\[
          \alpha p^{-\Re z_0}(1,-\log p)
                       \{v\in\C: |v|\le1\},
                        \qquad Q<p\le Q',
\]
contains a ball of any prescribed radius about zero for
$Q'$ large. Indeed their support functions sum to a quantity
tending to infinity in every unit direction by the factors
$|\lambda-\mu\log p|$ and $\sum_p p^{-\Re z_0}=\infty$.
The divergence is uniform by monotonicity and compactness.
The separating hyperplane theorem now gives the inclusion.
Realize the chosen points of the discs as means of independent
circle variables, leaving uniform phases beyond $Q'$. The
sum is close to the desired point with positive probability
by the variance bound. This also puts the point in the
support for the original law. One can approximate the finitely
many chosen phases by open arcs, and the independent remaining
tail has positive probability of being small.

Use this support to translate the first ball to cover a
neighbourhood of $(\log w,v_0/w)$. On the translating event
one may impose a sufficiently large fixed bound on the
remaining product on $K$, retaining positive probability
by almost sure finiteness. The reserved factors are uniformly
bounded on $K$. The map $(u,v)\mapsto(\e^u,\e^u v)$ is
locally invertible. We have thus bounded the density from
below on a neighbourhood of $(w,v_0)$, even with the
restriction on the supremum. Cover the compact set of
targets by finitely many smaller neighbourhoods and take
the largest required bound on the supremum. Integrating
on the two annuli proves \eqref{eq:jointlower}.
\end{proof}

\subsection{Length of a passage}
We will also need an upper estimate for the time during
which an analytic function is small and moving quickly.
Use the variable $z$ centred at $s+\ii t$. Choose a large
fixed $r$ so that a disc centred at $r-s$ with closure in
$\Re z>1/2-s$ contains a neighbourhood of
$[0,b]+\ii[-3,3]$. This is possible since $s>1/2$ and
$b$ is now finite. Take several such discs, strictly
nested with fixed gaps, also for the alternative centre
$r+1-s$ from Section~\ref{sec:counts}.

\begin{lem}\label{lem:analytic}
Suppose $F_0$ is analytic on these discs, has modulus at
least a fixed $c>0$ at one of the centres and modulus at
most $T_0\ge2$ on the largest discs. Put $N_0=1+\log T_0$.
Then
\begin{equation}\label{eq:visitlength}
 |\{u\in[-2,2]: |F_0(\ii u)|\le a_1,\
                         |F_0'(\ii u)|\ge b_1\}|
                   \ll N_0^2 a_1/b_1.
\end{equation}
Also, in the slightly enlarged rectangle above there are
$O(N_0)$ relevant zeros $\rho$, counted with multiplicity,
such that away from their discs of radius $\delta_1<1/2$,
\begin{equation}\label{eq:minimum}
              |F_0(z)|\ge\exp(-C N_0\log(2/\delta_1)).
\end{equation}
\end{lem}

\begin{proof}
Take an intermediate disc about the chosen centre with
no zero on its circumference, varying its radius in a
fixed interval. The zeros inside it are the $\rho$ in the
statement. Jensen on the larger disc bounds their number.
Divide by the Blaschke product of these zeros on the
intermediate disc. The logarithm of $T_0$ minus the log
modulus of the quotient is positive harmonic with value
$O(N_0)$ at the centre. By Harnack and a gradient estimate,
its value and first derivatives are $O(N_0)$ on a smaller
disc. Reinstating the factors gives \eqref{eq:minimum} and
\[
           |F_0'(z)/F_0(z)|\le C N_0+\sum_\rho|z-\rho|^{-1}
\]
where the quotient is defined. In \eqref{eq:visitlength}
we can assume $b_1/a_1>2C N_0$. Each point counted then
lies within $O(N_0a_1/b_1)$ of one of the zeros. Summing
the lengths gives the bound.
\end{proof}

\section{Realizing visits at many different speeds}
\label{sec:visits}

For the proof of Theorem~\ref{thm:nonzero} when $y\to\infty$
it will suffice to work in the range
\begin{equation}\label{eq:Hrange}
   H=\log y\to\infty,\quad H\le(3/2+\nu)\log L,\qquad
   0<\nu<\min(1/32,(s-1/2)/4).
\end{equation}
The passage to all larger heights will be by a partition.
Write
\begin{equation}\label{eq:epsilon}
          \varepsilon=\e^{-H},\qquad
          \Delta=(\varepsilon/H)^{1/3}.
\end{equation}
In particular $\Delta\gg L^{-1/2-\nu}$ and $L\Delta\to\infty$.
Here $\varepsilon$ denotes a specific small quantity.
For fixed small exponents we use other letters or $\epsilon$.

\subsection{Selecting separated centres}
Reserve the primes $\cP_X$ and take all other prime phases
independent and uniform. Write
\[
         F_0(z)=\sum_{\substack{n\le X\\P^+(n)\le X/2}}
                     d_\alpha(n) f(n)n^{-z}-w.
\]
For each power of two $b_1$ between $\Delta^{1/4}$ and a
sufficiently small fixed constant put $a_1=\Delta/b_1$.
There are $\asymp H$ such pairs, and $a_1/b_1^2\to0$
uniformly. At $v\in[2,Y-2]$ ask for
\begin{equation}\label{eq:visits}
 a_1\le |F_0(s+\ii v)|\le2a_1,\qquad
 b_1\le |F'_0(s+\ii v)|\le2b_1
\end{equation}
and a fixed upper bound for $|F_0|$ on the translated discs
used in Lemma~\ref{lem:analytic}, including a margin to
bound the second derivative near $s+\ii v$.

For a single $v$ the probability of success is $\gg\Delta^2$
by Lemma~\ref{lem:joint}. Indeed complete the phases by
independent uniform ones and compare with $G$ at this
ordinate. Every missing index exceeds $X/2$, giving an error
$O(X^{-c})$ in the second moment of the supremum and of
the derivative, by \eqref{eq:torus}. This is sufficient
for the margins in \eqref{eq:jointlower} and for the size
of its probability. All the compacts have been fixed before
this comparison.

Integrate over $v$ and add over the pairs. There exists one
choice of the unreserved phases for which the sum of the
lengths is $\gg Y H\Delta^2$. Divide the time interval into
unit intervals on the integer grid. If a pair occurs in one
of them, apply Lemma~\ref{lem:analytic} centred in height
at one successful $v$, with the anchor supplied by the
first two terms of $F_0$. Its total length in that interval
is $O(a_1/b_1)=O(a_1^2/\Delta)$. Keep a point for the
largest $a_1$ that occurs. The squared sizes of all the
other pairs there sum to $O(a_1^2)$ by a geometric series.
Keeping one class of interval indices modulo three, we
obtain separated $t_j$ with associated $a_j,b_j$ for which
\[
                 \sum_j a_j^2\gg YH\Delta^3=Y_* .
\]
This is where overlap of visits at the different speeds
is accounted for. No independence along the interval has
been used. By stopping at the first crossing we may arrange
\begin{equation}\label{eq:subsetmass}
          c_*Y_*\le S=\sum_j a_j^2\le2c_*Y_*
\end{equation}
for any sufficiently small fixed $c_*>0$, since $Y_*\to\infty$
and the $a_j$ are bounded.

\subsection{Paying for the visits in one choice of phases}
For the remaining primes use
\[
        A_j(z)=\alpha\sum_{X/2<p\le X}\omega_p p^{-s-\ii t_j}
                                           (X/p)^z .
\]
The first hypothesis of Lemma~\ref{lem:align} holds on the
unit disc with $Q=\sqrt{Y_*}$ by \eqref{eq:sample} and
boundedness of $M$. The second follows from
$\alpha\sum_{p\in\cP_X}p^{-s}\asymp\sqrt{Y_*}$ by the prime
number theorem. Hence on a set carrying a positive fraction
of $S$, the same phases give
\[
           |A_j(0)|\gg c_*^{-1/2}a_j,\qquad
           A_j^*\ll c_*^{-1/2}a_j .
\]
On $|z|\le c_2 a_j/b_j$, Taylor's formula with the uniform
bound for the second derivative gives
\[
       |F_0(s+\ii t_j+z)|\asymp a_j,\qquad
       |F'_0(s+\ii t_j+z)|\ll b_j
\]
for $c_2$ small, since $a_j/b_j^2=o(1)$. On the same disc
$|A_j(z)|\asymp c_*^{-1/2}a_j$. Choose $c_*$ small enough
for the ratio of the moduli to exceed 2. Its complex
quotient has logarithmic derivative
$O(1+b_j/a_j)=o(L)$. Take $h=c_2 a_j/(4b_j)$ in
\eqref{eq:local}. Since $L a_j/b_j\gg L\Delta\to\infty$,
any fixed $C_0$ required there is permitted for large $X$.
In
\[
          F_0(s+\ii t_j+z)+\e^{-Lz} A_j(z)
\]
we obtain $\gg L a_j/b_j$ simple zeros in disjoint regions
for different $j$, all with real displacement in $(0,C/L)$.
Translation preserves them. The total is at least
\begin{equation}\label{eq:visitlower}
              c\,\frac{L}{\Delta}\sum_{j\in\cI}a_j^2
                    \gg YL H\Delta^2 .
\end{equation}
We will count the other points on this very same interval
in Section~\ref{sec:interior}.

\section{A weight for the cofactors}\label{sec:weights}

In the upper bound one would like to use the squared amplitude
in \eqref{eq:budget} for all large indices. Estimate
\eqref{eq:Cfixed} has an exponent strictly below two. Replacing
it by an estimate with an unspecified logarithmic loss would
also lose the logarithm in \eqref{eq:balance}. Instead we
factor the bound into a weight from the small indices and
a quantity controlled in mean square. The next section
estimates the weight on visits near $w$.

We will prove the upper bound for all $w\in\C$ at once.
Throughout Sections~\ref{sec:weights}--\ref{sec:surplus}
use the common lengths of Theorem~\ref{thm:absolute}. Put
\begin{equation}\label{eq:Hcommon}
 H_0=\log(Y/Y_0)\to\infty,\quad H_0\le(3/2+\nu)\log L,\quad
 \varepsilon_0=\e^{-H_0},\quad
 \Delta_0=(\varepsilon_0/H_0)^{1/3}.
\end{equation}
For a compact annulus $H-H_0$ is bounded. For the separation
of the indices apply Proposition~\ref{prop:parts} to $P_{X,f}$
at target zero with $k_0=2$, before subtracting $w$. Use a fixed
rectangle $|\Re z|\le\gamma$, $|\Im z|\le u_0$ with $u_0$
sufficiently large, say 5. Write $D=D_{+,t}$ and let $\cC$ be $C_t$ of
\eqref{eq:parts} taken with normalizing factor 1.
Let $K$ contain the discs of Lemma~\ref{lem:analytic} with
fixed margins and let $T=L^A$ for a large fixed $A$. For
dyadic $D_1\le T$ and integers $0\le j<D_1$ define
\begin{align*}
 P_{D_1,j}(z)&=\sum_{\substack{m\sim D_1\\m\le T}}
    d_\alpha(m) f_t(m)m^{-s}(D_1/m)^z\e^{2\pi\ii jm/D_1},\\
 W_1&=\sum_{D_1\le T} D_1^{s-3/4}
            \max_{j<D_1}\sup_z |P_{D_1,j}(z)|,\\
 W&=C_0\left(1+W_1+
       \sup_{z\in K}\left|\sum_{n\le T}d_\alpha(n) f_t(n)n^{-s-z}
                              \right|\right).
\end{align*}
Here $K$ is in the displacement variable, so
$\inf_{z\in K}\Re(s+z)>1/2$, and the supremum in $W_1$
is on the rectangle. In this section and the next, sums
over ranges such as $D_1$ run through powers of two.
Take $C_0$ large and fixed.

\begin{lem}\label{lem:weight}
For sufficiently large fixed $A$, there is $E(t)\ge0$ with
$\Et E(t)^2\ll\varepsilon_0$ such that, except with probability
$O(L^{-20})$,
\begin{equation}\label{eq:weightedC}
    \sup_z|\cC(z)|\le W E(t)+L^{-10}.
\end{equation}
On the same good set, $W$ bounds the suprema of $|D|$ and
$|D-w|/M$ on the discs and that of $|D'|$ on slightly smaller
discs. Here and below $M=\max(1,|w|)$ in the estimates
for the analytic functions.
\end{lem}

\begin{proof}
The terms $m>T$ have $L^{4/3}$ norm of the supremum
$\ll\sqrt{\varepsilon_0}\,T^{-1/2+o(1)}$ by \eqref{eq:Cfixed}.
With $A$ large this allows the stated exceptional set.
For $m\le T$, $p\sim D_2$, separate $mp\le X$ by \eqref{eq:df}.
Bound the $m$ sum by $W D_1^{3/4-s}$. What remains is a
positive majorant obtained by taking the supremum in $z$
of the modulus of each prime sum and using
$(X/(D_1D_2))^\gamma$ for the scaling factor.
This defines $E$ after including $D_1^{3/4-s}$ and the
fixed constants. By \eqref{eq:bt} its norm in $L^2$ is
\[
 \ll \sqrt{\varepsilon_0}
       \sum_{D_1\le T} D_1^{-1/4}\log(2D_1)
       \sum_{D_2\le X/D_1}(D_1D_2/X)^{1-s-\gamma}
                     \ll \sqrt{\varepsilon_0} .
\]
The logarithm comes from summing the coefficient bound
in \eqref{eq:df}. Finally the terms of $D$ beyond $T$
have norm of the compact supremum in $L^2$ as small as
$L^{-100}$ by \eqref{eq:mean}, \eqref{eq:sub} and
$X^\delta\ll Y$, on increasing $A$. Cauchy's formula
gives the assertion about the derivative.
\end{proof}

We record the precise estimate for this weight. It will
be proved before we use it. Let
$r_L=L^{-1/2-\nu}$, with $\nu$ from \eqref{eq:Hrange}.
\begin{prop}\label{prop:weighted}
There is an event $\cA$ with $\Prt(\cA^c)\ll L^{-20}$
on which the preceding lemma holds and for which, for
every fixed even $q\ge12$, uniformly in $|u|\le2$,
$w\in\C$, $r_L\le a_1\le1/8$ and $b_1\ge r_L$,
\begin{equation}\label{eq:weighted}
 \Et W^q\one_{\cA}
     \one_{\{|D(\ii u)-w|\le a_1,\ |D'(\ii u)|\le b_1\}}
                         \ll_q a_1^2\min(1,b_1^2).
\end{equation}
We can omit the derivative condition with the factor 1,
and $\Et W^q\ll_q1$ without restrictions. Any fixed positive
multiple of $r_L$ can replace $r_L$ at the lower ends.
\end{prop}

\section{Transferring the weighted joint law}
\label{sec:fourier}

\subsection{Keeping the weight in a Fourier comparison}
Put
\[
     \cJ_t(z)=\alpha\sum_{p^l\le T,\ l\ge1}
                  \frac{f_t(p)^l}{l p^{l(s+z)}},
       \qquad (\cJ,\cK)=(\cJ_t(\ii u),\cJ_t'(\ii u)).
\]
In expectations on the torus replace $f_t(n)$ by $U_n$
in every expression, including the weights. For
$P(t)=\sum_{n\le T}b_n f_t(n)$ with
$\sum|b_n|\ll L^{C_1}$ and fixed even $q$, we claim
\begin{equation}\label{eq:weightedCF}
 \Et |P|^q\e^{\ii\langle\xi,(\cJ,\cK)\rangle}
    =\ET |P|^q\e^{\ii\langle\xi,(\cJ,\cK)\rangle}
                    +O(\e^{-c_2 L})
\end{equation}
uniformly for $\xi\in\R^4$, $|\xi|\le L^{1/2+2\nu}$.
The scalar product is real. All constants may depend on the
fixed $A,C_1,q,\nu$.

Take $m=\lfloor c_3 L/\log L\rfloor$, with $c_3>0$ to be
chosen small. On the torus both $\cJ$ and $\cK$ have norm
in $L^{2m}$ at most $C m^{1-s}\log(2m)$. Indeed take the
absolute sum of the higher prime powers and of the linear
terms for $p\le m$. For the remaining linear terms use
\[
       \norm{\sum_p a_p U_p}_{2m,\T}
          \le\sqrt m\left(\sum_p |a_p|^2\right)^{1/2}
\]
by the multinomial expansion and $m!\le m^m$. Here
$|a_p|\ll(\log p)p^{-s}$. The same moment bound holds
in height by \eqref{eq:mean} applied to the $m$th power,
of length $T^m\ll Y$.

Expand the oscillatory exponential to degree $2m-1$.
By the real Taylor remainder, its weighted error in either
average is at most
\[
         L^{O(1)}(C|\xi|m^{-s}\log(2m))^{2m}
                                \ll \e^{-c_4 L},
\]
since $s>1/2+2\nu$. In the retained terms the sum of
absolute coefficients is at most
$\exp(O_A(m\log L)+O_{q,C_1}(\log L))$ by the absolute
sums of the polynomials. Each nonconstant frequency
$\log(a'/b')$ has modulus at least $T^{-(2m+q)}$ since
both integers are at most $T^{2m+q}$. Its average is
bounded by $2T^{2m+q}/Y$. Taking $c_3$ small makes the
total nonconstant contribution exponentially small by
\eqref{eq:range}. Unique factorization identifies the
constant terms with the torus averages. This proves
\eqref{eq:weightedCF}.

\subsection{Returning to the slow section}
For $|u|\le2$ put
\[
       P_-=\sum_{n\le T} d_{-\alpha}(n) f_t(n)n^{-s-\ii u}.
\]
Except with probability $O(L^{-40})$, simultaneously at
all these ordinates,
\begin{equation}\label{eq:logapprox}
 |D(\ii u)-\e^\cJ|+|D'(\ii u)-\cK\e^\cJ|
                   +|P_--\e^{-\cJ}|\le L^{-20},
 \qquad |\cJ|\le\log L .
\end{equation}
Indeed use \eqref{eq:logsection}. The logarithmic tails
past $T$ and the tail of $D_{-,t}$ past $T$ have norm of
the compact supremum in $L^2$ at most $L^{-100}$ on a
slightly enlarged region, by the same argument as for $D$.
Moreover $\sup|\cJ_t|\le\log L$ there except with probability
$O(L^{-50})$. Use the moment argument above with
$m=\lceil\log L\rceil$ and $s$ replaced by a fixed lower
bound $\sigma\in(1/2,1)$ on the real parts in a still
larger compact set. Apply \eqref{eq:sub} and Markov's
inequality. The quotient
$C m^{1-\sigma}\log(2m)/\log L$ saves a power of $\log L$.
Exponentiation and Cauchy's formula now give
\eqref{eq:logapprox}. Intersect this event with the
one in Lemma~\ref{lem:weight} to define $\cA$.

\subsection{Majorants and the sum of weights}
When $|D(\ii u)|\ge1/2$, the event in \eqref{eq:weighted}
on $\cA$ restricts $\Re\cJ$ and $\Im\cJ$ to intervals of
length $O(a_1)$ about the coordinates of $\log w$, the
latter modulo $2\pi$. For $b_1\le1$, both coordinates of
$\cK$ are $O(b_1)$. For larger $b_1$ omit these restrictions.
Here $|w|\ge3/8$, and there is no upper bound on $|w|$.
Majorize each interval by a fixed multiple
of a translate of $(\sin v/v)^4$ dilated to the interval
scale. Choose the dilate so that the argument is at most
one in modulus throughout the interval. Periodize in the
second coordinate by summing over translates of $2\pi$.
The product majorant has a Fourier transform of total
variation $O(1)$, supported in a ball of radius
$O(1/r_L)\le L^{1/2+2\nu}$ for large $L$. In the periodic
coordinate this is a measure with $O(1+1/a_1)$ atoms of
size $O(a_1)$, by integrating one period. Omitted variables
give unit atoms at zero.

We can thus apply \eqref{eq:weightedCF} with each weight
$|P|^q$. On the torus, condition on the primes outside
the fixed set $S$ of Lemma~\ref{lem:joint}. The proof there
for truncated log pairs gives a bounded density on a translate
of a fixed compact set. The integral of our majorant over
any such translate is $\ll a_1^2\min(1,b_1^2)$ by its
one-dimensional integrals and the periodicity. Consequently
the left side of \eqref{eq:weighted}, with $|P|$ in place
of $W$ and with $|D(\ii u)|\ge1/2$, is at most
\begin{equation}\label{eq:weightedP}
           C a_1^2\min(1,b_1^2)\,\ET\sup_{U_p:\,p\in S}|P|^q
                              +O(\e^{-c_2 L}).
\end{equation}
The supremum varies all phases at primes of $S$ while keeping
the others fixed.

It is important that the estimate still holds for very
small values. Divide $|D(\ii u)|<1/2$ into classes
$d\le |D(\ii u)|<2d$ with $d$ dyadic. We need only
$O(\log L)$ classes by \eqref{eq:logapprox}. On this
class $d|P_-|\gg1$. Insert this last quantity to the
power $q$ and apply \eqref{eq:weightedCF} with $P P_-$
in place of $P$. Length $T^2$ is allowed by the same proof.
If $a_1<d/4$ use log intervals of size $O(a_1/d)$,
otherwise drop both of them. Use derivative intervals of
size $O(b_1/d)$ for $b_1\le d$ and omit them otherwise.
These widths are at least constant multiples of $r_L$.
The resulting bound for the class is
\[
 \ll_q d^q\min(1,a_1^2/d^2)\min(1,b_1^2/d^2)
              \ET\sup_{U_p:\,p\in S}|P P_-|^q
              +O_q(\e^{-c_2L}).
\]
The factor in front of the expectation is summable with
sum $O_q(a_1^2\min(1,b_1^2))$. The expectation is bounded
by Cauchy--Schwarz using the following estimates at $2q$.

For each polynomial in $W_1$, the $q$th root of the torus
expectation in \eqref{eq:weightedP} is
$\ll_{q,\epsilon} D_1^{1/2-s+\epsilon}$ for any $\epsilon>0$
at fixed $j,z$. Without the supremum this is
\eqref{eq:torus} on the dyadic interval. For the supremum,
take the absolute sum of the coefficients in the variables
from $S$. There are at most
$(1+\log(2D_1)/\log 2)^{|S|}$ such coefficients, each
with norm at most the original norm by integration over
these variables. This loss fits in the stated power.
For the final polynomial defining $W$, the corresponding
bound is $O_q(1)$. In this case split off the part $d$
of each integer supported on $S$, using
$\sum_{p\mid d\Rightarrow p\in S}d_\alpha(d)d^{-\sigma}<\infty$
for fixed $\sigma>1/2$ below the real parts in use. For each
$d$, \eqref{eq:torus} bounds the norm of the remaining
truncated sum independently of its length. The same
estimate holds for $P_-$ by the positive majorant.

Apply \eqref{eq:sub} to handle the suprema in $z$ in the
measure on the left of \eqref{eq:weightedP}. The event
concerns the fixed $u$, so does not vary with this auxiliary
$z$. Take the maximum over $j$ by summing $q$th powers.
Minkowski now leaves the convergent dyadic sum
$\sum_{D_1}D_1^{-1/4+1/q+\epsilon}$. All the polynomials
used have absolute coefficient sums bounded by a fixed
power of $L$, and their number and the additional weights
cost at most such a power. Thus the exponential errors
remain negligible. This proves \eqref{eq:weighted}.
The same proof with $\xi=0$ and no majorant gives
$\Et W^q\ll_q1$, completing Proposition~\ref{prop:weighted}.

\section{The interior count in the chosen interval}
\label{sec:interior}

We now have sufficiently fine estimates on $D$ to count
the roots near the line. We deal first with the points
which survive when the rapidly varying term is dropped.
Put
\[
                        h=L^{-9/10},\qquad F_0(z)=(D(z)-w)/M
\]
in this and the next section. The width $h$ must satisfy
$hL\gg(\log L)^2$ with quotient tending to infinity so that
the rapidly varying term dies away by real displacement $h$.
We will also need $h^2\ll\varepsilon_0$ in \eqref{eq:Hcommon}.
Both requirements hold.

Use the conclusions of Proposition~\ref{prop:parts} with
$b_0$ a little larger than $b$. Work on $\cA$, further
discarding probability $O(L^{-20})$ to have
\begin{equation}\label{eq:cell}
 \begin{split}
  \frac{P_{X,f}(s+\ii t+z)-w}{M}
      &=F_0(z)+\e^{-Lz}\cC(z)/M+O(X^{-c}),\\
  \sup|\cC|+\sup|D|&\le L^{30},\qquad
  \sup_{\gamma\le x\le b_0}|\e^{-Lz}\cC(z)|\le X^{-c}.
 \end{split}
\end{equation}
The first line holds on the rectangle of \eqref{eq:Bshort},
the bound on $\cC$ on that of \eqref{eq:Cfixed}, and the
bound on $D$ on the discs of Lemma~\ref{lem:analytic} as
well. All include the fixed margins required below. This
is allowed by Markov's inequality with the preceding
estimates, decreasing $c>0$.

\begin{prop}\label{prop:interior}
In \eqref{eq:Hcommon} the number in the strip
$s+h\le\Re z\le s+b$ is $(\cD_b(w)+o(1))Y$, uniformly
in the origin, the phases and the target $w\in\C$.
For finite $b$ the density is finite, continuous on $\C$,
positive for $w\ne0$, and vanishes at zero and at infinity.
\end{prop}

\begin{proof}
In $h/2\le x\le b_0$, $|u|\le2$, the difference between
the left side of \eqref{eq:cell} and $F_0$ is
$O(\exp(-c' Lh))$ for some $c'>0$. Apply
Lemma~\ref{lem:analytic} to $F_0$ with the anchor from
Section~\ref{sec:counts}. In \eqref{eq:minimum} take a
radius between $L^{-3}$ and $2L^{-3}$ avoiding tangencies
of distinct circles among the relevant zeros. Outside the
open discs and on the boundary of their union the lower
bound is at least $\exp(-C(\log L)^2)$. Each component
of the union meeting $[h,b]+\ii[-1,1]$ has diameter
$O(L^{-3}\log L)$ and hence lies where the exponential
approximation is available. Rouch\'e's theorem on these
components, with all boundary curves included, identifies
the numbers of roots with multiplicities. In particular
the interior count on a cell of height two is
\[
                       O(1+\log(2+\sup|D|)).
\]
This is uniformly integrable by Lemma~\ref{lem:weight} and
Proposition~\ref{prop:weighted}. On discarded cells the
general bound $O(L)$ gives expectation $o(1)$.

Pass to a subsequence as in \eqref{eq:slowlimit}. The
limit in law of $F_0$ is the corresponding normalized
function there, including a constant if $|w|\to\infty$.
Almost surely it has no zero on the boundary of the fixed
rectangle $[0,b]+\ii[-1,1]$. The probability that $F_0$
has a zero within $2h$ of this boundary tends to zero.
Indeed first use the closed event of a zero in a fixed
compact neighbourhood, then shrink the neighbourhood.
Off this event the component argument counts exactly
the roots of $F_0$ in the fixed rectangle, since every
disc component meeting its zeros there stays in the
interior region. Thus convergence in law and uniform
integrability give mean count tending to $2\cD_b(w_0)$
by stationarity, with value zero for an infinite limit.

For the product itself, Jensen with the two anchors and
the moments of its compact supremum give integrability
uniformly in $w$, using the same normalization. Boundary nonvanishing and the
same argument principle prove continuity of $\cD_b$ and
convergence to zero at infinity. At zero use nonvanishing.
To see positivity for $w\ne0$, take an interior point of the unit
rectangle with real part below 1. By the last assertion
of Lemma~\ref{lem:joint}, its value can be arbitrarily close
to $w$ with positive probability while its derivative is
bounded below and the second derivative is bounded on
a fixed disc. The bounds can be fixed before the accuracy
of the value is chosen. Compare with the linear term on
a sufficiently small fixed circle to obtain a root.

Finally integrate the counts in the cells over $t$ and
divide by two. The endpoint error is $O(L)$ by the unit
bound and $Y$ exceeds a fixed power of $X$. This gives
the assertion, with uniformity by the subsequence argument.
\end{proof}

\section{Counting the extra points at the boundary}
\label{sec:surplus}

We finish Theorems~\ref{thm:nonzero} and~\ref{thm:absolute}. The price of a visit
is expressed through the random bound
\[
                        A(t)=C_2 W(E(t)+h).
\]
Here $E,W$ are from Lemma~\ref{lem:weight}, $C_2$ is a
sufficiently large fixed constant and
$\Et(E+h)^2\ll\varepsilon_0$. In particular
$\Prt(A(t)\ge 1/8)\ll\varepsilon_0^{3/4}$ by H\"older
with the sixth moment of $W$ and the second moment of $E+h$.

\subsection{Reducing the count to a length}
On the cells of \eqref{eq:cell}, divide $[-1,1]$ into
pieces of length $h$, extending the ends if necessary.
Each piece has $O(hL)$ roots with $0\le x\le h$. Indeed
in the disc of radius $h/4$ about the point with real
part $2h$ at the middle ordinate we can find a centre with
$|F_0|\ge\exp(-C(\log L)^2)$ by \eqref{eq:minimum}.
The excluded discs of radius $L^{-3}$ have smaller total
area. The rapidly varying term and the error are negligible
at that centre. On a disc of radius $8h$ about it the log
modulus of the full function is at most $O(hL+\log L)$
by \eqref{eq:cell}. Jensen at radius $4h$ proves the bound.

If a piece contains such a root, then for every $u$ in
the piece,
\[
                            |D(\ii u)-w|\le A(t)
\]
by multiplying \eqref{eq:cell} by $M$, using
\eqref{eq:weightedC} and the bound $W$ on $D'$. The
error before division by $M$ is already $O(X^{-c})$
since the separation was made at target zero. Thus the number of points in
the boundary layer divided by $L$ is at most a constant
times the length of this set in $|u|\le2$. This reduction
does not require the slow section to avoid the target.

\subsection{Fast and slow passages}
For the part of the set where $A(t)|D'(\ii u)|>W^4\Delta_0$,
apply \eqref{eq:visitlength} to $F_0$. Division by $M$
cancels in the ratio of the distance to the speed. This
bounds the length by
\begin{equation}\label{eq:fast}
             \ll W^2\frac{A(t)^2}{W^4\Delta_0}
                       \ll\frac{(E(t)+h)^2}{\Delta_0}.
\end{equation}
The choice of the fourth power here absorbs the factor
from the zeros of the slow section as well as the weight
on its cofactors. On the rest, after discarding
$A(t)\ge 1/8$, we have
\begin{equation}\label{eq:slow}
       |D(\ii u)-w|\le 1/8,\qquad
       |D(\ii u)-w|\,|D'(\ii u)|\le W^4\Delta_0 .
\end{equation}

Fix $u$. For $2^j\le W<2^{j+1}$, $j\ge0$, let
$\delta_j=2^{4j+4}\Delta_0$. The probability on $\cA$ of
\eqref{eq:slow} in this class with first distance at most
$\delta_j$ is $O(2^{-qj}\delta_j^2)$ by \eqref{eq:weighted}
or the unrestricted moment. For each dyadic distance
$a_1/2<|D-w|\le a_1$ above $\delta_j$, use the additional
restriction $|D'|\le2\delta_j/a_1$. Choose the dyadic upper
endpoints starting at $1/8$ and halving. Both scales are
at least fixed multiples of $r_L$. Each class costs at most
$C 2^{-qj}\delta_j^2$ by \eqref{eq:weighted}. There are
$O(1+\Lp(1/\delta_j))=O(H_0)$ such scales. Summing over
$j$ costs a bounded factor since $q>8$. Hence the probability
of \eqref{eq:slow} on $\cA$ is $O(H_0\Delta_0^2)$.

Integrate in $u$ and average in $t$, using the unit bound
for all discarded cells. The mean boundary count per unit
length is at most
\[
   C L\big(\varepsilon_0/\Delta_0+H_0\Delta_0^2+
                              \varepsilon_0^{3/4}+L^{-20}\big)
                        \ll L H_0\Delta_0^2,
\]
and the two ends of the long interval cost $O(L)$ in total.
The first term comes from \eqref{eq:fast}, and the equality
of its scale to the second is \eqref{eq:balance}.

\subsection{Combining the two disjoint counts}
By Proposition~\ref{prop:interior} every interval in
\eqref{eq:Hcommon} contributes $(\cD_b(w)+o(1))Y$ points
in the interior. All targets satisfy the upper estimate
just obtained for the other points. When $Y/Y_{00}$
stays bounded and $y_0\to\infty$, $L H_0\Delta_0^2$ is
bounded away from zero. When $Y/Y_{00}\to\infty$ in
\eqref{eq:Hcommon}, it tends to zero. For
$H_0>(3/2+\nu)\log L$, partition the interval into lengths
between $Y_0L^{3/2+\nu/2}$ and twice this number. The
uniform formula with error $o(Y)$ follows by addition.

For targets in a compact annulus, $Y_*\asymp Y_0$ and
$H=H_0+O(1)$. When $y\to\infty$ with $Y/Y_{**}$ bounded,
both \eqref{eq:Hcommon} and \eqref{eq:Hrange} hold. On
a suitable interval the points of \eqref{eq:visitlower}
are extra, since $C/L<h$ for large $X$. The upper and
lower estimates for the extra points are comparable.
This proves \eqref{eq:excess}. For bounded $y$,
Theorem~\ref{thm:first} gives the remaining orders in
\eqref{eq:nonzero}, and in particular $Z(w;Y)/Y\to\infty$.
If $Y/Y_{**}$ does not tend to infinity, take a subsequence
where it is bounded and use this observation or
\eqref{eq:excess}. The special choice $w=1$ gives both
the necessity and the lower order in Theorem~\ref{thm:absolute}.

This proves the assertions for bounded strips.
Section~\ref{sec:one} adds the right-hand tail for $b=\infty$
with error $O(1)$ and proves the claimed jump. In particular
the conclusions apply to sequences alternating between 1
and nearby values.

\section{Cofactors built from small primes}\label{sec:friable}

We now turn to Theorem~\ref{thm:outer}. Use \eqref{eq:scales}
with $H\to\infty$. Throughout this section assume only
$H\le c L$, with $c$ sufficiently small in terms of $s,a$.
The exponent $\eta$ in \eqref{eq:parts} is fixed small
enough for $k_0=2$ and the arguments below. We may decrease
$c$ so that every exceptional probability saving a fixed
power of $X$ in Proposition~\ref{prop:parts}, after Markov's
inequality at half that power, is $O(\e^{-3H})$.
All suprema of $C_t$ in this part are over $|\Re z|\le\gamma$,
$|\Im z|\le2$ unless otherwise stated.

\begin{prop}\label{prop:rapid}
For every fixed $c_0>0$ and every $v\ge0$,
\begin{equation}\label{eq:rapid}
        \Prt\{\sup |C_t|\ge c_0\e^{-v}\}
                   \ll_{c_0}\e^{-H+2v}R^{2\alpha}.
\end{equation}
For every fixed $N_0>0$ there is $K_0$ such that for
\begin{equation}\label{eq:cut}
                     A_0=\exp(K_0 R\log R)
\end{equation}
the part with $m>A_0$ satisfies the same estimate with
$R^{-N_0}$ in place of $R^{2\alpha}$.
\end{prop}

\begin{proof}
Put $P_0=H^8$. Split the cofactor as $m=dr$ where $d$ has
all its prime factors $\le P_0$ and $r$ has none, with $1$
allowed in either position. We will sum absolutely over
$d$ and take high moments in $r$.

\subsection*{The part with $r=1$}
For fixed $d$ the $L^2$ norm of the supremum of
\[
       \frac{d^{-s}}M\sum_{\Xt<p\le X/d}
           f_t(p)p^{-s}(X/(dp))^z
\]
is $\ll\e^{-H/2}/d$. Apply \eqref{eq:bt} on $p\sim D$
and sum $(dD/X)^{1-s-2\gamma}$ geometrically.
The factor $f_t(d)$ can be removed in modulus. Mertens'
estimate gives
\begin{equation}\label{eq:smoothd}
       \sum_{P^+(d)\le P_0}\frac{d_\alpha(d)}d
           =\prod_{p\le P_0}(1-1/p)^{-\alpha}\ll R^\alpha .
\end{equation}
The same holds with $d^{-1}$ replaced by
$d^{-1+1/\log P_0}$, since the change in the logarithm
of the product is $O_\alpha(1)$ by
$\sum_{p\le P_0}(\log p)/p\ll\log P_0$.
Thus for $d>A_0$ one gains the extra factor
$A_0^{-1/\log P_0}$, which saves any fixed power of $R$
on choosing $K_0$ large enough. The second moment bound
gives both required assertions for this part.

\subsection*{The part with $r>1$}
On a dyadic interval $r\sim A$ one has $P_0/2<A\le X^\eta$.
We want an exponent of integration close enough to 2 to
avoid a loss of order $\exp(cH)$. Take
\[
        j=\max(2,\lceil40H/\log(2A)\rceil),\qquad
        \rho_j=2j/(j+1).
\]
Then $(2A)^j\le (2A)^2\e^{40H}\ll Y$ by the choices of
$\eta,c$, and $j\ll H$. For $|\xi_r|\le1$ independent of $t$,
\begin{align*}
 \norm{\sum_{\substack{r\sim A\\P^-(r)>P_0}}
       d_\alpha(r) f_t(r) r^{-s}(A/r)^z \xi_r}_{2j,t}
 &\ll A^{3/4-s}
      \left(\sum_{P^-(n)>P_0}\frac{d_{j\alpha}(n)^2}{n^{3/2}}
                      \right)^{1/(2j)}
 \ll A^{3/4-s}.
\end{align*}
Put $P^-(1)=\infty$. The first step follows by taking the
$j$th power, changing the coefficient weight on this interval
to $r^{-3/4}$, then applying \eqref{eq:mean}. For the second,
the local factor on the right is the circle mean of
$|1-U_p p^{-3/4}|^{-2j\alpha}$. In its logarithm before
averaging the terms beyond the linear one are
$O_\alpha(jp^{-3/2})$. The linear term contributes a factor
$I_0(2j\alpha p^{-3/4})\le\exp(j^2\alpha^2 p^{-3/2})$
by the power series. The log of the product is therefore
$O_\alpha((j+j^2)P_0^{-1/2})$. All constants after taking
the root are uniform in $j$.

For each $d$ and $p\sim D$ use \eqref{eq:df} to separate
$rp\le X/d$, at cost $O(\log(2A))$. The further restriction
$dr>A_0$ if needed is made in the $r$ sum. H\"older with
\eqref{eq:bt} and \eqref{eq:sub} on a slightly enlarged
rectangle give an $L^{\rho_j}$ bound for the supremum of
this contribution of
\[
   \ll \e^{-H/2}\frac{d_\alpha(d)}d A^{-1/4}\log(2A)
                                (dAD/X)^{1-s-2\gamma}.
\]
Sum in $D$ and then $d$ by \eqref{eq:smoothd}. Allocate
to each $A$ a threshold $c_3\e^{-v} A^{-1/16}$, with
$c_3>0$ small enough that their sum is at most
$c_0\e^{-v}/2$. Markov's inequality and
$\exp(H/(j+1))\le(2A)^{1/40}$ give for this dyadic range
a probability at most
\[
         C\e^{-H+2v} R^{2\alpha}(\log(2A))^2
                            A^{-3\rho_j/16+1/40}.
\]
Since $\rho_j\ge4/3$ and $A>H^8/2$, their sum is
$O(\e^{-H+2v} H^{-1})$. This proves the proposition.
\end{proof}

The power $R^{2\alpha}$ is the square of the full gain
available from \eqref{eq:smoothd}. For small targets we will
have to recover that entire power in the upper bound.

\section{Realizing the gain for a large target}
\label{sec:large}

Suppose either $B\le cL$ and $|w|\ge C\e^\tau$, or $a>0$
and $H\le cL$. Then $M=|w|\to\infty$.
We first explain why every root requires the rapidly varying
part to be large. In the first case the one-point estimate
of Lemma~\ref{lem:depthupper} below gives
\[
      \sup_{\substack{0\le x\le b_0\\|u|\le2}}
                 |D_{+,t}(x+\ii u)|\le\e^{\tau+C_1}
\]
except with probability $O(\e^{-H})$. Choose $C$ large
enough for this to be at most $M/4$. In the second case
the second moment of the section supremum suffices for the
bound $M/4$, since $M^{-2}\ll\e^{-H}$ for $c<a$. Thus by
Proposition~\ref{prop:parts}, apart from $O(\e^{-H})$ in
probability, $|B_t|\ge1/2$ at nonnegative displacements
and there are no roots at $x\ge\gamma$ on the cell.
Here and below $b_0$ is a sufficiently large fixed upper
displacement, using the absolute convergence at the right
edge to exclude more distant roots. A root on the cell
requires $\sup|C_t|\ge1/2$. By \eqref{eq:rapid}, the unit
bound and averaging in $t$,
\[
            n_f(w;U,Y)\ll YL\e^{-H}R^{2\alpha}+O(L)
                           \ll Y_* L R^{2\alpha}.
\]

\subsection{Making the cofactors add}
We can reverse the effect of summing absolutely over the
smooth part of the cofactor. Take $D_0=H^{1/2}$ and reserve
all primes $X/D_0<p\le X$. Let the other prime phases
be independent and uniform. At an integer $t$ ask that
\begin{equation}\label{eq:smallarcs}
      |\arg f_t(q)|\le \frac1{10\log(2D_0)}
                   \quad\text{for primes }q\le D_0 ,
\end{equation}
taking arguments in $[-\pi,\pi]$. The probability is
$\ge\exp(-o(H))$ by the number of restrictions. Then
$\Re f_t(m)\ge1/2$ for $m\le D_0$ because the number
of prime factors with multiplicity is at most
$\log D_0/\log 2$.

In addition, ask that
\[
   \sup_{|z|\le3\gamma}
      \left|\sum_{\substack{n\le X\\P^+(n)\le X/D_0}}
               d_\alpha(n) f_t(n)n^{-s-z}\right|\le M/4 .
\]
This retains probability $1-o(1)$ conditional on any choice
of phases in \eqref{eq:smallarcs}. Indeed factor every
index into the part supported on primes $\le D_0$ and
the rest. Use the triangle inequality for the former and
orthogonality for the latter, then \eqref{eq:sub}. The
conditional $L^2$ norm of the supremum is at most
\[
      C\prod_{q\le D_0}(1-q^{-s+4\gamma})^{-\alpha}
                      \le \exp(O(1+D_0^{1-s+4\gamma})).
\]
Here and in products over $q$ the index is prime. Choose
$4\gamma<\min(s-1/2,1-s)$. The exponent is $o(V)$, enough
in the first case by \eqref{eq:tauscale}. In the second
it is $o(L)$ since $H\ll L$.

By expectation over the integers in $[1,Y-1]$, for one
choice of the unreserved phases there are at least
\[
                   J=\lfloor c_*Y_* R^{2\alpha}\rfloor
\]
successful centres $t_j$, for any fixed $c_*>0$.
Indeed $J/Y\ll R^{2\alpha}\e^{-H}$. Denote by $B_j(z)$
the last restricted sum divided by $M$ with $w/M$
subtracted. Its modulus is between $3/4$ and $5/4$ on
the disc. Write the full normalized equation at this
centre as $B_j(z)+\e^{-Lz}A_j(z)=0$, where
\[
    A_j(z)=\frac{\alpha}M
       \sum_{X/D_0<p\le X}\omega_p p^{-s-\ii t_j}
          \sum_{m\le X/p}d_\alpha(m) f_{t_j}(m)m^{-s}
                                  (X/(mp))^z .
\]

\subsection{Alignment with all cofactors present}
Use Lemma~\ref{lem:align} with weights 1 and
$Q=\sqrt{Y_*} R^\alpha$. For the first hypothesis,
apply \eqref{eq:sample} for fixed $m$ on prime dyadic
ranges $D$ up to $X/m$. The norm in the sum of squares
over $j$, including the supremum and derivative on
$|z|\le\gamma$, is at most
\[
       C\sqrt{Y_*}\frac{d_\alpha(m)}m
                (mD/X)^{1-s-2\gamma}
\]
on each range. Sum in $D$ and then $m\le D_0$, using
\eqref{eq:smoothd}. For the second hypothesis, each
coefficient of $\omega_p$ at $z=0$ has modulus at least
half its untwisted modulus, by \eqref{eq:smallarcs}.
The corresponding sum before division by $M$ is bounded
below, up to fixed factors, by
\[
 \sum_{m\le D_0/2}\frac{d_\alpha(m)}{m^s}
       \sum_{X/(2m)<p\le X/m}p^{-s}
     \gg \frac{X^{1-s}}L\sum_{m\le D_0/2}\frac{d_\alpha(m)}m
     \gg \frac{X^{1-s}}L R^\alpha .
\]
The prime number theorem applies uniformly since all
$X/m$ tend to infinity. For the last inequality use partial
summation and $\sum_{m\le v}d_\alpha(m)\sim
v(\log v)^{\alpha-1}/\Gamma(\alpha)$. For this estimate
one may apply \cite[Theorem~1, (1.5)]{GranKouk} with
prime value $\alpha$, divisor majorant $d_\alpha$ and
arbitrarily large fixed logarithmic saving in the prime
number theorem. The first Euler product constant is 1.

On a positive fraction of the centres the lemma now gives
$|A_j(0)|\asymp c_*^{-1/2}$ and $A_j^*\ll c_*^{-1/2}$.
Choose $c_*$ small, then a fixed small disc on which
\eqref{eq:local} holds, with logarithmic derivative $O(1)$
by Cauchy's formula. Take $h$ in that argument small
enough that the different discs are disjoint. Translation
gives $\gg JL$ simple points, as required for
\eqref{eq:large} and its extension to $H\le cL$ when $a>0$.

\section{The scale of a small product}\label{sec:saddle}

For the rest of the proof take $B=H\log H\le cL$, reducing
$c>0$ at finitely many steps. We will fix all constants in
the moment estimates before imposing the corresponding upper
bound on $c$. In particular $H=o(L)$ here. The function
$\Phi$ of \eqref{eq:k} is strictly convex with $\Phi(0)=0$.
The sum and its first two derivatives converge locally
uniformly by $\sum_p p^{-2s}<\infty$, and each second
derivative is a positive multiple of a variance under an
exponential tilt.

Put $D=(\alpha u)^{1/s}$ for $u>0$. Then as $u\to\infty$,
\begin{equation}\label{eq:scalePhi}
       \Phi(u)\sim C_s D/\log D,\qquad
       u\Phi'(u)\sim\Phi(u)/s .
\end{equation}
Indeed $\log I_0(x)\le\min(x,x^2/4)$ for $x\ge0$, from
the integral and the series. Thus $\log I_0(v^{-s})$
is integrable at both ends. On compact subintervals of
$(0,\infty)$ in $p/D$, apply the prime number theorem.
For the tails use
$\sum_{p\le x}p^{-s}\ll x^{1-s}/\log x$ and
$\sum_{p>x}p^{-2s}\ll x^{1-2s}/\log x$ for $x\ge3$.
This proves the first estimate. The second follows by
bounding the derivative between difference quotients at
$(1\pm\epsilon)u$ and letting $\epsilon$ decrease.

It follows that $u\Phi'(u)-\Phi(u)$ increases strictly from
zero to infinity, so \eqref{eq:k} determines $k$ uniquely.
Solving \eqref{eq:scalePhi} gives
\[
       (\alpha k)^{1/s}\sim\frac{s}{(1-s)C_s} B,
       \qquad k\asymp B^s,\qquad kV\asymp H .
\]
This proves \eqref{eq:tauscale}. In particular $k/V\to\infty$
because $s>1/2$. We will also use
\begin{equation}\label{eq:margins}
     VR=o(L),\qquad R V^{3/2}=o(L),\qquad
     kR^2\log R=o(B).
\end{equation}
All follow by substituting $V=B^{1-s}/R$ and $B\ll L$.
The last estimate will let us test a property of many
small primes at only a small additional cost in length.

\subsection{Two elementary bounds for a tilted phase}
Write $I_1=I_0'$ and $\mu(u)=I_1(u)/I_0(u)$. For $u\ge0$,
\begin{equation}\label{eq:bessel}
 0\le\mu(u)\le\min(1,u),\qquad
             0\le\mu'(u)\le1,\qquad
             1-\mu(u)\ll (1+u)^{-1}.
\end{equation}
The derivative is the variance of $\cos\vartheta$ under
the density proportional to $\exp(u\cos\vartheta)$. Also
$\mu(0)=0$. For the last bound compare numerator and
denominator in the expectation of $1-\cos\vartheta$,
using $1-\cos\vartheta\asymp\vartheta^2$ on $[-\pi,\pi]$.
For $u\ge1$ the denominator is $\gg\e^u/\sqrt u$ and the
numerator is $O(\e^u/u^{3/2})$.

\section{Finding enough small values of the right duration}
\label{sec:depth}

We first prove the lower bound in \eqref{eq:zero}.
The number of centres we need is of order $Y_*\e^{2\tau}$,
and each should support an interval of length comparable to
\begin{equation}\label{eq:hzero}
                         h_0=\frac1{R\sqrt V}.
\end{equation}
We can lose a fixed factor in the size of the product.
This provides a large margin in the supply of centres.

\subsection{One ordinate}
On the torus put $S=-\alpha\Re\sum_p U_p p^{-s}$, whose
log moment generating function is $\Phi$. Choose a
sufficiently large fixed $D>0$ and let
$\Phi'(k')=\tau-D$. For large $X$ this determines $k'>0$,
and $k'/k\to1$ by \eqref{eq:scalePhi}. Under the density
\[
                           \exp(k'S-\Phi(k'))
\]
the phases remain independent, with means
$-\mu(\alpha k'p^{-s})$. The infinite change of measure
is justified by the finite densities on initial prime
segments, which converge in $L^2$ for fixed $k'$ by
$\Phi(2k')<\infty$. Under this law $S$ has mean $\tau-D$
and variance at most $\alpha^2\sum_p p^{-2s}$. Hence
$|S-\tau+D|\le D/4$ with probability at least $9/10$
for $D$ sufficiently large.

The terms beyond the first powers in $\log G$ and their
first two derivatives are absolutely bounded in a fixed
neighbourhood of $s$. For $j=1,2$ the means of the linear
terms in the $j$th derivative on $|z-s|\le1/R$ are bounded
in absolute sum by
\[
       C\sum_p (\log p)^j p^{-s+1/R}\min(1,kp^{-s})
                               \ll V R^j,
\]
by splitting at $B$ and partial summation over the primes.
The centred sums have bounded mean square of the supremum
even on a small fixed disc by independence, square
summability and \eqref{eq:sub}. The vertical derivative of
$\log|G|$ at $s$ has mean zero by conjugation symmetry.
Consequently with probability at least $9/10$, for a
sufficiently large $C_1$,
\[
 \sup_{|z-s|\le1/R}|(\log G)^{(j)}(z)|\le C_1 V R^j
       \quad(j=1,2),\qquad
 \left|\frac{\dd}{\dd u}\log|G(s+\ii u)|\bigg|_{u=0}\right|
                        \le C_1 .
\]
The last estimate uses the bounded centred variance at $s$.

Return to the original law on the intersection of these
events. Since $k'\tau-\Phi(k')\le k\tau-\Phi(k)=H$,
the probability is at least
\[
                    \tfrac45\exp(-H+3k'D/4)\ge\exp(-H+c_2 k).
\]
At the centre $\log|G(s)|=-\tau+O(1)$. For
$|\Im z|\le2h_0$, $|\Re z|\le C_0/L$, the vertical change
in log modulus is $O(h_0+VR^2h_0^2)=O(1)$ by Taylor's
formula, and the horizontal change is $O(C_0 VR/L)=o(1)$.
Thus on this rectangle
\begin{equation}\label{eq:depth}
     |G(s+z)|\asymp\e^{-\tau},\qquad
     |G'(s+z)/G(s+z)|\ll VR .
\end{equation}
The constants can be fixed before $C_0$ for every fixed
$C_0$, taking $X$ sufficiently large afterwards. The width
$h_0$ here comes from the second derivative, since the
vertical first derivative has bounded fluctuations.

\subsection{Many centres and a single translation}
Again reserve the primes in $\cP_X$, and take the remaining
phases independent and uniform. Put
\[
       B_t^0(z)=\sum_{\substack{n\le X\\P^+(n)\le X/2}}
                  d_\alpha(n) f_t(n)n^{-s-z}-w .
\]
At any one $t$, compare the sum before subtracting $w$
with a full independent product as in Section~\ref{sec:visits}.
The mean square error for the supremum and derivative on
a small fixed disc is $O(X^{-c_3})$. Since $H=o(L)$, this
costs a negligible probability even compared with $\e^{-H}$,
at an error threshold $X^{-c_3/4}$. Take $C$ in
$|w|\le\e^{-\tau}/C$ large enough for the lower modulus
bound to persist. Thus \eqref{eq:depth} holds with $B_t^0$
in place of $G(s+\cdot)$, with adjusted constants, with
probability at least $\exp(-H+c_4 k)$.

By expectation over integer centres in $[1,Y-1]$ we can
retain, for a common choice of phases,
\[
                      J=\lfloor c_* Y_*\e^{2\tau}\rfloor
\]
such centres. Here $c_4 k-2\tau\to\infty$ by $k/V\to\infty$,
so any fixed $c_*>0$ is allowed. Take exactly the last-prime
sums $A_j$ of Section~\ref{sec:visits}. With weights 1
Lemma~\ref{lem:align} applies with $Q=\sqrt{Y_*}$. It gives
a positive fraction of the centres with
\[
    |A_j(0)|\asymp c_*^{-1/2}\e^{-\tau},\qquad
    A_j^*\ll c_*^{-1/2}\e^{-\tau}
\]
on the unit disc for the same last-prime phases.
Choose $c_*$ sufficiently small. On the rectangle of
\eqref{eq:depth} the ratio to $|B_{t_j}^0|$ lies between
2 and a fixed constant for large $X$. Choose $C_0$ as in
\eqref{eq:local} for this constant, using the order of
choices noted after \eqref{eq:depth}. The logarithmic
derivative of the quotient is $O(VR)=o(L)$. The resulting
simple roots are separated into disjoint regions for
distinct centres, and translation gives
\[
                 Z(w;Y)\gg JLh_0
                    \gg Y_*L\frac{\e^{2\tau}}{R\sqrt V}.
\]
It remains to see why no allocation of the phases can
increase this by an unbounded factor.

\section{Testing a large logarithm in height}\label{sec:short}

We return to arbitrary $f$ and uniform $t$ on an interval
of length $Y$. We need the cost of a large inverse, first
at one or two points and then together with restrictions
on the prime phases. Taking powers of a section of length
$X^\delta$ would quickly exceed the length of the interval.
We use \eqref{eq:logsection} to make a much shorter test.

\subsection{Two cutoffs for the logarithm}
On the rectangles of \eqref{eq:logsection}, for any fixed
$K,N_1>0$ take $A$ sufficiently large. With either
$P_0=B^A$ or $P_0=L^A$ we have, writing $P_0=D_0^A$,
\begin{equation}\label{eq:shorttime}
        \log D_{\pm,t}(z)=\pm\cJ_{P_0,t}(z)+O(D_0^{-N_1})
\end{equation}
except with probability $O(\e^{-KH}D_0^{-N_1})$. This
also holds after any fixed number of derivatives.

To see this, fix a lower bound $\sigma_0>1/2$ for the
real parts in use, with a margin for \eqref{eq:sub}.
Take blocks $D_1<n\le2D_1$ beginning at $P_0$ and ending
at $X^\delta$, shortening the last as needed. Higher
prime powers cost $O(D_1^{1/2-\sigma_0}\log^2(2D_1))$
in absolute sum for the logarithm. For the primes put
$j=\lceil C_1 H/\log D_1\rceil$. Then
$(2D_1)^j\le 2D_1\exp(2C_1H)\ll Y$ since $H=o(L)$.
Taking the $j$th power, \eqref{eq:mean}, the multinomial
bound and \eqref{eq:sub} give an $L^{2j}$ bound of
$C\sqrt j D_1^{1/2-\sigma_0}$ for the supremum. Choose
a small fixed $\xi>0$, then $C_1$ and $A$ large in that
order. The norm is $\le D_1^{-3\xi}$, so the probability
of exceeding $D_1^{-\xi}$ is at most
$\e^{-KH}D_1^{-\xi}$. Both errors and exceptional
probabilities sum geometrically. Now apply \eqref{eq:logsection}
and Cauchy's estimates. In particular no factor $L$ is
lost when $H$ grows slowly.

\subsection{A positive polynomial test}
In this section use $j(z)=\cJ_{P_0,t}(z)$ or its torus
counterpart. For $m\le C_2H$ and $\Re z\ge-2/R$,
\begin{equation}\label{eq:Jmoment}
          \norm{j(z)}_{2m,\T}\ll(1+\sqrt{C_2})V .
\end{equation}
Below $B$ use the absolute sum, and above $B$ use
$\sqrt m$ times the square root of the sum of squared
coefficients at primes. The bounds are
$O(V)$ and $O(\sqrt{m B^{1-2s}/R})$ by the prime number
theorem. The higher powers are bounded in absolute sum.
In height the same estimate holds if $P_0^m\ll Y$.
For $P_0=L^A$ this is permitted too on reducing $c$ in
$B\le cL$. Indeed $H\log L\le2cL$ for large $L$, by
considering $H\le\sqrt L$ and $H>\sqrt L$ separately.

A Laurent polynomial in the phases has terms
$b\,U_a\overline{U_d}$. If the indices $a,d$ and the
sum of absolute coefficients are $\le\exp(C_3 L')$, then
on replacing $U_p$ by $f_t(p)$ its expectation changes by
\begin{equation}\label{eq:transfer}
                         O(\exp(2C_3 L')/Y).
\end{equation}
This follows by direct integration since $a\ne d$ gives
$|\log(a/d)|\ge\exp(-C_3 L')$. For $L'=B$ or
$H\log L$, with $c$ sufficiently small, the error saves
a fixed power of $X$.

For a fixed number of points in $\Re z\ge-1/R$ put
\[
 Q=\sum_i\lambda_i\cdot j(z_i),\qquad
 |\lambda_i|\le C_4 k,\qquad
 E_{2m}(x)=\sum_{l=0}^{2m} x^l/l!,\quad m=\lceil C_5 H\rceil.
\]
For a prescribed $C_6>0$, take $C_5$ large enough. Then
$E_{2m}$ is positive on $\R$ and
\begin{equation}\label{eq:positive}
       Q\ge q_0,\quad -1\le q_0\le C_6 H
       \quad\Longrightarrow\quad
                  E_{2m}(Q)\ge\tfrac12\e^{q_0}.
\end{equation}
For negative arguments the even Taylor polynomial is
at least the exponential. For nonnegative ones use
monotonicity of the polynomial and the Taylor remainder at
$\max(0,q_0)$. On $|Q|\le C_6 H$ we may in fact ensure
$E_{2m}(Q)=\e^Q(1+O(\e^{-C_6H}))$.

We will use a weight $W_0\ge0$ whose Laurent indices and
absolute coefficient sum are at most $\exp(O(B))$ and
whose torus $L^2$ norm is at most $\exp(C_7 H)$. For
any prescribed $K$, increasing $C_5$ and then decreasing
$c$ if necessary,
\begin{equation}\label{eq:test}
         \Et W_0 E_{2m}(Q)=\ET W_0\e^Q+O(\e^{-KH}).
\end{equation}
Indeed the indices and absolute coefficient sum after
multiplication by the Taylor polynomial are bounded by
$\exp(O(B+H\log P_0))$, so \eqref{eq:transfer} applies.
On the torus
\begin{equation}\label{eq:tailTaylor}
    \norm{E_{2m}(Q)-\e^Q}_{2,\T}\le \e^{-(K+C_7)H}.
\end{equation}
For this, bound the remainder by
$\e^{|Q|}|Q|^{2m+1}/(2m+1)!$. In Cauchy--Schwarz the
exponential costs $\exp(O(H))$, since
$\ET\exp(4|Q|)\le\exp(O(H))$. To verify the latter bound,
take the absolute sum of higher powers and of all terms
below $B$. Above $B$ use $\log I_0(v)\le v^2/4$ with
arguments $\ll k p^{-s+1/R}$. In the power factor use
\eqref{eq:Jmoment}, which gives
$\norm{Q}_{8m+4,\T}\ll(1+\sqrt{C_5})H$. After division by
the factorial the resulting bound is
$\exp(O(H))(C/\sqrt{C_5})^{2m+1}$ for $C_5$ large.
This proves \eqref{eq:tailTaylor} and \eqref{eq:test}.
The same remainder estimate holds with a supremum over any
fixed finite set of phases inside the norm, since this adds
at most $O(k)$ to the bound for $|Q|$.

For the geometric tests below one more consequence will
be useful. Except with probability $O(\e^{-KH})$,
\begin{equation}\label{eq:logsize}
       |(\log D_{\pm,t})^{(i)}(z)|\ll_K V R^i
       \qquad (0\le i\le3,\ \Re z\ge-1/(2R))
\end{equation}
on the rectangles under consideration. Use
\eqref{eq:shorttime}, \eqref{eq:Jmoment} at order
$2\lceil H\rceil$ in height, \eqref{eq:sub} with a
margin of order $1/R$, and Markov's inequality at a
sufficiently large multiple of $V$. Cauchy's estimates
give the derivatives. Throughout, constants in the tests
are fixed before the last restriction on $c$.

\section{An upper bound on the duration of an excursion}
\label{sec:duration}

Write $D_\pm=D_{\pm,t}$ here and below. A high value of
the inverse section at one point almost uses up the
probability we are willing to discard. A second point at
a different ordinate makes the joint event still rarer.
We quantify this down to the time scale in \eqref{eq:hzero}.

\begin{lem}\label{lem:depthupper}
Let $b_0>0$ be fixed. Outside a set of $t$ of probability
$O(\e^{-H})$ the following statements hold for $|u|\le2$,
$z=x+\ii u$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $0\le x\le b_0$, $\log|D_\pm(z)|\le\tau+C_1$.
\item For $-1/(2R)\le x\le b_0$, $\log|D_+(z)|\le C_2V$.
\item For each integer $0\le l\le\lceil12R\rceil$, all points
in the first rectangle with
$\log|D_-(z)|\ge\tau-l$ have ordinates in one interval
of length at most
\begin{equation}\label{eq:hl}
                           h_l=C_3\frac{\sqrt{1+l}}{R\sqrt V}.
\end{equation}
\end{enumerate}
Here $C_1,C_2,C_3$ are fixed sufficiently large constants.
\end{lem}

\begin{proof}
Use \eqref{eq:shorttime} with $P_0=B^A$, and put
$j(z)=\cJ_{P_0,t}(z)$. The derivatives of $j$ on these
rectangles are bounded by a fixed power of $B$, even by
absolute summation. Thus we may test on a grid of mesh
$B^{-C_0}$, with $C_0$ sufficiently large, staying in
the same rectangles with a loss $o(1/k)$ in the values
of $j$. Choose the error in \eqref{eq:shorttime} smaller
than $1/k^2$.

In the first rectangle,
\begin{equation}\label{eq:onepoint}
       \ET\exp(\pm k\Re j(z))\le\exp(\Phi(k)+O(k)).
\end{equation}
The higher powers in $j$ cost $O(k)$ in the logarithm.
The sum of $\log I_0(\alpha k p^{-s-x})$ over $p\le P_0$
is at most $\Phi(k)$. Part (i) follows now by
\eqref{eq:positive}--\eqref{eq:test} with $W_0=1$ and
$k\tau=H+\Phi(k)$, taking $C_1$ large. The number of
grid points is polynomial in $B$, whose logarithm is $o(k)$.
Part (ii) follows from \eqref{eq:logsize}.

For two points in the first rectangle write
$v=\Im(z_1-z_2)$. We claim
\begin{equation}\label{eq:twopoint}
 \ET\exp\left(-\frac k2\Re(j(z_1)+j(z_2))\right)
    \le \exp\left(\Phi(k)+O(k)-
                   c_4H\min(R^2v^2,R^{-2})\right).
\end{equation}
At each prime $p\le P_0$ the argument of $I_0$ becomes
\[
                  \alpha k p^{-s}
                       |p^{-z_1}+p^{-z_2}|/2 .
\]
Its ratio to $\alpha k p^{-s}$ is at most
$1-c_5(1-\cos(v\log p))$. Indeed maximize the norm of the
sum of two vectors of prescribed directions and lengths
in $[0,1]$ at the vertices of the square of lengths and
divide by two. For $B<p\le2B$ the reference argument is
in a fixed compact subset of $(0,\infty)$. By convexity
of $\log I_0$ and its value zero at the origin the loss
in log moment is at least $c_6(1-\cos(v\log p))$ there.

If $|v|\le1/R$ each such loss is $\gg R^2v^2$.
For $1/R\le|v|\le5$ take two fixed subintervals of
$(B,2B)$ in ratio to $B$ whose logarithms differ by
between $1/4$ and $2/5$ for every cross-pair. Each contains
$\gg B/R$ primes. For one prime from each interval the
sum of the two defects is $\gg v^2$ by the difference of
the angles, whose modulus is between $|v|/4$ and $2$.
Averaging over pairs gives a total saving at least
$c_7 H/R^2$. This loss even at approximate returns of the
phase is needed to confine all the large points to a single
interval. This proves \eqref{eq:twopoint}.

For (iii), a pair separated in ordinate by at least $h_l$
remains separated by at least $h_l/2$ on the grid. The
saving in \eqref{eq:twopoint} is at least
$c_8 C_3^2 k(1+l)$ for large $X$, since
$(1+l)/V=o(R^{-2})$ and $H\asymp kV$. Use
\eqref{eq:positive}--\eqref{eq:test} with the two-point
exponent in \eqref{eq:twopoint} and threshold
$k(\tau-l)-1$. The loss compared with $-H$ in the log
probability is $kl+O(k)$ before the two-point saving.
Choosing $C_3$ sufficiently large covers this cost and
the sum over grid pairs and $l$, proving the lemma.
\end{proof}

\subsection{Where a zero can occur}
Suppose now that $|w|\le\e^{-\tau}/C$ with $C$ sufficiently
large. Then $M=1$. Use the preceding lemma and
Proposition~\ref{prop:parts}, discarding probability
$O(\e^{-H})$ as above. On the rectangles of approximation,
\begin{equation}\label{eq:smallb}
         B_t=D_+-w+O(X^{-c_9}),\qquad
         D_+D_-=1+O(X^{-c_9}).
\end{equation}
For $x\ge0$ this gives
$|B_t|\asymp |D_+|\asymp1/|D_-|\gg\e^{-\tau}$.
Thus there are no roots for $x\ge\gamma$ on the cell,
by \eqref{eq:Caway}. Discard also the cells where
$\sup|C_t|>\e^{-\tau+10R}$. Since $\tau/R\to\infty$,
Proposition~\ref{prop:rapid} bounds their probability by
\begin{equation}\label{eq:huge}
                  O(\e^{-H+2\tau-20R} R^{2\alpha}).
\end{equation}
Every remaining root with $x\ge0$, $|u|\le1$, satisfies
\[
      x\le12R/L,\qquad \log|D_-(z)|\ge\tau-11R .
\]
Indeed $|C_t(z)|=\e^{Lx}|B_t(z)|$ at such a root. Give
each root the integer
\[
                 l=\max(0,\lceil\tau-\log|D_-(z)|\rceil).
\]
It is at a point satisfying
\begin{equation}\label{eq:high}
    0\le x\le12R/L,\qquad |u|\le1,\qquad
                         \log |D_-(z)|\ge\tau-l ,
\end{equation}
and requires
\begin{equation}\label{eq:costclass}
                           |C_t(z)|\gg\e^{-\tau+l}.
\end{equation}
For $l=0$ use part (i) of the lemma. A direct use of
\eqref{eq:rapid} here would give an unwanted $R^{2\alpha}$.
We next show that the phases forced by \eqref{eq:high}
remove this factor.

\section{What a large inverse forces on the primes}
\label{sec:conditioning}

At an ordinate $v=t+u$ write $f_v(p)=f(p)p^{-\ii v}$.
Small primes will be close to phase $-1$ in a weighted
mean square. At larger primes, the quantity we need is
a short Dirichlet sum of the deviations from the tilted
means. Fix
\begin{equation}\label{eq:sprime}
       s<s'<s''<1,\qquad s<\kappa<\frac{s}{1+s-s'},\qquad
       P=B^\kappa,\qquad m_p=-\mu(\alpha k p^{-s}) .
\end{equation}
The interval for $\kappa$ is nonempty and lies below 1.
Use $A_0$ of \eqref{eq:cut} with a sufficiently large
fixed $K_0$. Take $l$ in the range of Lemma~\ref{lem:depthupper}.

\begin{lem}\label{lem:forced}
Except on a set of $t$ of probability $O(\e^{-H})$, at
every point \eqref{eq:high}, simultaneously for all $l$,
\begin{align}
       W(v):=\sum_{p\le P}p^{-s'}|1+f_v(p)|^2
                      &\le C_1(1+l),                         \label{eq:Wforced}\\
       \left|\sum_{P<p\le Q}
                  \frac{f_v(p)-m_p}{p^{1+\ii \xi}}\right|
                      &\le B^{-\xi_0}
         \quad(P<Q\le4A_0,\ |\xi|\le A_0^{10})               \label{eq:forced}
\end{align}
for a sufficiently small fixed $\xi_0>0$.
The weight $W(v)$ here is local to the proof at zero.
\end{lem}

\begin{proof}
We first estimate both tests on the torus, with each
$U_p$ rotated by $p^{-\ii u}$. Denote the rotated phases
by $V_p$. Allow
$0\le x\le12R/L$. Use the same $j(z)$ as in the
proof of Lemma~\ref{lem:depthupper}. We may take $A$
as large as needed. For any nonnegative test $W_0$,
\begin{equation}\label{eq:tilted}
 \ET W_0\exp(-k\Re j(z))\le
      \exp(\Phi(k)+O(k))\,\EE_x W_0 .
\end{equation}
Here $\EE_x$ is the independent tilt from the first
powers up to $P_0=B^A$, with means $-\mu(a_p)$ for the
$V_p$, where $a_p=\alpha k p^{-s-x}$. Above $P_0$ keep
the uniform measure. This is \eqref{eq:onepoint} with
the higher powers bounded in absolute sum.

\subsection*{The smallest primes}
For $p\le P$ one has $a_p\gg k p^{-s}$ uniformly.
For sufficiently small fixed $\lambda>0$,
\[
   \log\EE_x\exp(\lambda k W)
      =\sum_{p\le P}\log\left(
          \e^{2\lambda k p^{-s'}}
          \frac{I_0(a_p-2\lambda k p^{-s'})}{I_0(a_p)}
                           \right)
      \ll\sum_{p\le P} p^{s-s'}=o(k).
\]
Here $W$ uses $V_p$ in place of $f_v(p)$. The inequality
follows by integrating $1-\mu$ in \eqref{eq:bessel} over
the interval ending at $a_p$, whose left endpoint is at
least $a_p/2$. The final saving follows from
$P^{1+s-s'}=o(k)$. Consequently for $m_1\ge k$ the norm
of $W$ in $L^{2m_1}(\EE_x)$ is $O(m_1/k)$, by the exponential
series.

\subsection*{A sum over the other primes}
For \eqref{eq:forced} first centre at $-\mu(a_p)$.
The change in the sum on replacing these means by $m_p$
is
\[
   O\left((kR/L)P^{-s}\log P+k P_0^{-s}\right)
                              =o(B^{-\xi_0})
\]
for $\xi_0$ small. Use the derivative bound in
\eqref{eq:bessel} up to $P_0$ and sum
$p^{-1-s}\log p$ beyond $P$. Above $P_0$ we have
used the zero mean in place of $-\mu(a_p)$, giving
the second error term. The sum of squares
of the bounds on the centred summands is $O(1/P)$.
Thus the $2m_1$ norm of their sum is $O(\sqrt{m_1/P})$.
For example, apply the exponential bound for a centred
real variable in $[-b,b]$,
$\EE\e^{\lambda X}\le\cosh(\lambda b)\le
\e^{\lambda^2 b^2/2}$, to the real and imaginary parts,
then integrate the Gaussian tail. For $m_1=O(kR)$ this
norm is $o(B^{-2\xi_0})$ on taking $\xi_0$ sufficiently
small since $\kappa>s$.

\subsection*{Joint tests in height}
Take $m_1=\lceil C_2 k(1+l)\rceil$, with $C_2\ge1$ fixed.
Let $W_0$ be the $2m_1$th power of the ratio of the left
side of either test to one half of its proposed threshold.
The preceding bounds and \eqref{eq:tilted} give
\begin{equation}\label{eq:weightedtilt}
       \ET W_0\exp(-k\Re j(z))
         \le \exp\big(\Phi(k)+O(k)-C_3 k(1+l)\big),
\end{equation}
where $C_3$ may be taken as large as needed. For the first
test fix $C_2$ and then choose $C_1$ large. For the second
the ratio of the norm to the threshold tends to zero.
The $O(k)$ here is independent of these requested savings.

For \eqref{eq:test}, the sum of absolute Laurent coefficients
of $W_0$ is $\le\exp(O(jR))=\exp(o(H))$. Indeed $W$ has
absolute sum $O(P)$ and the second test before normalization
has absolute sum $O(\log(4A_0))$. The denominators cost at
most a fixed power of $B$ before taking the power $2m_1$.
Further, the logarithms of the numerator and denominator
indices are $O(m_1\log(4A_0))=O(B)$ by \eqref{eq:margins}.
Thus the hypotheses are satisfied.

If a test fails at a point in \eqref{eq:high}, it still
exceeds half its threshold at the nearest grid point used
for Lemma~\ref{lem:depthupper}, taking the mesh sufficiently
fine within the present rectangle. Indeed the derivative of
$W$ is $O(P\log P)$ and the derivatives of the second sum
in $\xi$ and $v$ are $O((\log(4A_0))^2)$ by absolute
summation. We may also round $\xi$ to a mesh of step at
most $B^{-3}$. There are only integer cutoffs to test in
$Q$, and the logarithm of the number of choices is
$O(R\log R)=o(k)$. Except on the error set of
\eqref{eq:shorttime}, the exponent $-k\Re j(z)$ there is
at least $k(\tau-l)-1$. Since $W_0\ge1$ at that point,
\eqref{eq:positive}--\eqref{eq:test} and
\eqref{eq:weightedtilt} bound the probability for each
grid test by
\[
        \ll \exp(-H+O(k)+kl-C_3 k(1+l))+\e^{-4H}.
\]
For $C_3$ large enough the sum over all choices and $l$
is $O(\e^{-H})$. This proves the lemma. In fact for any
fixed $C_4$ we can obtain $O(\exp(-H-C_4 k))$ by increasing
$C_3$ and taking the error in \eqref{eq:shorttime}
sufficiently small.
\end{proof}

\section{A summable model for the cofactor sums}
\label{sec:model}

At a point satisfying Lemma~\ref{lem:forced}, we want a
model in which the dependence on $v$ is confined to the
smallest primes. Let $c(n)$ be multiplicative, with local
series
\begin{equation}\label{eq:model}
          (1-\lambda_p u)^{-\alpha},\qquad
          \lambda_p=\begin{cases}
                 -1,&p\le P,\\
                 m_p,&p>P .
                    \end{cases}
\end{equation}
The model is independent of $v$. If we simply replaced
$c(n)$ by its absolute value, the logarithmic gain from
\eqref{eq:smoothd} would reappear. The point of
\eqref{eq:model} is the following summable cancellation.

\begin{lem}\label{lem:summable}
Uniformly for large $B$,
\begin{equation}\label{eq:summable}
        \sum_{j\ge0}\sup_{2^j\le u<2^{j+1}}
              \frac1u\left|\sum_{n\le u} c(n)\right|\ll 1 .
\end{equation}
\end{lem}

\begin{proof}
For $p>B$, $|\lambda_p|\ll k p^{-s}$, and for $p\le B$,
$|1+\lambda_p|\ll p^s/k$ by \eqref{eq:bessel}. Thus
\[
      \sum_{p>B}\frac{|\lambda_p|}p+
                \sum_{p\le B}\frac{|1+\lambda_p|}p\ll1.
\]
Compare the Euler factors with those of
$d_{-\alpha}(n)\one_{\{P^+(n)\le B\}}$. In the quotient,
the first coefficients have just been bounded in absolute
sum with weight $1/p$, up to $\alpha$. All higher coefficients
are majorized by $d_{2\alpha}(p^l)$ and cost $O(p^{-2})$
in the local sum. Thus the model is the convolution of
the restricted $d_{-\alpha}$ with coefficients $a(d)$
satisfying $\sum |a(d)|/d\ll1$. Convolution by such a
sequence preserves the bound in \eqref{eq:summable}.
Indeed for each $d$ the intervals for $u/d$ have bounded
overlap with the original dyadic intervals, with terms
below 1 taken to be zero.

For unrestricted coefficients,
\begin{equation}\label{eq:SD}
                  \sum_{n\le u}d_{-\alpha}(n)
                          \ll_\alpha u/(\log(2u))^{1+\alpha}.
\end{equation}
For example apply \cite[Theorem~1, (1.5)]{GranKouk} with
prime value $-\alpha$, divisor majorant $d_\alpha$ and
fixed nonintegral saving exponent $>2\alpha+2$ in the
prime number theorem. The expansion is bounded as in
\eqref{eq:SD}, also for integral $\alpha$, when the
reciprocal gamma factors vanish. This gives the required
summability before restricting prime factors. For
$u\le B^{C_1}$ with $C_1$ fixed we can restore the restriction
by convolution with the coefficients of
$\prod_{B<p\le B^{C_1}}(1-p^{-z})^{-\alpha}$. The absolute
sum with weight $1/n$ is $O_{C_1,\alpha}(1)$ by Mertens'
estimate.

To treat the entire tail put
\[
       F(v)=\e^{-v}\sum_{\substack{n\le \exp(v)\\P^+(n)\le B}}
                      d_{-\alpha}(n),\qquad F(v)=0\quad(v<0).
\]
Logarithmic differentiation of the restricted series and
partial summation give for $v\ge0$
\begin{equation}\label{eq:renewal}
     v|F(v)|\le\int_0^\infty \e^{-w}|F(v-w)|\dd w+
       \alpha\sum_{\substack{p\le B\\ l\ge1}}
             \frac{\log p}{p^l}|F(v-l\log p)|.
\end{equation}
Indeed split $v=\log n+(v-\log n)$ in the sum. The first
term uses the convolution with $-\alpha\log p$ at each
$p^l$, and integrating the partial sums gives the second.
The total mass of the two positive kernels in
\eqref{eq:renewal} is $O_\alpha(R)$. Sum the suprema on
intervals $[j\log 2,(j+1)\log 2)$ with $j\log 2\ge C_1 R$
up to an arbitrary final index. For each nonnegative
translation in the kernels, a previous interval contributes
at most twice and no later index is needed. After division
by $C_1 R$, the result is at most half the whole finite
sum if $C_1$ is sufficiently large. Absorb and use the
preceding bound on the initial range, increasing its
constant exponent by one to cover a final partial interval.
Let the final index go to infinity. This proves the lemma.
\end{proof}

\subsection{Restoring the smallest primes}
Define $g_v$ by the local factors
\[
             \left(\frac{1+u}{1-f_v(p)u}\right)^\alpha
                     \quad(p\le P)
\]
and 1 for $p>P$. For any fixed $\epsilon>0$ we have
\begin{equation}\label{eq:smallcorrection}
         \sum_{d\ge1}|g_v(d)|^2 d^{-s''}
                      \ll_\epsilon\exp(\epsilon W(v)).
\end{equation}
The first coefficient at $p\le P$ is $\alpha(1+f_v(p))$.
The other coefficients are bounded by $d_{2\alpha}(p^l)$
and their contribution to the local sum is $O(p^{-2s''})$.
For all but a fixed number of primes
$\alpha^2p^{s'-s''}\le\epsilon$. Multiply the resulting
bounds on the local sums. This explains the two different
weights $s',s''$ in \eqref{eq:sprime}.

We will replace $d_\alpha(m)f_v(m)$ by $(g_v*c)(m)$.
The two sequences agree through $P$. The control of their
difference on larger indices uses \eqref{eq:forced}, and
we will need it even when $v$ is chosen after inspecting
the whole cell.

\section{Replacing the cofactors at the selected ordinates}
\label{sec:replacement}

The bound \eqref{eq:forced} is on the line of absolute
summation for finite Euler products with weight $1/p$.
To apply it to a partial sum in $m$, use Fourier inversion
in $\log m$. This time we need multiplicative twists of
$m$, so the additive separation \eqref{eq:df} will be
replaced by a smoothed step in the logarithm.

\subsection{A Fourier cutoff}
On $A\le m<2A$ an interval of integers is cut out exactly
by a smooth function of $\log(m/A)$ supported on a fixed
bounded interval. Place endpoints at half-integers before
taking logarithms and convolve the indicator in the log
variable with a smooth probability density supported on
$[-c/A,c/A]$ for sufficiently small absolute $c$.
The Fourier transform is bounded by
\begin{equation}\label{eq:logkernel}
        C_N \min(1,|\xi|^{-1})(1+|\xi|/A)^{-N}
\end{equation}
for every fixed $N$, by the transform of the indicator
and integration by parts for the smoothing. The same
bound holds on multiplying the cutoff by $\exp(\beta v)$
in its argument $v$ for $\beta$ in a fixed real compact
interval. Indeed the exponential splits across the
convolution. The $L^1$ norm is $O(\log(2A))$.
In separating $mp\le X$ one can let the upper endpoint
depend on $p$, taking the log of
$(\lfloor X/p\rfloor+1/2)/A$ after capping the segment
to the dyadic interval. At each frequency the extra
coefficient on $p$ is bounded by the same envelope
\eqref{eq:logkernel}, independent of the ordinate.

\subsection{The difference on a dyadic range}
Let $e_v(m)=d_\alpha(m)f_v(m)-(g_v*c)(m)$.
At points of \eqref{eq:high} satisfying the conclusions of
Lemma~\ref{lem:forced}, for any interval $I\subset[A,2A)$,
$A\le A_0$, we claim
\begin{equation}\label{eq:replacement}
       \left|\sum_{m\in I}e_v(m)m^{-s-x-\ii\xi}\right|
         \ll B^{-\xi_0/2} A^{1-s-x},
             \qquad |\xi|\le A_0^4.
\end{equation}
For $2A\le P$ there is nothing to prove. Otherwise take the
Euler products of the two sequences restricted to primes
$p\le2A$. At $1+\ii r$, $|r|\le A_0^{10}$, their logarithms
differ by $O(B^{-\xi_0}+1/P)$, by \eqref{eq:forced} and
absolute summation of the higher prime powers for $p>P$.
Indeed their factors at the smallest primes agree exactly.
Both products have absolute coefficient sums with weight
$1/n$ bounded by a fixed power of $\log(2A_0)$ by Mertens'
estimate, as all local parameters have modulus at most one.
Consequently the difference of the products is
$O(B^{-\xi_0}(\log(2A_0))^C)$, decreasing $\xi_0$ if needed.

Isolate $I$ with the preceding cutoff including the factor
$(m/A)^{1-s-x}$. Up to frequency $A_0^8$ the estimate on
the products applies even with the shift $\xi$. The integral
outside this range costs less than any fixed negative
power of $A_0$ by \eqref{eq:logkernel} and the absolute
coefficient sums. The total logarithmic cost is absorbed
by $B^{\xi_0/2}$ since $\log A_0=K_0 R\log R$.
This proves \eqref{eq:replacement}. For arbitrary $\xi$
we can use the same estimate with the saving replaced
by a fixed power of $\log(2A_0)$.

\subsection{An error majorant valid on the selected points}
Recall that $M=1$ here. In $C_t(x+\ii u)$, up to the
common phase $X^{\ii u}$, the terms with $m\le A_0$ are
\[
      \alpha\sum_{\substack{p>\Xt,\,m\le A_0\\mp\le X}}
        f_v(p)p^{-s} d_\alpha(m) f_v(m)m^{-s}(X/(mp))^x.
\]
On $m\sim A$, $p\sim D$, separate $mp\le X$ using
\eqref{eq:logkernel}. Take \eqref{eq:replacement} for
the $m$ sum of errors up to frequency $A_0^4$ and the
absolute bound beyond. In the latter case the integral
of the envelope saves any fixed power of $A_0$. For each
frequency the remaining prime sum, after removing a unit
scalar and the envelope, has form
\[
       \sum_{p\sim D}\beta_p p^{-s-\ii t}(D/p)^{x+\ii(v-t)}
\]
with $|\beta_p|\le1$ independent of the evaluation point
and of $t$. By \eqref{eq:bt}, the supremum over
$|x|\le\gamma$, $|v-t|\le1$ has norm in $L^2$ at most
$C D^{1-s}/(\sqrt Y L)$. Including the factors $A^{1-s}$
and $(X/(AD))^x$ and integrating the envelope gives a
positive majorant of norm
\[
             \ll B^{-\xi_0/2}\e^{-H/2}
                       \log(2A)(AD/X)^{1-s-\gamma}.
\]
It is a variable defined on all cells, required to bound
the error only at points where Lemma~\ref{lem:forced}
applies. The supremum was taken after fixing the prime
coefficients at each frequency. Summing over $D$ geometrically
and the $O(\log(2A_0))$ ranges of $m$ gives a common error
majorant $E_1(t)$ satisfying
\begin{equation}\label{eq:E1}
                             \Et E_1^2\ll\e^{-H}.
\end{equation}

\subsection{The main term of the replacement}
Up to the same common phase the model is
\begin{equation}\label{eq:mainmodel}
 \alpha\sum_{d\le A_0} g_v(d)d^{-s}
  \sum_{\substack{p>\Xt\\pd\le X}} f_v(p)p^{-s}
      (X/(dp))^x\sum_{n\le\min(A_0,X/p)/d}c(n)n^{-s-x}.
\end{equation}
Let $E_d^*(t)$ be the supremum of the modulus of the
coefficient of $g_v(d)$ here, including $\alpha d^{-s}$,
over $0\le x\le\gamma$, $|v-t|\le1$. We claim
\begin{equation}\label{eq:Ed}
                         \norm{E_d^*}_{2,t}\ll\e^{-H/2}/d .
\end{equation}

To see this, first note that \eqref{eq:summable} implies
\begin{equation}\label{eq:weightedmodel}
  \sum_{j\ge0}
    \sup_{\substack{2^j\le u<2^{j+1}\\|\Re z|\le2\gamma,\ |\Im z|\le3}}
       u^{s-1}\left|u^z\sum_{n\le u}c(n)n^{-s-z}\right|\ll1 .
\end{equation}
Partial summation gives the endpoint term and a convolution
of the original suprema with a geometric sequence of ratio
$2^{-(1-s-2\gamma)}<1$. On $p\sim D$ put
$T'=X/(dD)$ and $U'=A_0/d$. Only $T'\ge1$ occurs.
If $T'\le U'$ the inner $n$ sum including $(X/(dp))^z$
is bounded by $(T')^{1-s}$ times a summable sequence in
the dyadic scale of $T'$, because $X/(dp)$ lies between
$T'/2$ and $T'$. When $T'>2U'$, use
$C(T')^{1-s}(U'/T')^{1-s-2\gamma}$. The intervening
ranges are bounded in number. Thus in all cases we have
a bound $b_{d,D}(T')^{1-s}$ with
$\sum_D b_{d,D}\ll1$ uniformly in $d$. Endpoints with
empty sums cause no difficulty.

The coefficients in the prime sum, apart from $p^{-\ii v}$,
are independent of the ordinate. Continue $x$ to $z$ in
\eqref{eq:weightedmodel} and, independently, $v-t$ to a
complex variable after removing the phase $D^{-\ii(v-t)}$
on this dyadic range. Only $(p/D)^{-\ii(v-t)}$ varies in
the second continuation. Apply \eqref{eq:sub} to both
variables and \eqref{eq:bt} at fixed parameters. This gives
an $L^2$ bound for the supremum of the contribution of
this range of
\[
          C d^{-s} b_{d,D}(T')^{1-s}D^{1-s}/(\sqrt Y L)
                          = C b_{d,D}\e^{-H/2}/d .
\]
Minkowski proves \eqref{eq:Ed}. In particular the sharp
cutoff inside \eqref{eq:mainmodel} has caused no logarithmic
loss.

By Cauchy--Schwarz and \eqref{eq:smallcorrection}, the
modulus of \eqref{eq:mainmodel} is at most
\[
 C_\epsilon \exp(\epsilon W(v)/2)\,E_2(t),\qquad
 E_2(t)=\left(\sum_{d\le A_0}d^{s''} E_d^*(t)^2\right)^{1/2}.
\]
By \eqref{eq:Ed},
\begin{equation}\label{eq:E2}
             \Et E_2^2\ll\e^{-H}\sum_{d\ge1}d^{s''-2}
                           \ll\e^{-H},
\end{equation}
where we have used $s''<1$. Choose $\epsilon$ so that
$\epsilon C_1\le1$ for the constant of \eqref{eq:Wforced}.
We have proved, simultaneously at the points in
\eqref{eq:high} on the admissible cells, the bound
\begin{equation}\label{eq:restored}
                  |C_{t,m\le A_0}(z)|
                         \le E_1(t)+C\e^{l/2}E_2(t)
\end{equation}
for the restriction of $C_t$ to $m\le A_0$. Both right-hand
variables have unconditional second moments. They may be
correlated with the point where the inverse is large.

\section{Completing the count at zero}\label{sec:countzero}

For a root of class $l$ as in \eqref{eq:costclass}, either
the part with $m>A_0$ accounts for half the required
amplitude, or the right side of \eqref{eq:restored} must
do so. For the former use Proposition~\ref{prop:rapid}
with $v=\tau-l\ge0$ for large $X$. For the latter use
\eqref{eq:E1} and \eqref{eq:E2} and the second moment
inequality. We obtain, on the admissible cells,
\begin{equation}\label{eq:hasroot}
       \Prt\{\text{an admissible cell has a root of class }l\}
                         \ll \e^{-H+2\tau-l}.
\end{equation}
Indeed the factor $\e^{l/2}$ in \eqref{eq:restored} uses
only half of the gain in the amplitude threshold.

All roots of this class in the cell have imaginary parts
within $h_l$ of one of them, say $u_0$, by
Lemma~\ref{lem:depthupper}. They have real displacements
at most $12R/L=o(h_l)$. Consider the disc centred at
$2h_l+\ii u_0$ with radius $4h_l$, and the concentric
disc of radius $8h_l$. The first contains these roots.
Both lie in the region of \eqref{eq:smallb} for large
$X$, with the leftmost displacement at least $-1/(2R)$
since $Rh_l\ll\sqrt{R/V}=o(1)$. At the centre the full
function has modulus $\gg\e^{-\tau}$ by \eqref{eq:smallb},
Lemma~\ref{lem:depthupper}(i) and the bound on $C_t$
outside \eqref{eq:huge}. The factor $\e^{-2h_l L}$ makes
the rapidly varying term negligible there. On the larger
disc the log modulus is at most $O(V+h_l L)$ by part (ii)
of that lemma and the same bound on $C_t$. We have
$h_l L/V\to\infty$ uniformly by \eqref{eq:margins}.
Jensen's formula therefore bounds the class count by
$O(h_l L)$.

Multiply this estimate by \eqref{eq:hasroot}, sum over
$l$ and use $\sum_{l\ge0}\sqrt{1+l}\,\e^{-l}<\infty$.
All discarded cells have the general bound $O(L)$ and
their probability is
\[
        O(\e^{-H}+\e^{-H+2\tau-20R}R^{2\alpha})
                 =o\left(\frac{\e^{-H+2\tau}}{R\sqrt V}\right).
\]
Averaging over the height, with the two endpoints again
costing $O(L)$, gives
\[
             n_f(w;U,Y)\ll Y_* L\frac{\e^{2\tau}}{R\sqrt V}.
\]
Together with Section~\ref{sec:depth} this proves
\eqref{eq:zero}. The one-point estimate used in
Section~\ref{sec:large} was proved without a restriction
on $w$ in Lemma~\ref{lem:depthupper}. Thus all parts
of Theorem~\ref{thm:outer} follow.

\section{Tilting the logarithm in the complex plane}
\label{sec:complex}

We turn to the results of Section~\ref{sec:moving}.
The first step is to work with a single branch of the
logarithm, at a point where the random product takes a
very large or very small value. In this and the next two
sections we use $z_0$ for a prescribed value of the
logarithm. We will generally let $|z_0|\to\infty$ in any
direction and keep $\sigma$ in a fixed compact subinterval
of $(1/2,1)$. Estimates and limits are uniform in this
sense unless specified otherwise.

\subsection{The maximizing parameter}
Write $g(\sigma)=\sum_p g_p$, with
\[
          g_p=-\alpha\log(1-r U_p),\qquad r=p^{-\sigma}.
\]
The local log moment generating functions defining
$\Psi_\sigma$ and their derivatives in $\lambda$ of orders
up to two converge in sum locally uniformly, by the mean
zero and square summability of the terms. The Hessian is
the covariance matrix under the probability measure
\begin{equation}\label{eq:ctilt}
          \dd\PP_\lambda
          =\exp(\lambda\cdot g(\sigma)-\Psi_\sigma(\lambda))
                                      \dd\PP .
\end{equation}
It is positive definite since even a single contribution
is supported on a curve contained in no line. As in
Section~\ref{sec:depth}, the tilted phases are independent.
The abscissa is implicit in the expectation $\EE_\lambda$.

For $q=|\lambda|$ let $\Phi_\sigma(q)$ denote $\Phi(q)$
with $s$ replaced by $\sigma$. The higher powers of primes
give
\[
                    \Psi_\sigma(\lambda)=\Phi_\sigma(q)+O(q).
\]
By \eqref{eq:scalePhi} this grows faster than $q$, so the
maximum in \eqref{eq:cumulants} is attained uniquely, at the
parameter with $\nabla\Psi_\sigma(\lambda)=z_0$. For this
choice let
\[
     a=\lambda/q,\qquad D_q=(\alpha q)^{1/\sigma},\qquad
     R_q=\log D_q,\qquad \Omega^2=|z_0|/q
\]
when $z_0\ne0$. As $|z_0|\to\infty$, $q\to\infty$ and
\begin{equation}\label{eq:ctiltscale}
 z_0=\Phi_\sigma'(q)(a+o(1)),\qquad
 |z_0|\asymp D_q^{1-\sigma}/R_q,\qquad
 I_\sigma(z_0)\sim(1-\sigma)q|z_0|.
\end{equation}
For the first formula use convex difference quotients in
two independent real directions at steps $\pm\epsilon q$.
After division by $\Phi_\sigma(q)$ the values at the displaced
points tend to the corresponding powers of the ratios
of radii, with exponent $1/\sigma$, by \eqref{eq:scalePhi}.
Letting $\epsilon$ tend to zero gives the gradient formula.
The argument is uniform, as the domination of the two tails
in \eqref{eq:scalePhi} uses only the endpoints of a slightly
larger compact subinterval. The other assertions follow by
substitution. In particular $\Omega^2\asymp D_q^{1-2\sigma}/R_q$
tends to zero.

In the notation \eqref{eq:targetscale}, uniformly for bounded
$\Im z_0$ and $\Re z_0=t_w$ with $T\to\infty$, the optimizing
$q$ at $s$ satisfies $q\sim u$ by regular variation.
This proves the orders after \eqref{eq:targetscale}. If
$T/\tau\to t_0\in(0,\infty)$, then $q/k\to
t_0^{s/(1-s)}$ and $J/H\to t_0^{1/(1-s)}$.
At $t_0=0,\infty$ the same conclusion with the limiting
conventions follows by comparison in \eqref{eq:ctiltscale}
or boundedness on compact sets.

Two further facts will be useful. First, $\Psi_\sigma(\lambda)$
is decreasing in $\sigma$ for fixed $\lambda\ne0$, even
past 1. Each local exponential moment is the circle mean
of $|(1-r U_p)^{-\alpha\overline\lambda/2}|^2$, a series
in $r^2$ with nonnegative coefficients. Second, on compact
subintervals of $(1/2,\infty)$,
\begin{equation}\label{eq:movePsi}
       \partial_\sigma\Psi_\sigma(\lambda)
          =\lambda\cdot\EE_\lambda g'(\sigma)=O(q^2).
\end{equation}
To justify differentiation, integrate the covariance of
$g_p'$ with $\lambda\cdot g_p$ along the segment of parameters
from zero to $\lambda$. The resulting bound for the norm
of the mean of $g_p'$ is $O(q r^2\log p)$ and is summable.
Local inversion of the gradient then gives
$\partial_\sigma I_\sigma(z_0)=-\partial_\sigma\Psi_\sigma(\lambda)$
at the maximizing parameter.

\subsection{The spread of a single tilted phase}
Parametrize $g_p$ by $\vartheta=\arg U_p$. Its speed is
comparable to $r$, and the argument of its tangent has
derivative
\[
                       \Re\frac{1}{1-r\e^{\ii\vartheta}},
\]
bounded above and below by positive constants. The tangent
turns once. The projection $a\cdot g_p$ has a unique maximum
at some $\vartheta_p$, with a loss from the maximum
comparable to $r$ times the squared angular distance from
$\vartheta_p$. Indeed this holds locally by the curvature
bound and elsewhere by compactness, including $r=0$ after
division of the curve by $r$. Comparing the normalizing
integral with a Gaussian as in \eqref{eq:bessel} gives
\begin{equation}\label{eq:localtilt}
 \begin{split}
 |\EE_\lambda g_p|&\ll \min(r,qr^2),\\
 \EE_\lambda |g_p-\EE_\lambda g_p|^j
       &\ll_j r^j(1+qr)^{-j/2}\qquad(j=2,3).
 \end{split}
\end{equation}
For the first estimate integrate the covariance from
parameter zero. For the second one may first centre at the
maximum point on the curve and then at the mean. The angular
density itself is at most
\begin{equation}\label{eq:angtail}
        C\sqrt{1+qr}\exp\big(-cqr\,\dist(\vartheta,\vartheta_p)^2\big),
\end{equation}
where distance is measured on the circle.

\subsection{Radial and transverse variances}
In the orthonormal basis $(a,\ii a)$, the covariance
$\Sigma_\sigma(\lambda)$ of $g(\sigma)$ under the tilt satisfies
\begin{equation}\label{eq:covariance}
 \Sigma_\sigma(\lambda)=\Omega^2
   \left(\begin{pmatrix}(1-\sigma)/\sigma&0\\0&1\end{pmatrix}
                  +o(1)\right).
\end{equation}
To see this first restrict $p/D_q$ to a compact subinterval
of $(0,\infty)$. There the angular density agrees to relative
error $o(1)$ with the linear tilt at $v=\alpha q p^{-\sigma}$
in direction $a$, since $qr^2=o(1)$. After division by
$\alpha r$, the curve itself agrees to $o(1)$ with the unit
circle. The two variances for that circle are $\mu'(v)$
and $\mu(v)/v$, with zero covariance by reflection. These
are also the two second derivatives of $\log I_0$ viewed as
a radial function.

The tails omitted in this restriction are uniformly small
on the scale $\Omega^2$ by summing $r^2/(1+qr)$ in
\eqref{eq:localtilt}. The transverse sum is thus asymptotic
to $\Phi_\sigma'(q)/q\sim\Omega^2$. The prime number theorem
gives the ratio of the two sums through
\[
 \int_0^\infty y^{-2\sigma}\mu'(y^{-\sigma})\dd y
   =\frac{1-\sigma}{\sigma}
          \int_0^\infty y^{-\sigma}\mu(y^{-\sigma})\dd y .
\]
This is integration by parts, with zero boundary terms by
\eqref{eq:bessel}. To check integrability also at $y=0$, the
variance $\mu'(v)$ of the cosine is bounded by its second
moment about 1, hence by $2(1-\mu(v))\ll(1+v)^{-1}$.
This proves \eqref{eq:covariance}.

There is a related estimate for the derivative of the
logarithm. Put $m'=\EE_\lambda g'(\sigma)$. Since
$g_p'=-(\log p)g_p+O(r^2\log p)$, we have
\begin{equation}\label{eq:mder}
              m'=-R_q z_0+O(|z_0|),\qquad
              \partial_\sigma I_\sigma(z_0)\sim q|z_0|R_q .
\end{equation}
Indeed $\sum_p|\log(p/D_q)|\min(r,qr^2)\ll |z_0|$ by
dyadic summation on either side of $D_q$. Use
\eqref{eq:movePsi} and \eqref{eq:ctiltscale} for the derivative
of the cost.

\section{Resolving a small disc under the tilt}\label{sec:block}

For the cost of a visit we need a density on a scale which
can be arbitrarily small even compared with $\Omega$.
We first give a local limit argument, then show that the
same estimate lets us control a derivative and an analytic
neighbourhood when we realize a visit.

\subsection{A block of primes}
Consider the primes in a fixed interval
\[
                  c_1 D_q<p\le c_2 D_q,\qquad 0<c_1<c_2.
\]
Under $\PP_\lambda$ the sum of their $g_p$, centred and
divided by $\Omega$, has bounded density, bounded below on
each fixed disc for $q$ sufficiently large. For the centred
and scaled \emph{full} sum, we have a normal density with
the covariance in \eqref{eq:covariance} divided by $\Omega^2$,
up to an additive error $o(1)$ uniform over the plane.

Here are details for both claims. The sum of the third
absolute centred moments, after scaling by $\Omega$, is
$O(q^{-1/2}/\Omega)=o(1)$ by \eqref{eq:localtilt}. Indeed
$r/(1+qr)^{1/2}\ll q^{-1/2}$, and the sum of the squares of
these bounds with the individual $r$ retained is
$O(\Omega^2)$. The block covariance after scaling has
both eigenvalues in a fixed compact subinterval of
$(0,\infty)$ by the same circle calculation as for
\eqref{eq:covariance}. Expansion of each characteristic
function through degree two now gives a difference $o(1)$
on bounded frequency sets from the Gaussian characteristic
function with the current covariance. The largest individual
variance after scaling tends to zero, so the error from
multiplying the expansions tends to zero as well.

For integrable control use just the block, of size
$n\asymp D_q/R_q$. Multiply each individual centred and
scaled term by $\sqrt n$. Its curve and angular density
range in compact families in $C^2$, with limiting curves
translated circles of radii bounded above and below and
limiting densities everywhere positive. Thus each of these
characteristic functions has modulus
\[
 \le\e^{-c|\xi|^2}\quad (|\xi|\le c'),\qquad
 \le\rho<1\quad (c'\le|\xi|\le C'),\qquad
 \ll|\xi|^{-1/2}\quad(|\xi|\ge C').
\]
The first bound follows from the covariance and bounded
third moments, the second from compactness and nonconstant
projections, and the last by the first and second derivative
argument of Lemma~\ref{lem:joint} with bounded $C^1$ weights.
Multiply at $\xi/\sqrt n$. The middle annulus costs
$O(n\rho^n)$ in the integral, and the outer region has
bound $(C\sqrt n/|\xi|)^{n/2}$, integrable with integral
$o(1)$ for $C'>2C$. The central region admits Gaussian
domination. Fourier inversion proves both assertions.
In particular the tilted density at its mean satisfies
\begin{equation}\label{eq:locdensity}
       p_\lambda(z_0)\sim
          \frac{1}{2\pi\Omega^2}\sqrt{\frac{\sigma}{1-\sigma}} .
\end{equation}
For later use, the block alone gives an upper bound
$O(\Omega^{-2})$ for the unscaled density even upon
changing the abscissa by $O(1/R_q)$ in the tilt and
the values with $\lambda$ fixed. The normalized curves
and densities still have the same compactness and
nondegeneracy properties. The bound applies also when
the local logarithm series on the block end at arbitrary
degrees at least one.

\subsection{Giving a weight to the derivative}
Write $q_\sigma(z_0)$ for the density at $z_0$ of
$g(\sigma)$ with weight $|g'(\sigma)|^2$ under the
original law. We claim
\begin{equation}\label{eq:weightedlocal}
        q_\sigma(z_0)\sim
          \frac{1}{2\pi}\sqrt{\frac{\sigma}{1-\sigma}}\,
                   q |z_0| R_q^2\e^{-I_\sigma(z_0)} .
\end{equation}
Under the tilted law the density with weight
$|g'(\sigma)-m'|^2$ is $O(\Omega^{-2})$. In fact split
the primes into two disjoint groups each containing a block
as above. Bound the squared centred derivative by twice
the sum of the two squared centred derivatives. For either
term, the \emph{other} group gives the density bound by
independence. The squared centred derivative of a group
has mean $O(1)$ by $\sum_p(\log p)^2p^{-2\sigma}\ll1$.
Cauchy--Schwarz for the cross term with $m'$ gives the claim
by \eqref{eq:mder}, \eqref{eq:locdensity} and the change
of measure at the value $z_0$.

The densities used here are continuous, so these comparisons
of measures hold pointwise. For instance condition on the
complement of the finite set of primes used for the joint
log density in Lemma~\ref{lem:joint}. Its density in four
real dimensions is continuous by Fourier inversion, uniformly
for $\sigma$ in a compact interval. At fixed tilt, multiplying
by a smooth exponential weight on this compact support
preserves continuity. Integrating the derivative coordinate
with a quadratic weight after translation is justified by
the second moment of the derivative from the other primes.
The same reasoning works locally in $\sigma,\lambda$, by
uniform bounds on higher fixed moments of the centred sums
and continuity in those moments. Such bounds follow from
independence and summability of the squared bounds for
the individual terms.

\subsection{A visit with analytic control}
For use in the lower bounds, we give a version with
additional restrictions. Let $K$ be a fixed compact set in
$\Re z>1/2$ including a neighbourhood of $s$ and the
discs used for the two anchors, now in the original variable.

\begin{lem}\label{lem:tinyvisit}
Suppose $T\le\tau+C_0$ with $C_0$ fixed and
$s\le\sigma\le s+B^{-4}$. There are constants $C_1,C_2>0$
such that for all $0<d\le B^{-C_2}$ the event
\begin{equation}\label{eq:tinyvisit}
 \begin{split}
  5d/4<&\,|G(\sigma)/w-1|<7d/4,\qquad
                B^{-C_1}\le |g'(\sigma)|\le B^{C_1},\\
       &\hspace{27mm}\sup_K |g|\le B^{C_1}
 \end{split}
\end{equation}
has probability at least $B^{-C_1}d^2\e^{-J}$.
\end{lem}

\begin{proof}
Take $z_0=z_w$. At $s$ and throughout this range of
$\sigma$, $q\ll k$ by \eqref{eq:ctiltscale}. For instance
$(\alpha k)^{1/\sigma}\asymp B$ uniformly since
$(\sigma-s)\log B=o(1)$. By \eqref{eq:movePsi} at the
two maximizing parameters, $I_\sigma(z_w)=J+O(1)$.

For $|z_w|$ large, reserve the block
$D_q<p\le(1+\epsilon)D_q$ for a small fixed $\epsilon>0$.
Its contribution to $g'(\sigma)$ is bounded, for
\emph{every} choice of its phases, by $C\epsilon |z_w|R_q$
for large $q$, by the prime number theorem. Choose $\epsilon$
small in view of \eqref{eq:mder}. On the complement of
this block we can require all of the following with tilted
probability at least $1/2$.
\begin{itemize}
\item The sum at $\sigma$ is within $C_3\Omega$ of its mean
for a sufficiently large fixed $C_3$.
\item The sum of the derivatives is within $|z_w| R_q/4$
of its mean.
\item The supremum of the sum of the logarithms on a
slightly enlarged $K$ is bounded by a fixed power of $B$.
\end{itemize}
The first two follow from the variance bounds. For the
third, take a lower abscissa $\sigma_0>1/2$ with a margin.
The centred sum has bounded second moment of the supremum
by independence and \eqref{eq:sub}. The deterministic
mean is bounded by
\[
        C\sum_p p^{-\sigma_0}\min(1,q p^{-\sigma})
                        \ll 1+D_q^{1-\sigma_0},
\]
using the derivative of the local tilted mean along the
segment of parameters. The block has the same supremum
bound by absolute summation. The derivative and supremum
requirements thus survive the choice of its phases.

Choose the block to put the full logarithm in the inverse
image of the required annulus near $z_w$. This has area
$\asymp d^2$ and lies within $O(d)$ of $z_w$. The required
block values are within $O(\Omega)$ of their mean since
$d=o(\Omega)$ for $C_2$ large. The lower density just
proved gives probability $\gg d^2/\Omega^2$. The change
back to the original law has factor
$\exp(-I_\sigma(z_w)+O(qd))$ there, as required.

For bounded $|z_w|$ apply the support and local inversion
argument of Lemma~\ref{lem:joint} to the log pair, aiming
at $(z_w,1)$. The bound on the remaining product on $K$
can there be replaced by a bound on its logarithm by the
same almost sure finiteness argument. The positive bound
persists for nearby $\sigma$ by continuity of the local
inverse and by restricting the remaining analytic functions
to a fixed norm bound on a slightly larger compact.
A finite cover takes care of the bounded range.
\end{proof}

\section{The contribution of the nearest logarithms}
\label{sec:ordinary}

We prove Theorem~\ref{thm:density}. First count a single
value $z_0$ of the logarithm over an interval of height one.
Fix $0<b_0\le b$ with $s+b_0<1$. The expected count in
$s\le\Re z\le s+b_0$ is
\begin{equation}\label{eq:areaf}
                     \int_s^{s+b_0}q_\sigma(z_0)\dd\sigma .
\end{equation}
For a proof, integrate first against a nonnegative continuous
function of $z_0$ with compact support. The area formula for a
holomorphic function, with Jacobian $|g'|^2$ and multiplicities,
followed by Fubini and stationarity, gives equality after
integration. The densities on the right are continuous as
explained after \eqref{eq:weightedlocal}. The expected count
is continuous for large $|z_0|$ by absence of boundary
zeros almost surely and Jensen on discs based sufficiently
far to the right, where $g$ is bounded by absolute convergence.
Here absence of boundary zeros follows by the same mesh
argument as for \eqref{eq:slowlimit} with the log density.
The compact supremum of $g$ has bounded second moment.
Thus \eqref{eq:areaf} holds pointwise in the range we need.

In \eqref{eq:areaf} put $v=I_\sigma(z_0)-I_s(z_0)$,
using the strictly positive derivative in \eqref{eq:mder}
for large $|z_0|$. By \eqref{eq:weightedlocal} the integral
is asymptotic to
\begin{equation}\label{eq:logdensity}
             \frac{1}{2\pi}\sqrt{\frac{s}{1-s}}\,
              R_s(z_0)\,\e^{-I_s(z_0)},
\end{equation}
where $R_s(z_0)$ denotes $R_q$ evaluated at $s$ and the
maximizing parameter for $z_0$. Indeed, after removal of
$\exp(-I_s(z_0))$, the integrand in $v$ is asymptotic to
$(2\pi)^{-1}\sqrt{\sigma/(1-\sigma)}\,R_q\e^{-v}$.
Uniformly $R_q\sim\log |z_0|/(1-\sigma)$ and $\sigma\to s$
for bounded $v$. The exponential dominates the rest and
the upper endpoint tends to infinity.

The remaining part of the strip makes a negligible contribution.
To see this, fix $\sigma_0\in(s,s+b_0)$. On its bounded
portion to the right of $s+b_0$, for $h\ge1$,
\[
               \EE\exp(h\sup|g|)\le\exp(C h^{1/\sigma_0}) .
\]
Use the larger of four signed coordinate projections to
bound the modulus up to a fixed factor, apply \eqref{eq:sub}
to their exponentials, and use the estimate for $\Psi$
at $\sigma_0$ and monotonicity. Farther right the logarithm
is bounded deterministically. Markov's inequality optimized
in $h$ and the bounded second moment of the count from
Jensen give a contribution
$O(\exp(-c|z_0|^{1/(1-\sigma_0)}))$, negligible by
\eqref{eq:ctiltscale} at $s$.

\subsection{A second contribution on the negative ray}
Now sum \eqref{eq:logdensity} over the logarithms of $w$.
For $|v|\le2\pi$ we have
\begin{equation}\label{eq:transverse}
         \frac{\dd^2}{\dd v^2} I_s(t_w+\ii v)
                           =(1+o(1))u/T .
\end{equation}
Indeed the Hessian of the cost is the inverse of the
covariance at the corresponding parameter, by local
inversion of the gradient. Its radial direction tends
to the real axis and its modulus parameter is asymptotic
to $u$. Use \eqref{eq:covariance} in the transverse direction.
In particular the parameter itself changes by $O(u/T)$
on this bounded segment.

The cost is even in $v$. Integrating \eqref{eq:transverse}
twice gives, uniformly for $0\le v_1\le v_2\le2\pi$,
\[
       I_s(t_w+\ii v_2)-I_s(t_w+\ii v_1)
           =(1+o(1))\frac{u}{2T}(v_2^2-v_1^2).
\]
This proves \eqref{eq:angular}. For $|v|\ge2\pi$ convexity
gives a cost at least $J+c(u/T)|v|$. Since $u/T\to\infty$
and $R_s(t_w+\ii v)\asymp\log(T+|v|)$, such terms are
negligible in sum relative to the first. The two closest
branches have absolute angles $\theta,2\pi-\theta$.
At $\theta=0$ one may choose either of the two equally
distant second branches. Both prefactors $R_s(z_0)$ are
asymptotic to $R_w$. The difference of the squared angles
is $4\pi(\pi-\theta)$. If the resulting cost difference
is bounded we have it to additive error $o(1)$, and if it
tends to infinity the second term is negligible. Summing
proves \eqref{eq:density}.

\section{An upper bound in terms of the complex cost}
\label{sec:loglaw}

We prove the upper bound of Theorem~\ref{thm:loglaw}.
If $T\ge\tau+C_0$ with $C_0$ large and fixed, then $J\ge H$
by using the real parameter $\pm k$ in \eqref{eq:cumulants}
and the bound $\Psi_s(\pm k)\le\Phi(k)+O(k)$.
Theorem~\ref{thm:outer} gives both inequalities required,
including at zero. Hence assume
\begin{equation}\label{eq:medium}
       T\le\tau+C_0,\qquad r=|w|>0,\qquad
       H_1=H-2\log(M/r)=H'+O(1).
\end{equation}
Here $T=O(V)$, $J=O(H)$ and $H_1\sim H$. We normalize
distances by $r$, even for small targets.

\subsection{The cost of a nearby value in a cell}
In \eqref{eq:parts} put $D_+=D_{+,t}$ and
\[
                           Q=(M/r)\sup|C_t|
\]
on the fixed rectangle near the line. We may enlarge the
ordinate bound by any fixed amount in Proposition~\ref{prop:rapid}
by the same proof. In particular we have
\begin{equation}\label{eq:Qprice}
  \Prt(Q\ge d)\ll \e^{-H_1} R^{2\alpha}/d^2\quad(0<d\le1),
  \qquad \Et\min(1,Q)^2\ll B^C\e^{-H_1}.
\end{equation}
Integrate from $\e^{-H}$ to 1 and use the trivial bound
below $\e^{-H}$. Except with probability $O(X^{-c_1})$
the equation in the cell, divided by $w$, is
\begin{equation}\label{eq:relativepart}
 \frac{P_{X,f}(s+\ii t+z)}{w}-1
       =D_+(z)/w-1+\e^{-Lz}A_t(z)+O(X^{-c_1}),
 \qquad A_t(z)=(M/w) C_t(z) .
\end{equation}
Indeed the factor $M/r=\exp(O(V))$ costs an arbitrarily
small power of $X$ by \eqref{eq:margins}. The rapidly
varying term is $O(X^{-c_1})$ at $x\ge\gamma$ as well.
All errors hold on fixed margins when derivatives are used.

Discard $Q>B^{-8}$ at a cost $O(B^C\e^{-H_1})$ in probability.
A root anywhere in $0\le x\le b$, $|\Im z|\le1$ now requires
\begin{equation}\label{eq:neednear}
                           |D_+(z)/w-1|\le 2 B^{-8}.
\end{equation}
For $b=\infty$ one can use a fixed bounded strip when the
target stays away from 1. Otherwise the additional tail of
Section~\ref{sec:one} contributes $O(1/L)$ to the normalized
count, covered by the term $\e^{-J}/L$ since $J=O(1)$.

Take $j=\cJ_{B^A,t}$ in \eqref{eq:shorttime}. Use a grid
of mesh a sufficiently large negative power of $B$ in the
rectangle, with the error in $j$ smaller than $B^{-10}$.
Write $\lambda$ for the maximizing parameter for $z_w$ at
$s$. We have $|\lambda|\ll k$. Because $\Psi_s$ is even in
the imaginary coordinate, $\Im\lambda$ has the sign of
$\Im z_w$ when nonzero. Thus for at least one
$\lambda'\in\{\lambda,\overline\lambda\}$, on the grid
we have
\[
                         \lambda'\cdot j\ge\lambda\cdot z_w-1 .
\]
This handles every lift of the logarithm at once.
The corresponding torus moment is bounded by
$\exp(\Psi_s(\lambda)+O(1))$. Indeed the log moment of the
truncated sum differs from $\Psi_{s+x}(\lambda')$ by
\begin{equation}\label{eq:truncatePsi}
    O\left(k P_0^{1/2-s}\log^2 P_0+k^2 P_0^{1-2s}\right)
\end{equation}
for $P_0=B^A$ or $L^A$, using the sum of omitted higher
powers and the mean-zero expansion at primes $p>P_0$.
The same estimate holds at $x\ge-1/R$ with $s$ replaced
in the bound by $s-1/R$. Take $A$ large and use monotonicity
for $x\ge0$. By \eqref{eq:positive}--\eqref{eq:test},
\begin{equation}\label{eq:costcell}
    \Prt\{\text{\eqref{eq:neednear} somewhere in the cell}\}
                          \ll B^C\e^{-J}.
\end{equation}
The constants in the exponentially small errors can be
chosen since $J=O(H)$. Using $O(L)$ points on a cell and
averaging, this gives
\[
         n_f(w;U,Y)/(YL)\ll B^C(\e^{-H_1}+\e^{-J}).
\]
Endpoint errors $O(1/Y)$ are smaller. This estimate is
enough if $H\ge L^\kappa$ for any fixed $\kappa>0$,
since then $L$ itself is at most polynomial in $B$.
It also suffices if $H_1-J\le C_1\log B$ for any fixed
$C_1$. We will take $\kappa$ small and $C_1$ large.

\subsection{A joint bound with the cost retained}
Suppose $H\le L^\kappa$. Write $r_L=L^{-1/2-\nu}$ as before.
For $|v|\le2$ and $r_L\le d\le B^{-6}$, $b_1\ge r_L$,
we claim that on a set of cells $\cA$ with complement
of probability $O(\e^{-4H})$,
\begin{equation}\label{eq:nearjoint}
 \Prt\big(\cA,\ |D_+(\ii v)/w-1|\le d,\
                |D_+'(\ii v)/w|\le b_1\big)
            \ll B^C\e^{-J} d^2\min(1,b_1^2).
\end{equation}
One can omit the derivative with the factor 1.
Use \eqref{eq:shorttime} with $P_0=L^A$ and error $L^{-20}$
in the logarithm and derivative to define $\cA$.
The event restricts the real and imaginary parts of
$j=\cJ_{P_0,t}(\ii v)$ to intervals of size $O(d)$, the
second modulo $2\pi$, and $j'$ to a disc of radius $O(b_1)$
when $b_1\le1$. It also implies the preceding inequality
$\lambda'\cdot j\ge\lambda\cdot z_w-1$ for one of the
two choices of parameter.

Multiply the Fourier majorant of Section~\ref{sec:fourier}
by the positive test $E_{2m}(\lambda'\cdot j)$ of
Section~\ref{sec:short}. The proof of \eqref{eq:weightedCF}
applies to this polynomial weight. Indeed its indices and
absolute coefficient sum are at most $\exp(O(H\log L))=\exp(o(L))$.
The degree of the \emph{oscillatory} Taylor comparison
is still a sufficiently small constant times $L/\log L$.
Its error thus remains exponentially small in $L$.

On the torus, condition outside the fixed set $S$ of
Lemma~\ref{lem:joint}. The integral of the majorant costs
$O(d^2\min(1,b_1^2))$. The expectation of the supremum of
the weight over the phases of $S$ is at most
$B^C\exp(\Psi_s(\lambda))$. For the true exponential, the
derivatives of the exponent in each of these angles are
$O(k)$ by absolute summation at a fixed prime. Its maximum
is therefore reached within a factor $\e$ on a box of
normalized volume $\gg(1+k)^{-|S|}$. Use
\eqref{eq:truncatePsi} for the full expectation. For the
Taylor remainder use \eqref{eq:tailTaylor} with the
supremum. Dividing by the lower bound from
\eqref{eq:positive} proves \eqref{eq:nearjoint}.

\subsection{Optimizing the two bounds for duration}
Impose $\sup |D_+|\le\e^{3H}$ on the anchor discs, and
\eqref{eq:logsize} near the line, losing probability
$O(\e^{-4H})$ by the second moment and the logarithmic
estimates. Let $h=L^{-9/10}$ and
\[
                \Delta_1=\max\{\e^{-(H_1-J)/3},L^{-1/2}\}.
\]
We can assume $H_1-J>C_1\log B$. With $C_1$ large and
$\kappa$ small we have
\[
      \Delta_1\le B^{-7},\qquad H\log L=o(hL),\qquad
                         hVR=o(L^{-1/2}).
\]
By the component argument of Section~\ref{sec:interior},
on $x\ge h$ there are $O(H)$ roots per cell. Indeed the
lower bound outside the discs is now $\exp(-C H\log L)$
after normalization by $M$. Combining with \eqref{eq:costcell}
gives a normalized contribution $O(B^C\e^{-J}/L)$ on the
retained cells.

For $0\le x\le h$ the same Jensen argument as in
Section~\ref{sec:surplus} gives $O(hL)$ roots per piece
of length $h$. If one occurs in the piece,
\[
             |D_+(\ii v)/w-1|\le Q+C hVR
\]
throughout it, using \eqref{eq:logsize} for the variation
of the logarithm from the root. Recall $Q\le B^{-8}$.
Below distance $\Delta_1$ apply \eqref{eq:nearjoint}
without the derivative. At larger distances the last
bound is at most $2Q$, since $hVR=o(\Delta_1)$.
For $2Q|D_+'(\ii v)/w|>\Delta_1$ use
Lemma~\ref{lem:analytic} for $(D_+-w)/M$, which bounds
the length by $O(H^2 Q^2/\Delta_1)$ because the ratio
of distance to speed is unchanged by normalization.
Otherwise sum \eqref{eq:nearjoint} on dyadic distances
$(d/2,d]$ with velocity bound $2\Delta_1/d$. There are
$O(1+H)$ scales, each costing at most $B^C\e^{-J}\Delta_1^2$.
Use \eqref{eq:Qprice} in the length bound and the unit
estimate on discarded cells. The resulting upper bound
after division by $YL$ is
\[
        \ll B^C\big(\e^{-H_1}+\e^{-J}/L+
                \e^{-H_1}/\Delta_1+\e^{-J}\Delta_1^2\big).
\]
Substituting $\Delta_1$ proves the upper half of
\eqref{eq:loglaw}.

\section{Three ways of attaining the logarithmic order}
\label{sec:realize}

Continue with \eqref{eq:medium}. We need the largest of
three lower bounds, so the choices of phases here need
not agree. We use powers $B^{-C}$ with possibly different
fixed exponents. All the counts can be obtained with simple
points strictly inside the strip.

\subsection{Without a close approach to the target}
For $r\ge1$, the contribution of order $\e^{-H_1}$ to
$Z/(YL)$ follows from Theorem~\ref{thm:first} on an interval
of length $Y_*$. For $r<1$, use the centres in the proof of
\eqref{eq:depth} before subtraction of $w$. The modulus there
lies between $c_D\e^{-\tau}$ and $C_D\e^{-\tau}$ throughout
the small rectangle, where $D$ was the fixed downward shift
in depth. We can arrange $c_D\to\infty$ by increasing $D$.
Indeed the change from the central logarithm over the
rectangle is bounded independently of large fixed $D$,
by the derivative estimates there with $k'/k\to1$.
If $r\ge2C_D\e^{-\tau}$, the distance to the target
is comparable to $r$. Otherwise repeat the construction
with a larger fixed shift $D'$ giving $c_{D'}>4C_D$.
The distance is again comparable to $r$ since
$r\ge\e^{-\tau-C_0}$. In both cases there are enough
centres to keep $\lfloor c_*Y_*r^{-2}\rfloor$, and
the same last-prime alignment and local count work with
logarithmic derivative $O(VR)$. The normalized contribution
is $\gg\e^{-H_1}/(R\sqrt V)$.

\subsection{An interior point of the product}
For the third term we may assume $J\le H_1$. Take
$\sigma=s+B^{-4}$ in Lemma~\ref{lem:tinyvisit}. On a disc
at $\sigma$ of a sufficiently small negative power of $B$
as radius, the first two derivatives of $G/w$ are bounded
by a fixed power of $B$. Indeed bound the derivatives of
$g$ first and take the disc small enough that $g$ varies
by at most 1. The first derivative of $G/w$ at the centre
is bounded below by a negative power of $B$.
Choose a circle of radius $B^{-C_3}$ inside that disc and
to the right of $s$, small enough for the linear term to
dominate the quadratic error. Then choose $d=B^{-C_4}$
small enough that the linear term dominates the residual
value as well, with a fixed margin in both comparisons.
All choices are possible in this order by the lemma.

At any one ordinate transfer to the full sum with random
phases. The mean square error on a fixed compact is
$O(X^{-c_2})$ by \eqref{eq:torus}. Even after division
by $w$ this is sufficient for a probability loss negligible
compared with $B^{-C}\e^{-J}$ since $J=O(H)=o(L)$.
The circle still gives a simple root. Expectation at
integer centres away from the ends and then translation
give $\gg Y B^{-C}\e^{-J}$ points.

\subsection{Close approaches on the line}
For the middle term we need only consider
\[
              C_5\log B\le H_1-J\le(3/2)\log L .
\]
The first bound takes care of smaller differences up to
powers of $B$, the interior construction of larger ones.
Set
\[
                      d=B^{C_6}\e^{-(H_1-J)/3}.
\]
We choose $C_6$ large and then $C_5$ large enough to make
$d$ at most any required fixed negative power of $B$.

Apply Lemma~\ref{lem:tinyvisit} at $\sigma=s$, transferring
this time to the sum with the last primes $\cP_X$ removed.
The error is again negligible, since $d\ge \exp(-O(H))$.
As in Section~\ref{sec:visits}, integration gives a choice
of the unreserved phases with visits of total length
$\gg Y d^2\e^{-J}B^{-C}$ at relative distances between
$d$ and $2d$. The speed after division by $w$ is bounded
below by $B^{-C}$. On the anchor discs the logarithm of
the supremum of the restricted sum minus the target,
divided by $M$, is at most a power of $B$ by the bound
on $g$ in \eqref{eq:tinyvisit} and the absolute error on
the compact. Lemma~\ref{lem:analytic} therefore bounds
the length in a unit interval by $O(B^C d)$. Thus we can
keep $\gg Y d\e^{-J}B^{-C}$ separated centres.

We need $\lfloor c_*Y\e^{-H_1}/d^2\rfloor$ centres.
The comparison reduces to $d^3\e^{H_1-J}=B^{3C_6}$,
so a sufficiently large $C_6$ suffices. The number to
retain tends to infinity since $Y\e^{-H_1}=Y_*M^2/r^2$.
With normalization by $w$ the parameter $Q$ of
Lemma~\ref{lem:align} for the last primes is
$\sqrt{Y\e^{-H_1}}$. Use weights 1. On a fixed positive
fraction of the centres the amplitude is comparable to
$c_*^{-1/2}d$ and its derivative is bounded by a constant
times this quantity. The relative slow distance is comparable
to $d$ on a disc of radius $d B^{-C_7}$, using the derivative
bounds from the preceding construction, also valid after
the transfer. We may take $C_6>C_7+1$ since these derivative
bounds are independent of the accuracy $d$. Then
$Ld\ge\sqrt L B^{C_6}$ gives a growing number of periods
there and a logarithmic derivative $o(L)$ for the quotient.
Taking $c_*$ small, \eqref{eq:local} and translation now
give a normalized contribution
\[
                   \gg \e^{-H_1} B^{-C_7}/d.
\]
This proves the remaining lower bound in \eqref{eq:loglaw}.

\section{Transferring the tilted density on two scales}
\label{sec:tilt}

We now prove Theorem~\ref{thm:relative}. The slow part
alone will have the correct \emph{relative} density in
every interval. To prove this we count points in rectangles
of a size adapted to the rare value. There is a second,
smaller resolution needed to control the extra points
from the last primes.

\subsection{The length of a typical visit}
Recall $T=|\log |w||\to\infty$, $J=I_s(z_w)$ and
$D,R_w,u$ in \eqref{eq:targetscale}. Put
\begin{equation}\label{eq:typical}
 e_w=\sg(t_w),\qquad \Ve=T R_w,\qquad
 \ell=\frac{1}{u\Ve},\qquad d_c=\sqrt{\frac{\Ve}{uL}}.
\end{equation}
The derivative of the logarithm at a visit is typically
close to $-e_w\Ve$ by \eqref{eq:mder}. An error of order
$1/u$ in the logarithm changes the exponential weight by
a bounded factor, and the time taken to cover that distance
has order $\ell\asymp1/D$. The smaller distance $d_c$
is chosen so that
\begin{equation}\label{eq:relbalance}
       Ld_c^2\frac uT=R_w,\qquad
       u d_c\asymp\sqrt{D/L},\qquad
       Ld_c/\Ve\asymp\sqrt{L/D}.
\end{equation}
The first identity compares a small-disc probability times
$L$ with the density in \eqref{eq:density}. The last two
relations allow many periods of the rapidly varying term
even on this shorter visit.

In this and the next section we need only $D=o(L)$,
$Y\ge X^{d_1}$ and $0<2\delta<d_1$ for fixed $\delta,d_1$.
Write $D_+(z)=P_{X^\delta,f}(s+\ii t+z)$ and
$g_t(z)=\log D_+(z)$ on the good cells of
\eqref{eq:logsection}. Use
\[
                           j(z)=\cJ_{L^A,t}(z).
\]
The scale $J$ now takes the place of $H$ in
Section~\ref{sec:short}. Indeed
$J\asymp uT\asymp D/R_w$, $J\log J\asymp D$ and
$J\log L=o(L)$ by $D=o(L)$. The last relation follows
by separating $D\le\sqrt L$ and $D>\sqrt L$. The proofs
of that section use only these orders and a power of $X$
for the interval length, with the condition on $\delta$
for the section. In particular on our fixed rectangles,
except with probability $O(\e^{-KJ})$ for any prescribed
$K$, we have
\begin{equation}\label{eq:relgood}
 \begin{split}
       g_t&=j+O(L^{-10})\quad\text{also after one derivative},\\
       |g_t^{(i)}(z)|+|j^{(i)}(z)|&\ll_K T R_w^i
               \quad(0\le i\le3,\ \Re z\ge-1/(2R_w)).
 \end{split}
\end{equation}
Use $A$ sufficiently large. For the second line the proof
of \eqref{eq:Jmoment} splits at $D$, with moment order
a constant times $J$. We can require the first line with
arbitrarily small fixed negative powers of $L$ as errors.

\subsection{A local limit in height}
For $z_0=t_w+\ii\theta_0$, $|\theta_0|\le2\pi$, let
$\lambda$ be its maximizing parameter at $s$.
Thus $\lambda/(e_w u)\to1$. Put
$C_s^*=(2\pi)^{-1}\sqrt{s/(1-s)}$.
For each fixed bounded rectangle $\cR$ of positive area
we claim
\begin{equation}\label{eq:heightlimit}
  \Prt\{e_w u(j(0)-z_0)\in\cR\}
    \sim \frac{C_s^*}{u T}\e^{-I_s(z_0)}
                   \int_{\cR}\e^{-\Re v}\dd A(v),
\end{equation}
where $\dd A$ is plane area. We will also need, for any
fixed $C>0$ and $-C\ell\le x\le1/R_w$,
\begin{equation}\label{eq:heightupper}
  \Prt\{|j(x)-z_0|\le C/u\}
          \ll_C \frac{\e^{-I_s(z_0)-c x/\ell}}{u T}.
\end{equation}
For $1/R_w\le x\le b_0$ a bound
$O_C(\exp(-I_s(z_0)-c J))$ will suffice. As before the right
edge $b_0$ can be taken fixed even for the half-strip.

Take $Q=\lambda\cdot j(x)$ and $m=\lceil C_1 J\rceil$ for
a sufficiently large fixed $C_1$. Weight the height measure by
\[
                  E_{2m}(Q)\exp(-\Psi_{s+x}(\lambda)).
\]
We compare the resulting measure of $j(x)$ with that of its
torus counterpart weighted by $\exp(Q-\Psi_{s+x}(\lambda))$.
Uniformly for frequencies $|\xi|\le C_2 u$ in the plane
their characteristic functions differ by $O(\e^{-KJ})$.
Here $C_2$ is any fixed constant and $K>0$ can be prescribed
before the choice of $C_1$. To prove this first use a
Taylor polynomial for the oscillatory exponential through
degree $\lceil C_3J\rceil-1$. The error in $L^2$ in either
measure \emph{before weighting} is at most
$(C_4 C_2/\sqrt{C_3})^{\lceil C_3J\rceil}$
by \eqref{eq:Jmoment} at this scale. The weight has $L^2$
norm $\le\exp(O(J))$ by \eqref{eq:tailTaylor} and the
exponential moment bound on the torus, followed for the
polynomial by \eqref{eq:transfer} for its square. Use
Cauchy--Schwarz and choose $C_3$ sufficiently large after
$C_2$. The polynomial comparison is allowed since the
indices and absolute coefficient sum are $\exp(O(J\log L))$.
Use \eqref{eq:tailTaylor} on the torus to remove the
Taylor approximation to the weight. In particular $C_1$
can stay fixed as $C_2$ varies.

The torus measure has mass $1+O(L^{-10})$ by
\eqref{eq:truncatePsi}, increasing $A$. Its density is
$O(u/T)$ by the block of primes of size $D$ in
Section~\ref{sec:block}. At $x=0$, on $|j-z_0|\ll1/u$
its density is asymptotic to $C_s^*u/T$. To justify
the last assertion for the truncated logarithm, omission
of the higher powers past $L^A$ costs $O(L^{-20})$
in their absolute sum, also for their first derivatives,
by choosing $A$ large. On the primes retained the two
tilted laws thus have density ratio $1+O(L^{-10})$.
The omitted primes have mean of total size
$O(u\sum_{p>L^A}p^{-2s})$ and variance $O(\sum_{p>L^A}p^{-2s})$.
Equivalently one can repeat the proof of
\eqref{eq:covariance} and \eqref{eq:locdensity} directly
with the truncated local terms. The block, the third
moment bound after summing and the limiting covariance
are unchanged, and the centre moves by $O(L^{-10})$.

For the variable $v=e_w u(j(x)-z_0)$ multiply the weighted
measures by $uT$. The masses of unit squares are then
bounded uniformly in position. Use the sinc majorant of
Section~\ref{sec:fourier} without periodization and the
comparison at frequencies $O(u)$. At $x=0$ these measures
converge on Schwartz tests with compactly supported Fourier
transform to $C_s^*$ times area, by the comparison, the
torus density limit and its upper bound. This is also vague
convergence. One may approximate a smooth compact test in
Schwartz norms by cutting off its Fourier transform smoothly
and use the uniform bounds on unit squares to control the
error. On compact sets of $v$ the polynomial weight before
normalization is
\[
                    (1+o(1))\exp(\lambda\cdot z_0+\Re v)
\]
by \eqref{eq:positive} and the choice of $C_1$. Removing
the weight proves \eqref{eq:heightlimit}.

For \eqref{eq:heightupper} use the bound on the masses of
unit squares. We have
\begin{equation}\label{eq:awaycost}
 \Psi_s(\lambda)-\Psi_{s+x}(\lambda)
                       \ge c x/\ell-O_C(1)
                     \qquad (-C\ell\le x\le1/R_w).
\end{equation}
Indeed the projection in direction $\lambda$ of the mean
of every local logarithm is nonnegative by convexity. On
$D<p\le2D$ the projection on the unit direction is
$\gg p^{-s-x}$ by comparison with the linear tilt at a
parameter bounded above and below by positive constants.
Using $g_p'=-(\log p)g_p+O(p^{-2s-2x}\log p)$ gives
$-\partial_\sigma\Psi_\sigma(\lambda)\gg u T R_w$ at
$\sigma=s+x$. The upper bound of the same order follows
from \eqref{eq:localtilt}. This proves \eqref{eq:awaycost}.
For $x\ge1/R_w$ use monotonicity and the positive polynomial
test without Fourier localization.

\subsection{Resolution below the scale of the tilt}
We record a refinement at $x=0$. For each fixed $C>0$,
\begin{equation}\label{eq:micro}
           \Prt\{|D_+(0)/w-1|\le C d_c\}
                \le C_5 C^2 d_c^2 (u/T)\e^{-J}
\end{equation}
for all sufficiently large $X$, with $C_5$ independent of
$C$. Here and for this estimate alone in this section we
assume also $\log L=O(u)$, so that $L^{-1}=\exp(-o(J))$.

Indeed we can make the characteristic function comparison
above up to each fixed multiple of
\[
                    d_c^{-1}\asymp\sqrt L D^{s-1/2}=o(L^s).
\]
Keep the weight degree $2m$ unchanged. Use oscillatory
Taylor degree $m_1-1$ with $m_1=\lfloor c_6 L/\log L\rfloor$.
In \eqref{eq:Jmoment} split at $L$ in place of $D$.
The $L^{2m_1}$ norm of $j(0)$ in either unweighted average
is $O(L^{1-s}/\log L)$. The oscillatory remainder in $L^2$
is thus $\le\exp(-c_7 L/\log L)$ for large $L$, sufficient
since $J=o(L/\log L)$. In \eqref{eq:transfer} the indices
and absolute coefficient sum are at most
$\exp(O_A(c_6 L)+o(L))$, so take $c_6$ small.
A translated sinc majorant now bounds the weighted mass
of any square of side $O(C d_c)$ in the original logarithm
plane by $O(C^2 d_c^2 u/T)$, with the constant uniform
for fixed $C$ as stated.

By \eqref{eq:relgood} we must sum over such squares at the
various lifts of $w$. For the nearest two use their own
parameters. At other lifts $t_w+\ii v$, $|v|\ge2\pi$,
use the parameters of $t_w\pm 2\pi\ii$ with matching sign.
Their imaginary parts have modulus $\gg u/T$ by
\eqref{eq:transverse}. On removing the weight we gain
a factor at most $\exp(-J-c(u/T)|v|)$ there, by the
cost at $2\pi$ and linear growth of the scalar product.
The Taylor lower bound applies on the good cells since
$|j|\ll T$, adjusting $C_1$ after fixing the error in
\eqref{eq:relgood}. The sum is geometric. The excluded
probability $O(\e^{-KJ})$ is negligible for $K$ large.
This proves \eqref{eq:micro}, with no loss from counting
the branches.

\section{Relative counts for the slow section}\label{sec:slow}

\begin{prop}\label{prop:slow}
Suppose $T\to\infty$, $D=o(L)$, $Y\ge X^{d_1}$ and
$0<2\delta<d_1$ for fixed $\delta,d_1$. For every fixed
real $\rho$ the number of points of value $w$ of
$P_{X^\delta,f}$ on
\[
          s+\rho\ell\le\Re z\le s+b,\qquad U<\Im z\le U+Y
\]
is asymptotic to $\e^{-\rho}Y\cD_b(w)$, uniformly in $U,f$.
\end{prop}

\begin{proof}
First take displacements in $[\rho_1,\rho_2]\ell$ with
$\rho_1<\rho_2$ fixed, and a cell of height $\ell$.
On the good cells of \eqref{eq:relgood} a point in this
rectangle requires $j(0)$ to be within $O(1/u)$ of some
logarithm of $w$. The two closest lifts are enough.
For all others the cost bound at absolute angle $2\pi$
with the appropriate sign gives probability
$O(\exp(-J-c u/T))$. Indeed the scalar product threshold
for that lift suffices for all the farther ones of that
sign. The gain $\exp(-c u/T)$ beats every negative power
of $D$.

We need to locate the point to first order. At
$-C\ell\le x\le1/R_w$, on the event
$|j(x)-z_0|\le C'/u$ for one of the two closest lifts,
we can require
\begin{equation}\label{eq:slope}
       |j'(x)-\EE_{\lambda,s+x}j'(x)|\le T^{1/2}
\end{equation}
at an additional probability cost $O_N(\e^{-J}D^{-N})$
for each fixed $N$. Here the expectation uses the torus
law tilted by $\lambda\cdot j(x)$ as in Section~\ref{sec:tilt},
with $\lambda$ chosen at $s$. Use \eqref{eq:test} weighted
by a sufficiently high fixed even power of the difference
divided by $T^{1/2}$. The weighted torus estimate follows
since the centred sum has bounded moments of every fixed
order under the tilt, by independence and the summable
squares of the local bounds $O(p^{-s-x}\log p)$. One can
use the exponential bound for centred real variables in
Section~\ref{sec:conditioning}. The polynomial weight before
tilting also has $L^2$ norm at most a power of $D$, by
the same centred estimates and the bound on the tilted
mean. Its indices and absolute coefficient sum are at most
fixed powers of $L$, allowed by \eqref{eq:transfer}.
Use \eqref{eq:awaycost} to remove the exponential weight.
This proves the assertion since $T$ grows faster than
a fixed positive power of $D$.

The mean derivative in \eqref{eq:slope} has modulus
$\gg\Ve$ by the proof of \eqref{eq:awaycost}, and equals
$-R_w z_0+O(T)$ at $x=0$ by \eqref{eq:mder}. Here
$R_q-R_w=o(1)$, and the cutoff at $L^A$ changes the
mean by $o(1)$ by the same tail estimates as for the
logarithm, allowing a factor $\log p$.
On the good event for the first rectangle write
$v=e_w u(j(0)-z_0)$. Then on any fixed compact set of $z$,
\begin{equation}\label{eq:localrect}
   e_w u\left(\frac{D_+(\ell z)}w-1\right)=v-z+o(1),
   \qquad
   \frac{\dd}{\dd z}\,e_w u\left(\frac{D_+(\ell z)}w-1\right)
                              =-1+o(1).
\end{equation}
Indeed the formula holds first for
$e_w u(g_t(\ell z)-z_0)$ by \eqref{eq:relgood},
\eqref{eq:slope} and $u T R_w^2\ell^2=o(1)$.
Exponentiate, using boundedness of $v$.

A point in $[\rho_1,\rho_2]+\ii[0,1]$ on this scale
requires $v$ within $o(1)$ of the rectangle. Conversely,
if $v$ is inside at a fixed positive distance from the
boundary there is a root by Rouch\'e's theorem. There is
at most one by integration of the derivative along segments.
The events at the two different lifts are disjoint for large
$X$. For estimating exceptional counts we can use $O(J)$
on unit cells by requiring $\sup|D_+|\le\e^{C J}$ on the
anchor discs, losing probability $O(\e^{-2C J})$ by the
second moment. On this last exception and other exceptions
of probability $O(\e^{-KJ})$ use Cauchy--Schwarz, since the
unit count for the short section has bounded second moment.
This follows from Jensen for $(D_+-w)/M$ and the same
second moment for the compact supremum of $D_+$.
Thus errors of probability $O_N(\e^{-J}D^{-N})$ times
$O(J)$ are also negligible.

Apply \eqref{eq:heightlimit} with rectangles enlarged and
shrunk by a fixed margin, then let the margin decrease.
The expected count divided by $\ell$ is asymptotic to
\[
 (\e^{-\rho_1}-\e^{-\rho_2})C_s^* R_w
                           \sum_{z_0}\e^{-I_s(z_0)}
       \sim(\e^{-\rho_1}-\e^{-\rho_2})\cD_b(w)
\]
by Section~\ref{sec:ordinary}.

For the tail in the real direction use squares of side
$\ell$ with left edges $x\ge K_1\ell$ for a large fixed
$K_1$. Up to $1/R_w$, a point in the square implies
proximity at the left edge by \eqref{eq:relgood}. The
mean derivative has modulus $\gg\Ve$ there and the
variation of the derivative on a square is $o(\Ve)$.
Thus on the same good events there is at most one root,
since the logarithm is injective on the square with
variation $O(1/u)$. Apply \eqref{eq:heightupper}. After
division by $\ell$ the sum is
$O(\e^{-c K_1}\cD_b(w))$ by a geometric series.
For $x>1/R_w$ there are only $O(D)$ more squares up to
a fixed right edge and the gain $\e^{-cJ}$ suffices even
with $O(J)$ points per cell. All other exceptions are
negligible after the same summation. There are no more
distant points by absolute convergence since $T\to\infty$.

Finally integrate the cell counts in $t$ and divide by
$\ell$. The endpoint error in the full count is $O(L)$
by the unit estimate and is negligible since $J=o(L)$.
Taking $\rho_1=\rho$ and letting $\rho_2$ grow proves the
proposition.
\end{proof}

\section{The horizontal displacement of the neighbours}
\label{sec:neighbours}

Before changing functions, we prove the conclusions of
Theorem~\ref{thm:curve} for the short section of
Proposition~\ref{prop:slow}, with the derivative of that
section in place of $\zeta'$. We continue to require only
$D=o(L)$ on the size of the extreme target. The first
derivative estimate used for \eqref{eq:localrect} would
give the vertical spacing. Its error could, however, be
much larger than the effect of $\phi$ on the real parts.

\subsection{The imaginary part of the mean slope}
Take $z_0=t_w+\ii\phi$ with $|\phi|\le2\pi$ and let
$\lambda=\lambda(\phi)$ be its maximizing parameter at $s$.
We claim
\begin{equation}\label{eq:imslope}
     \Im\EE_\lambda g'(s)=-R_w\phi+O(1),\qquad
        \EE_\lambda g''(s)=e_w T R_w^2(1+o(1)).
\end{equation}
For the second estimate use
$g_p''=(\log p)^2g_p+O(p^{-2s}\log^2 p)$ and replace
$(\log p)^2$ by $R_w^2$ in the mean. This costs $O(T R_w)$
by the dyadic summation in \eqref{eq:mder} with one or two
powers of $|\log(p/D)|$, since $D_q/D\to1$.

For the first estimate put $Z_1=g'(s)+R_w g(s)$. The
Lipschitz constant in the angle of its term at $p$ is
\[
        \ll p^{-s}|\log(p/D)|+p^{-2s}\log p.
\]
The variance is bounded by a constant times the sum of
squares of these bounds divided termwise by $1+u p^{-s}$,
by \eqref{eq:angtail}. Thus
\[
            \EE_\lambda|Z_1-\EE_\lambda Z_1|^2\ll T/u.
\]
Indeed the first squares sum to $O(T/u)$ as for
\eqref{eq:covariance}, with a factor $O((1+|l|)^2)$
on $p\asymp 2^l D$ absorbed by the two geometric tails.
The second squares sum to $O(1/u)$. Differentiating
$\nabla\Psi_s(\lambda)=z_0$ gives
$|\lambda'(\phi)|\ll u/T$ by \eqref{eq:covariance}. Hence
\[
 \left|\frac{\dd}{\dd\phi}\EE_{\lambda(\phi)}Z_1\right|
   =\left|\operatorname{Cov}_{\lambda(\phi)}
                (Z_1,\lambda'(\phi)\cdot g(s))\right|\ll1
\]
by Cauchy--Schwarz. Differentiation is justified by the same
summable covariance bounds, locally uniformly in the parameters.
Use symmetry at $\phi=0$ and $\EE_\lambda g(s)=z_0$.
This proves \eqref{eq:imslope}.

\subsection{Reading the branch at the point}
For fixed $m\ge1$ and $i=1,2$, we have
\begin{equation}\label{eq:slopevariance}
 \norm{g^{(i)}(s)-\EE_\lambda g^{(i)}(s)}_{2m,\lambda}
                       \ll_m R_w^i\sqrt{T/u}.
\end{equation}
In fact \eqref{eq:angtail} bounds each centred local norm
by $C_m p^{-s}(\log p)^i/\sqrt{1+u p^{-s}}$. In the moment
expansion only products in which each prime occurs at
least twice contribute. For exponents $j\ge2$, the sum of
the $j$th powers of the bounds is at most the sum of squares
to the power $j/2$. The sum of squares is
$O_m(R_w^{2i}T/u)$ by the preceding calculation.
This proves \eqref{eq:slopevariance}.

The right side decays by a power of $D$ since $s>1/2$.
Thus in the proof of Proposition~\ref{prop:slow} at $x=0$
one can require, on $|j(0)-z_0|\le C/u$,
\begin{equation}\label{eq:slopetwo}
       |g_t^{(i)}(0)-\EE_\lambda g^{(i)}(s)|\le1
                         \qquad(i=1,2)
\end{equation}
outside sets of probability $O_N(\e^{-J}D^{-N})$ for each
fixed $N$. For clarity, first require the bounds with
$j^{(i)}(0)$ and tolerance $1/2$. In the weighted test
for \eqref{eq:slope} take $m$ sufficiently large in
\eqref{eq:slopevariance}. On the retained primes the tilt
of the truncated logarithm changes the density by a factor
$1+o(1)$ as in Section~\ref{sec:tilt}. The two derivatives
of the omitted powers of these primes are $o(1)$ in absolute
sum. The means of the tails on omitted primes are
$O(u\sum_{p>L^A}p^{-2s}\log^2 p)=o(1)$. Thus the inequalities
with tolerance $1/2$ follow from the centred moment estimate
on retained primes with a fixed smaller tolerance. The
unweighted norms for this fixed degree are polynomially
bounded as for \eqref{eq:slope}. Finally use
\eqref{eq:shorttime} with two derivatives.

Restrict the rescaled horizontal displacement to
$[\rho,\rho_2]$ with $\rho_2$ large and fixed. In the
cells giving the main term in Proposition~\ref{prop:slow},
the point $a$ has displacement $z_a=a-s-\ii t=O(\ell)$.
Moving the first derivative to $z_a$ costs
$O(T R_w^2\ell)=O(R_w/u)$, and the second derivative
changes by $O(T R_w^3\ell)$. In particular if
\[
             A=-g_t'(z_a)/R_w,\qquad B=g_t''(z_a)/R_w^2 ,
\]
then \eqref{eq:mder}, \eqref{eq:imslope} and
\eqref{eq:slopetwo} give
\begin{equation}\label{eq:AB}
       \Re A=e_w T(1+o(1)),\qquad \Im A=\phi+o(1),
                           \qquad B=e_w T(1+o(1)).
\end{equation}
This identifies the branch from the derivative at the
point. It is the one used in \eqref{eq:heightlimit} since
$g_t$ varies by $O(1/u)$ on the original cell. The fractions
in Theorem~\ref{thm:curve} follow from the two separate
terms in the count and \eqref{eq:density}. The cost of
exceptions is negligible by the argument after
\eqref{eq:localrect}. These statements about points are
intrinsic, so one integrates the cell counts just as there
and lets $\rho_2$ tend to infinity.

\subsection{Inverting the logarithm}
With $h=R_w(z-a)$ and $T|h|$ bounded, the change in the
logarithm is
\begin{equation}\label{eq:inversion}
             -Ah+\half B h^2+O(T|h|^3)
\end{equation}
by \eqref{eq:relgood}. On the scale $T h$ the normalized
section divided by $w$ therefore converges to
$\exp(-e_w T h)$ in the sense of a uniform difference
on compact sets. Rouch\'e's theorem on the circle
$|T h|=(2m+1)\pi$ and small circles about the limiting
solutions gives just the asserted simple points. At the
$k$th one the change of logarithm is $2\pi\ii k$.
Put $v_k=T R_w(a_k-a)$ and $c_k=2\pi k$.
We have $v_k=-\ii e_w c_k+o(1)$. Taking real parts in
\eqref{eq:inversion} and multiplying by $T$ gives
\[
 \frac{\Re A}T\,T\Re v_k
   =\Im A\,\Im v_k+\half\Re\left(\frac BT v_k^2\right)
                                     +O_m(T^{-1}).
\]
The first term on the right is $-e_w c_k\phi+o(1)$
and the second is $-e_w c_k^2/2+o(1)$ by \eqref{eq:AB}.
Since $\Re A/T=e_w+o(1)$ this proves \eqref{eq:curve}.
For each fixed tolerance the exceptional proportion tends
to zero, so the tolerances may tend to zero by a diagonal
choice.

\section{From a short section to the full zeta function}
\label{sec:full}

We prove Theorems~\ref{thm:full} and~\ref{thm:curve}.
The position $U$ now matters. The following criterion
separates the approximation needed at this height from
the precision needed to see an extreme target.

\subsection{A mean square criterion}
Set $X=Y$, $\alpha=1$, $f=1$ and $N=Y^\delta$ with
$0<\delta<1/2$ fixed. All our rectangles in the displacement
from $s+\ii t$ can be taken in $\Re z>-\gamma$ for any
fixed $0<\gamma<s-1/2$. We include the discs for the
anchor, choosing their centres far enough to the right
as in Section~\ref{sec:joint}. Absolute convergence excludes
points with real part sufficiently large for all extreme
targets. Take a fixed compact rectangle $K$ containing
all these sets with a margin and still in $\Re z>-\gamma$.
Write $\EE_+$ for normalized integration in $t$ on
$[U-10,U+Y+10]$.

It suffices to have for some fixed $c>0$ either
\begin{align}
 \EE_+\sup_{z\in K}
     |\zeta(s+\ii t+z)-P_N(s+\ii t+z)|^2&\ll Y^{-c},
                                                   \label{eq:zapprox}\\
 \EE_+\sup_{z\in K}
     |\log\zeta(s+\ii t+z)-\cJ_{N,t}(z)|^2&\ll Y^{-c},
                                                   \label{eq:zetalogapprox}
\end{align}
with holomorphic logarithms in the second case. Indeed
in \eqref{eq:zapprox} the quotient of the functions is
$1+O(Y^{-c'})$ on $K$ outside a set of probability
$O(Y^{-c'})$ for some $c'>0$. To divide by the section
use \eqref{eq:inverse} and the bounded second moment of
the supremum of the inverse section, keeping this supremum
$\le Y^{c/8}$ and the error in function values $\le Y^{-c/4}$.
The inverse estimate here follows directly from $N^2<Y$.
Use \eqref{eq:logsection} and the logarithm of the quotient.
In \eqref{eq:zetalogapprox} one can apply Markov's inequality
directly. Thus in either case \eqref{eq:relgood} holds
for a logarithm of the full function on the required
rectangles, since $J=o(\log Y)$. The same replacement works
in \eqref{eq:slopetwo} by Cauchy's estimates with margins.

The count in a unit cell for the full function has bounded
second moment in $\EE_+$. Apply Jensen to the function
after subtraction of $w$ and division by $M$. The anchor
holds by absolute convergence. In \eqref{eq:zapprox} the
compact supremum of the full function has bounded second
moment. In \eqref{eq:zetalogapprox} this holds for the supremum
of the logarithm instead, which still suffices for Jensen.
For both assertions use \eqref{eq:mean} and \eqref{eq:sub}
for the polynomials on slightly larger rectangles.

For the precise treatment of rare exceptions we again
limit the count per unit cell to $O_{K_1}(J)$ outside
a set of probability $O(\e^{-K_1J})$ for arbitrary $K_1$.
In both cases we have just proved the approximation to
the logarithm by $\cJ_{N,t}$ off a power saving exception.
For the supremum of $\cJ_{N,t}$ on the anchor discs,
\eqref{eq:shorttime} and its block proof reduce the cutoff
to $L^A$, except with probability $O(\e^{-K_1J})$. With
$\sigma_1>1/2$ a lower bound on the enlarged discs, the
$2\lceil J\rceil$ norm of the supremum of the last polynomial
is $O(\sqrt J)$. Use the multinomial bound for primes,
absolute summation for higher powers and \eqref{eq:sub},
since $(L^A)^{\lceil J\rceil}\ll Y$. Markov's inequality
gives the asserted exceptional probability for a bound
$O_{K_1}(J)$ on the count.

We can now repeat the proofs of Proposition~\ref{prop:slow}
and Section~\ref{sec:neighbours}. All the tilted height
tests are still on the same polynomials $j$ with $X=Y$.
The extra errors $O(Y^{-c'})$ in probability cost
$o(\e^{-K_1J})$ even after taking square roots. At the two
endpoints, integrating the unit count over a neighbourhood
of length two around each endpoint bounds the number of
points within one half unit of either end by $O(\sqrt Y)$
by Cauchy--Schwarz. This is $o(Y\cD_b(w))$. We do not
need a pointwise bound involving $\log U$, which could
exceed $Y$ in part (iii). This proves the criterion.

\subsection{A smoothed cutoff longer than the interval}
Suppose first that $U^{\epsilon_0}\le Y\le U$ for some
fixed $\epsilon_0>0$ and that, for a fixed
$\sigma_0\in[1/2,s)$,
\begin{equation}\label{eq:window}
    \int_{U-Y/2}^{U+3Y/2} |\zeta(\sigma_0+\ii t)|^2\dd t
         \ll Y^{1+\eta_0},\qquad
         0\le\eta_0<\frac{s-\sigma_0}{1-s}.
\end{equation}
Choose $\beta>0$ and then $\gamma>0$ sufficiently small
in the sense that
\begin{equation}\label{eq:betawindow}
 \eta_0<2\beta(s-\gamma-\sigma_0),\qquad
                  2\beta(1-s+\gamma)<1 .
\end{equation}
The strict inequality in \eqref{eq:window} is exactly what
allows this choice. We may have $\beta>1$.

Let $\psi$ be smooth on $[0,\infty)$, equal to one up to 1
and zero from 2 onwards. Put $Q=Y^\beta$ and
$Z=\sigma+\ii(t+v)$ with $\sigma>s-\gamma$ in a bounded
interval and $v$ bounded. For the smooth sum use
\[
 \sum_{n\ge1}\psi(n/Q)n^{-Z}
    =\frac1{2\pi\ii}\int_{\Re h=2}
                     \wt\psi(h)Q^h\zeta(Z+h)\dd h ,
\]
where $\wt\psi$ is the Mellin transform. Integration by
parts gives rapid decay in fixed vertical strips at large
heights and a single pole at 0 of residue 1. Shift to
$\Re h=\sigma_0-\sigma$ up to $|\Im h|=U/4$. The pole at
$Z+h=1$ is outside, and the term crossed is $\zeta(Z)$.
The initial tails and horizontal integrals are $O_A(U^{-A})$
for arbitrary fixed $A$ by polynomial growth on fixed strips.

The new vertical integral has $L^2(\EE_+)$ norm
\[
            \ll Q^{\sigma_0-\sigma}Y^{\eta_0/2}+O_A(U^{-A}).
\]
Indeed apply the integral triangle inequality up to
$|\Im h|\le Y/3$ using \eqref{eq:window} and the integrability
of $\wt\psi$ on the new lines. Beyond this use polynomial
growth and $Y\ge U^{\epsilon_0}$. Thus the first inequality
in \eqref{eq:betawindow} saves a power of $Y$.

For the second step take $0<\delta<\min(\beta,1/2)$.
On each block $n\asymp M_1$ from $N$ to $2Q$ the squared
norm of the difference of the two polynomials is at most
\[
                   C(M_1^{1-2s+2\gamma}
                           +M_1^{2-2s+2\gamma}/Y)
\]
by \eqref{eq:mean}. The first term decreases from a
negative power of $Y$ and the second increases to a negative
power by the other inequality in \eqref{eq:betawindow}.
Sum the norms and use \eqref{eq:sub} for the whole
approximation with a fixed margin. This proves \eqref{eq:zapprox}.

\section{Which intervals give the comparison?}
\label{sec:window}

\subsection{All intervals of a given length}
For $\nu=1273/4053$ and arbitrarily small fixed $\epsilon_1>0$,
Bourgain and Watt \cite[Theorem~3]{BouWatt} give
\begin{equation}\label{eq:crit}
 \int_{u_0-H_0}^{u_0+H_0}
          |\zeta(1/2+\ii t)|^2\dd t\ll_{\epsilon_1} H_0\log u_0,
              \qquad H_0=u_0^{\nu+\epsilon_1}.
\end{equation}
All centres needed in \eqref{eq:window} are comparable to
$U$. Covering by these intervals gives an upper bound
$O((Y+U^{\nu+\epsilon_1})\log U)$ for that integral at
$\sigma_0=1/2$. For $Y\ge U^{2\nu(1-s)+\epsilon}$ we can
take $\epsilon_1$ small enough that
\[
         \frac{\nu+\epsilon_1}{2\nu(1-s)+\epsilon}
                        <\frac1{2(1-s)}
                        =1+\frac{s-1/2}{1-s}.
\]
This leaves room for the logarithm and proves (i).
The Lindel\"of bound $|\zeta(1/2+\ii t)|\ll_\eta t^\eta$
for $t\ge2$ and each $\eta>0$ gives \eqref{eq:window} on
the intervals in (ii) by taking $\eta$ sufficiently small.

\subsection{A direct version}
We include an alternative with $H_0=u_0^{1/3}$ and upper
bound $O(H_0\log^2 u_0)$, which gives the version of (i)
with $\nu=1/3$. Write $B_0=\sqrt{u_0}$,
$z=1/2+\ii t$, $|t-u_0|\le H_0$, and
\[
 W(x)=\frac1{2\pi\ii}\int_{\Re v=1}
                   \e^{v^2}x^{-v}\frac{\dd v}{v}.
\]
The functional equation $\zeta(z)=\chi(z)\zeta(1-z)$ gives
\begin{equation}\label{eq:pair}
 \zeta(z)=\sum_{n\ge1} n^{-z} W(n/B_0)
       +\chi(z)\sum_{n\ge1} n^{z-1} W(2\pi n/B_0)+O(1).
\end{equation}
Indeed shift the integral for the first sum to $\Re v=-1$.
The residues are $\zeta(z)$ and an exponentially small term
from $z+v=1$. Substitute $v\mapsto-v$ on the new line, then
use the functional equation. On $\Re v=1$, $|\Im v|\le\log u_0$,
Stirling's formula gives
\[
 \chi(z-v)=\chi(z)(u_0/(2\pi))^v
 \left(1+O\left(\frac{(1+|v|)^2(1+H_0)}{u_0}\right)\right).
\]
Use $|\chi(z)|=1$, the boundedness of $\zeta(1-z+v)$
and the Gaussian decay to get an integrated error
$O((1+H_0)/B_0)$, with negligible tails. This proves
\eqref{eq:pair}. Shifting the contour for $W$ gives
$|W(x)|+|xW'(x)|\ll_A (1+x)^{-A}$ for any fixed $A>0$.

For a block $n\asymp M_1$ of either sum in \eqref{eq:pair},
majorize the height integral by a translate and dilate of
a nonnegative Schwartz function with Fourier transform
supported on a bounded interval. One can square the
modulus of a Schwartz function with compact Fourier support
and nonzero value at zero, then rescale. In the expanded
integral, only differences $|h|\ll M_1/H_0$ remain.
The diagonal is $O(H_0)$, suppressing a common factor
$(1+M_1/B_0)^{-A}$. For each positive $h$ the oscillation in
$n$ has phase, up to sign,
$u_0\log(1+h/n)$ with second derivative comparable to
$\lambda_0=u_0 h/M_1^3$. Apart from a factor $H_0/M_1$,
the smooth amplitude is bounded with bounded total variation,
including the Fourier factor at $H_0\log(1+h/n)$. These
bounds follow by differentiation and keep the common decay
factor.

On any subinterval the sum of the pure phases is
$O(M_1\sqrt{\lambda_0}+\lambda_0^{-1/2})$. For
$\lambda_0\ge1$ use the trivial bound. Otherwise exclude
where the first derivative is within $\sqrt{\lambda_0}$
of $2\pi\mathbb Z$. By monotonicity and the two derivative
bounds there are $O(1+M_1\lambda_0)$ pieces each of length
$O(\lambda_0^{-1/2})$. On each remaining piece use summation
by parts with the reciprocal of one minus the exponential
of the first difference. The first differences are monotone
between successive multiples with the same margin after
discarding the endpoints. The reciprocal has supremum
and total variation $O(\lambda_0^{-1/2})$ there, giving
the stated estimate.

Partial summation and summation over $h$ now bound the
block integral by
\[
 \ll_A(1+M_1/B_0)^{-A}
       \left(H_0+\sqrt{u_0/H_0}+M_1\sqrt{H_0/u_0}\right).
\]
Its square root summed over dyadic blocks is
$O(\sqrt{H_0}\log u_0)$, as required.

\subsection{Logarithms under a zero-free condition}
Assume the Riemann hypothesis. Choose $\sigma_0>1/2$
sufficiently close to $1/2$ that $2/A<(s-\sigma_0)/(1-s)$
in part (iii). In every fixed strip to the right of and
including $\sigma_0$ and at heights comparable to $U$ we have
\[
                    |\log\zeta(z)|\ll_{\sigma_0}\log U
\]
for the determination from the right. Indeed apply
Borel--Carath\'eodory on fixed discs centred well to the
right of 1, reaching a little to the left of $\sigma_0$
but staying in $\Re z>1/2$. The centre value is bounded
and the real part has this upper bound by polynomial
growth.

Use the contour of Section~\ref{sec:full} for
$\log\zeta$ in place of $\zeta$, so the coefficients are
$1/l$ at $p^l$ and zero otherwise. The entire truncated
contour and its interior lie in the region of this
logarithm. The displaced integral is bounded pointwise
by $O(Q^{\sigma_0-\sigma}\log U)$ without cutting at
$Y/3$. Since $\log U\le Y^{1/A}$, take $\eta_0=2/A$
in \eqref{eq:betawindow}. Trimming the polynomial uses
the same squared coefficient bounds. This proves
\eqref{eq:zetalogapprox} and hence (iii).

\subsection{All but few origins}
For part (iv) fix an enlarged rectangle as above using,
for example, $\sigma_0=1/2$, $\eta_0$ small enough in
\eqref{eq:window} and $\beta=1/2$. The proof on intervals
of length comparable to $V$ and \eqref{eq:crit}, or the
direct version, gives
\begin{equation}\label{eq:longto}
 \frac1V\int_{V-20}^{3V+20}\sup_{z\in K}
 |\zeta(s+\ii t+z)-P_{W^\delta}(s+\ii t+z)|^2\dd t
                                              \ll W^{-c}
\end{equation}
for $Y_{\min}\le W\le V$, with a fixed sufficiently small
$\delta>0$. Indeed first use the cutoff $V^\delta$ on
a bounded number of long intervals. Then subtract the
terms above $W^\delta$ by \eqref{eq:mean} and
\eqref{eq:sub}. The exponent $c$ can be fixed in terms
of $s$ throughout, as the compact sets may have a common
lower bound on real parts depending only on $s$.

Use $W=2^j Y_{\min}\le V$ for $j\ge0$. Average the
integrand of \eqref{eq:longto} over
$[U-10,U+\min(2W,V)+10]$ and then over $V\le U\le2V$.
By integration in the reverse order this is $O(W^{-c})$.
Except for origins of measure $O(VW^{-c/2})$, the first
average is $O(W^{-c/2})$. This controls every
$W\le Y\le\min(2W,V)$ by positivity. Replacing $W^\delta$
by $Y^\delta$ costs another negative power of $W$ by
\eqref{eq:mean} on the interval of length $Y+20$ itself.
Summing the exceptional measures over $j$ proves
\eqref{eq:zapprox} off a single exceptional set as in (iv).
This finishes both theorems.

\section{Returns to a rare value in the same cell}
\label{sec:returns}

The second issue in the relative count is how to charge
the visits to the rapidly varying term. At a rare value
the logarithm typically has high speed. It can travel
through several full turns while the modulus is still
close to the required level. We will use curvature to
count the returns.

\subsection{The price and the permitted exceptional set}
Suppose now that \eqref{eq:relrange} holds and
$Y/\Xrel\to a_1\in(0,\infty)$, with $a_1$ fixed. Define
\begin{equation}\label{eq:exactprice}
     E=\frac{X^{2-2s}G_0^2}{r^2 L^2 Y},\qquad
     d=\left(\frac{E\e^J}{u R_w}\right)^{1/3},\qquad r=|w|.
\end{equation}
Then
\begin{equation}\label{eq:balrel}
   d\sim a_1^{-1/3}d_c,\qquad
   \frac{LE}{\Ve d}=L d^2\frac uT\e^{-J}
                    \sim a_1^{-2/3}R_w\e^{-J}.
\end{equation}
We have $H=J+O(u)$, $B\asymp D=o(L)$, $R=R_w+O(1)$,
and $Y=X^{2-2s+o(1)}$. In fact $T=o(u)$ and
$\log L=O(u)=o(J)$. All constant-factor estimates for
the count below can be taken independently of fixed $a_1$,
with the required lower bound on $X$ allowed to depend
on it.

Use $Q$ and \eqref{eq:relativepart} from
Section~\ref{sec:loglaw}, with a fixed margin in the
supremum for derivatives. In particular $|A_t'|\ll Q$
on the smaller rectangle. Keep the notation $g_t$ of
\eqref{eq:relgood}. We can discard any set of cells
of probability $O(\exp(-J-Ku))$ for $K$ sufficiently
large in terms of the bound for $(\log L)/u$. Even $O(L)$
points per cell then contribute $o(\cD_b(w))$ per unit
height. This includes the errors in \eqref{eq:relativepart}
and \eqref{eq:relgood} for large enough choices of constants.
We can also discard $Q>q_0$ for any fixed small $q_0>0$.
Indeed by \eqref{eq:Qprice} the probability is
$O_{q_0}(E(R^\alpha/G_0)^2)$, and
\begin{equation}\label{eq:bigQsmall}
   \frac{L E R^{2\alpha}}{R_w\e^{-J}}
      \ll_{a_1} R^{2\alpha}\frac{(T R_w)^{3/2}}{\sqrt{uL}}
      \ll_{a_1} R^{2\alpha} D^{1-2s}=o(1).
\end{equation}
The sharper coefficient $G_0$ in \eqref{eq:exactprice}
will matter for smaller levels of $Q$.

\subsection{Local shape at large modulus of the logarithm}
The following estimates use only the real part of the
logarithm, allowing the full error of a constant times
$u$ in the exponent when comparing real and complex tilts.
In particular,
\begin{equation}\label{eq:realprice}
                   u T-\Phi(u)=J+O(u)
\end{equation}
by the real maximizing parameter, the higher powers, and
\eqref{eq:angular}.

\begin{lem}\label{lem:return}
For every fixed $K,C_0>0$, except with probability
$O(\exp(-J-Ku))$, the following hold on $|\Im z|\le2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All ordinates $v$ with
$e_w\Re g_t(\ii v)\ge T-C_0$ are contained in an interval
of length $c_1/R_w$, where $c_1>0$ can be taken arbitrarily
small and fixed. At such points
\begin{equation}\label{eq:curvature}
         |g_t'+e_w\Ve|\le\Ve/4,\qquad
                  e_w\Re g_t''\ge T R_w^2/2.
\end{equation}
\item On $0\le x\le 1/R_w$, if $e_w\Re g_t(z)\ge T-C_0$
then $|g_t'(z)|\gg \Ve$. For $1/R_w\le x\le b_0$
there are no such points.
\end{enumerate}
These statements hold also for $g(s+z)$ under the product
law. In both settings the upper derivative bounds in
\eqref{eq:relgood} hold on the good cells.
\end{lem}

\begin{proof}
Use the logarithmic cutoff $D^A$ with \eqref{eq:shorttime}
at scale $J$, and a grid of mesh a sufficiently small
negative power of $D$ as in Section~\ref{sec:duration}.
Take a grid on the line for (i), and on the two rectangles
separately for (ii). The truncation and movement to the
grid can have arbitrarily small inverse polynomial errors
in the logarithm and its first two derivatives. Denote
the truncated logarithm here by $j$. For two points on
the line with ordinate difference at least $c_1/(2R_w)$
and at most 5, use the exponent
\[
                  \frac{e_w u}2\Re(j(z_1)+j(z_2)).
\]
The proof of \eqref{eq:twopoint} with primes in $(D,2D]$
saves $c_2 J/R_w^2$ in the logarithm of the moment over
$\Phi(u)+O(u)$. This saving divided by $u$ tends to infinity.
Equations \eqref{eq:positive}--\eqref{eq:test} and
\eqref{eq:realprice} prove the interval assertion. For
$x\ge1/R_w$ a single real tilt of parameter $e_wu$ saves
$c_3 J$ by \eqref{eq:awaycost} at angle zero.

For the derivative assertions, take the tilt by
$e_w u\Re j(z)$ at one grid point. The higher powers cost
$O(u)$ in the log weight and $O(1)$ in each derivative,
so for the torus bound we use just the linear tilt, with
mean $e_w\mu(\alpha u p^{-s-x})$ for the rotated phase at
$p\le D^A$. At $x=0$ the means of the first two derivatives
of the linear part are
\[
              -e_w T R_w(1+o(1)),\qquad
                       e_w T R_w^2(1+o(1)).
\]
This follows from $\Phi'(u)\sim T$ and replacement of
$\log p$ by $R_w$ to leading order as in \eqref{eq:mder},
also for the square. Up to $x=1/R_w$ the mean first
derivative has modulus $\gg\Ve$ by the same prime block
as in \eqref{eq:awaycost}.

An error larger than a sufficiently small fixed proportion
of $T R_w^i$, $i=1,2$, costs $\exp(-c_4 J)$ under the
linear tilt. We give the moment version needed for
\eqref{eq:test}. Remove primes $p\le\epsilon D$ by absolute
summation, at cost $O(\epsilon^{1-s}T R_w^i)$ for small
fixed $\epsilon$ and $D$ sufficiently large. On the rest,
the squared bounds for the terms sum to
$O_\epsilon((T/u)R_w^{2i})$. Thus the $2l$ norm of the
centred sum is $\ll_\epsilon\sqrt{lT/u}\,R_w^i$ by the
exponential estimate of Section~\ref{sec:conditioning}.
Take $l=\lfloor c_5 J\rfloor$ with $c_5$ sufficiently
small. For $W_0$ take the $2l$th power of the modulus of
this sum divided by the allowed error after removing the
small primes. Its tilted expectation is at most
$\exp(-c_4 J)$. Under the original law the $4l$ norm of
the sum with the same centring is $O_\epsilon(T R_w^i)$
by the same moment argument and the estimate of the
deterministic mean. Hence $\norm{W_0}_{2,\T}\le\exp(O(J))$,
even though a supremum bound on this weight would be
too large. The indices and absolute coefficient sum are
$\exp(O(J\log D))$. Thus \eqref{eq:test} applies and
\eqref{eq:realprice} again covers the stated probability,
even after summing over the grid. The argument works
directly on the torus as well, with the same truncation
by \eqref{eq:torus} or the multinomial estimate on
successive blocks.
\end{proof}

\subsection{How many times can the value return?}
For $0<q\le q_1$ with $q_1$ small and fixed, the set
\begin{equation}\label{eq:cover}
       \{v\in[-2,2]: |D_+(\ii v)/w-1|\le q\}
\end{equation}
can be covered, on the good cells, by
$O(1+\sqrt{qT})$ intervals of length $O(q/\Ve)$.
Indeed take $C_0=2$ in Lemma~\ref{lem:return}. By
\eqref{eq:relgood} with $K$ fixed in advance, one can
choose $c_1$ so small that the bounds in \eqref{eq:curvature},
with $1/4$ replaced by $1/2$ and $1/2$ by $1/4$, persist
on the whole interval containing the visits. On that interval
$e_w\Re g_t(\ii v)$ has second derivative in $v$ at most
$-T R_w^2/4$. Thus the part within $O(q)$ of $T$ lies in
at most two intervals of length $O(\sqrt{q/T}/R_w)$ each.
On each side of a maximum, a displacement of length $h$
in the decreasing direction changes the value by at least
$T R_w^2 h^2/8$. Meanwhile $\Im g_t(\ii v)$ is strictly
monotone with speed comparable to $\Ve$. Its total change
on each interval is $O(\sqrt{qT})$, and it must come
within $O(q)$ of the prescribed argument modulo $2\pi$.
Counting the multiples of $2\pi$ gives the covering.
The same reasoning applies on product cells.

\section{The cofactor price on a cell with a visit}
\label{sec:prices}

For the second moment price in \eqref{eq:exactprice} we
need the gain $R_w^\alpha$ towards infinity, but the gain
must disappear towards zero. This is a statement about
a common supremum near a visit, since the ordinate of a
root and the ordinate of a close approach on the line can
be different.

Let $\cV$ be the event that \eqref{eq:cover} is nonempty
at $q=q_1$. On the cells retained so far, with a further
exception of probability $O(\exp(-J-Ku))$ as in
Section~\ref{sec:returns}, we have
\begin{equation}\label{eq:cellprice}
        \Prt\{\text{retained cell},\ \cV,\ Q\ge v\}
                        \ll E/v^2,\qquad 0<v\le q_0 .
\end{equation}
For $r>1$ this is \eqref{eq:Qprice} since $R=R_w+O(1)$.
Suppose $r<1$. At a visit with displacement $\ii v_0$,
$|v_0|\le2$, we have
\[
                    -\Re g_t(\ii v_0)\ge T-O(1).
\]
Use the two tests of Lemma~\ref{lem:forced} at this point
with $l=0$ and with $D,u$ in place of $B,k$ in
\eqref{eq:sprime} and the thresholds. In particular
$m_p=-\mu(\alpha u p^{-s})$. Keep the cutoff $A_0$ of
\eqref{eq:cut} with the original $R=\log B$, since
$\log A_0\asymp R_w\log R_w$ and the tail estimate
of Proposition~\ref{prop:rapid} uses this cutoff.

To check the change of parameters in the tests, the cost
in the one-point estimate \eqref{eq:tilted} followed by
\eqref{eq:positive} is now
\[
                      \exp(\Phi(u)-uT+O(u))=\exp(-J+O(u)).
\]
The test powers are $O(u)$, their log absolute coefficient
sums are $O(uR_w)=o(J)$ and the log indices are
$O(uR_w\log R_w)=o(D)$. The smallest-prime estimate uses
$D^{\kappa(1+s-s')}=o(u)$ in the notation of
\eqref{eq:sprime}. For the second test the root of the
moment is $O(\sqrt{u/D^\kappa})$ before addition of the
mean error, with $x=0$. Choose the same small exponent
$\xi_0$ as in that proof. The saving in \eqref{eq:weightedtilt}
can therefore be any fixed multiple of $u$ in the
logarithm, by increasing the first threshold and fixing
the powers as there. The frequency and position grids
cost $\exp(o(u))$. This proves both tests simultaneously
at all such visits with the required exceptional probability.

The estimates of Sections~\ref{sec:model} and~\ref{sec:replacement}
now apply with a bounded right side in \eqref{eq:Wforced}.
We explain why they give a supremum on the whole cell,
even given the tests only at one point. Use $v=t+v_0$
in the cofactor phases, and replace the real argument $x$
in the sum there by $z-\ii v_0$. Indeed
\[
   f_t(mp)(X/(mp))^z
         =X^{\ii v_0} f_v(mp)(X/(mp))^{z-\ii v_0}.
\]
In \eqref{eq:replacement} the extra imaginary part shifts
a Mellin frequency by a bounded amount, leaving the proof
unchanged with a fixed enlargement of the cutoff on the
integral. In the error majorant of \eqref{eq:E1} the
supremum over prime sums allows bounded imaginary
displacements and either sign of $x$ near zero.
In \eqref{eq:mainmodel} use the complex estimate
\eqref{eq:weightedmodel} with larger fixed bounds on the
imaginary part as necessary. The ordinate $v-t$ in the
prime sum was already allowed to vary independently of
this complex argument. Take $|\Re z|\le\gamma$ in the
supremum, with $2\gamma<1-s$ as before. The two summations
in \eqref{eq:Ed}--\eqref{eq:E2} are unchanged.

Consequently the supremum of the part with $m\le A_0$,
before division by $r$, is bounded on the event in question
by a variable of $L^2$ norm $O(\e^{-H/2})$ defined on
all cells. For the rest use Proposition~\ref{prop:rapid}
at amplitude $rv/2$. Since $M=1$ and $G_0=1$ in this case,
$\e^{-H}/r^2=E$. This proves \eqref{eq:cellprice}.

\section{Separating the two contributions at the relative threshold}
\label{sec:boundary}

We count on cells $|\Im z|\le1$ in displacement from
$s+\ii t$, using the estimates with their stated margins.
As usual we take $b$ bounded by using absolute convergence
on the far right. We work on the retained cells. All
discarded cells together contribute $o(\cD_b(w))$ per unit
height even with the general count $O(L)$.

\subsection{Extra points close to the line}
For each cell put $q=\max(d,Q)$ with $d$ from
\eqref{eq:exactprice}. First consider the points in
\begin{equation}\label{eq:relstrip}
                            0\le x\le q/\Ve .
\end{equation}
At the corresponding ordinate on the line the relative
distance from $w$ of the slow section is $\le C q$ by
\eqref{eq:relativepart} and the bound on the logarithmic
derivative in \eqref{eq:relgood}. This holds also throughout
an ordinate interval of length $q/\Ve$ meeting such a root.
Choose $q_0$ small enough for $C q\le q_1$.

Each such interval has $O(Lq/\Ve)$ points in
\eqref{eq:relstrip}. To prove this, start at a corresponding
point on the line. There $|D_+'/w|\asymp\Ve$ by
\eqref{eq:curvature}. On a disc of radius $C' q/\Ve$
the second derivative of $D_+/w$ is $O(\Ve^2)$ by
\eqref{eq:relgood}, for any fixed $C'$ and $q_0$
sufficiently small. At real displacement $C''q/\Ve$
with $C''$ large and then $q_0$ small we therefore have
$|D_+/w-1|\gg q$. The rapidly varying term is negligible
there since $Lq/\Ve\ge Ld/\Ve\to\infty$. On a disc about
that point of radius $4C''q/\Ve$, the full left side in
\eqref{eq:relativepart} is at most
$C q\exp(C Lq/\Ve)$ in modulus. Take $C'$ large enough
to include this disc. Jensen at half the radius gives
the result. The common factor $q$ cancels, which matters
when $L/D$ grows slowly.

If $Q\le d$, divide the cell into pieces of length $d/\Ve$,
extending the ends. Every piece containing a root of
\eqref{eq:relstrip} lies in the visit set at tolerance $C d$.
Thus its contribution summed over the pieces and averaged
over $t$ is at most
\[
                       C Ld^2(u/T)\e^{-J}
\]
by \eqref{eq:micro} and integration in the ordinate, using
$d\sim a_1^{-1/3}d_c$. At a fixed ordinate the initial
interval in the height estimate is simply translated.
If $Q>d$, split into dyadic classes $Q\asymp 2^j d$.
By \eqref{eq:cover} at most $O(1+\sqrt{2^j dT})$ pieces
of length comparable to $2^j d/\Ve$ are needed, and
$\cV$ is necessary. Therefore \eqref{eq:cellprice} gives
a mean count from these classes of at most
\begin{equation}\label{eq:sumreturns}
 C\sum_{j\ge0}\frac{E}{(2^j d)^2}
           \frac{L\,2^j d}{\Ve}(1+\sqrt{2^j dT})
                         \ll\frac{LE}{\Ve d}
\end{equation}
since $dT\to0$. In both cases \eqref{eq:balrel} gives
$O(a_1^{-2/3}\cD_b(w))$ per unit height.

\subsection{An upper bound for the interior with leading constant one}
At $x\ge q/\Ve$ the error in replacing the left side
of \eqref{eq:relativepart} by $D_+/w-1$ is $o(1/u)$
and the error in the derivative is $o(\Ve)$. Indeed
\[
     u q\e^{-Lq/\Ve}
            =\frac{u\Ve}{L}\frac{Lq}{\Ve}\e^{-Lq/\Ve},
       \qquad u\Ve/L\to0,\qquad Lq/\Ve\to\infty ,
\]
and the derivative costs at most a constant times $L$.
Use \eqref{eq:Caway} with margins beyond the small
rectangle. By Lemma~\ref{lem:return}(ii), every root here
has displacement $x\le1/R_w$ and $|D_+'/w|\gg\Ve$.
The second derivative of $D_+/w$ is $O(\Ve^2)$ on a
disc of radius $\ell$ around it by \eqref{eq:relgood}.
Hence the slow equation has a root within $o(\ell)$,
by comparison with the linear term on a circle of radius
$\epsilon\ell$ for every fixed small $\epsilon>0$.

No two roots on this part of the same cell can give the
same slow root. Their distance would be $o(\ell)$, so
the slow derivative would vary by $o(\Ve)$ on the segment
joining them and the derivative error is uniformly $o(\Ve)$
on that segment. The projection of the full change on
the direction given by the initial linear term cannot
vanish. The same derivative bound gives simplicity. Thus
the interior count is at most the slow count on a rectangle
enlarged by $o(\ell)$ on all sides. Integrate in $t$ and
divide by the cell height. The endpoint error is $O(L)$
in total. At the right edge one can use any slightly larger
fixed strip, whose limiting density has the same equivalent
by \eqref{eq:density}. At the left use
Proposition~\ref{prop:slow} with $\rho=-\epsilon$ and let
$\epsilon$ decrease. We get at most
$(1+o(1))Y\cD_b(w)$ points in this contribution. The upper
bound of \eqref{eq:relexcess} follows.

\subsection{A lower bound in every interval}
Fix $0<\rho_1<\rho_2<\infty$. Each slow root at
$x\in[\rho_1,\rho_2]\ell$ gives a visit on the line
at tolerance $C_{\rho_2}/u$ by \eqref{eq:relgood}.
There are $O_{\rho_2}(1)$ such roots per retained cell.
In fact \eqref{eq:cover} needs only a bounded number of
intervals of length $O_{\rho_2}(\ell)$ since $T/u\to0$.
On each resulting rectangle the derivative of $D_+/w$
at a root has modulus $\gg\Ve$ and varies by $o(\Ve)$.
Thus a rectangle contains at most one root.

By \eqref{eq:cellprice} the mean number of these slow
roots on retained cells with $Q>d$ is at most
\[
                O_{\rho_2}(E/d^2)
                     =O_{\rho_2}(\e^{-J}u R_w d)
                     =o(\cD_b(w)).
\]
The discarded cells are negligible as for the full count.
On the other cells $Q\le d=o(1/u)$. Each slow root gives
a root of the full equation by Rouch\'e on a circle of
radius $\rho'\ell$ for a small fixed $0<\rho'<\rho_1/2$.
Indeed the slow difference has modulus $\gg\rho'/u$ on
the circle by the same derivative estimates. The circles
are disjoint by the derivative bound on distances
$O_{\rho_2}(\ell)$ from a root. Integrate as before, with
an extra margin $O(\ell)$ in the ordinate for the full
count. Proposition~\ref{prop:slow} gives at least
\[
              (\e^{-\rho_1}-\e^{-\rho_2}+o(1))Y\cD_b(w)
\]
points. Let $\rho_1$ decrease to zero and $\rho_2$ increase
to infinity. We have proved, uniformly in the phases and
origin, a lower bound $(1-o(1))Y\cD_b(w)$. It still holds
after omission of any strip $0\le x\le C/L$ for fixed
$C$, since $1/L=o(\ell)$.

\section{Realizing the relative surplus}\label{sec:realizerel}

It remains to realize the second contribution on a single
interval. We have to choose the small primes in a way
consistent with the specified value, before making the
choices at the last primes.

\subsection{Visits and the phases at small primes}
Take the product on the line and ask for
\[
                      5d/4<|G(s)/w-1|<7d/4 .
\]
The part in the branch of $z_w$ has probability
$\gg d^2(u/T)\e^{-J}$. Indeed its area in the log plane
is comparable to $d^2$, the tilted density there is
asymptotic to $C_s^*u/T$ by Section~\ref{sec:block},
and $u d\to0$ permits removal of the tilt with relative
error $o(1)$ after the factor $\e^{-J}$.
We may require the good geometry on the cell around
this ordinate from Lemma~\ref{lem:return}. The exceptional
probability can be made negligible on this scale since
$\log(1/d)=O(u)$.

When $r>1$ put $D_0=D^\eta$ for a fixed small $0<\eta<1$.
We can also require
\begin{equation}\label{eq:arcsrel}
            |\arg U_p|\le 1/(10\log(2D_0))\qquad (p\le D_0).
\end{equation}
In fact the direction of the maximizing parameter is
within $O(1/T)$ of the positive real axis by the bound
on its variation after \eqref{eq:transverse}. The maximizing
angle at each individual prime is then $O(1/T)$ uniformly,
by the bound on the turning of the tangent before
\eqref{eq:localtilt}. Under the tilt the probability of
failure of \eqref{eq:arcsrel} is at most
\[
        C D_0\sqrt u\exp\{-c u D_0^{-s}/(\log(2D_0))^2\}
                                      =o(1)
\]
by \eqref{eq:angtail}. To compare this with the probability
of a very small disc, condition outside a block of primes
between $D$ and $2D$. Its density is $O(u/T)$, and the
failure is measurable outside the block. Thus the loss
on the visit under the tilt is $o(d^2 u/T)$, sufficient
even for our smallest $d$. This argument does not require
the unconditional probability of failure under the tilt
to be smaller than the area of the disc.

\subsection{Selecting and using the centres}
Reserve $X/2<p\le X$ if $r<1$, and $X/D_0<p\le X$ if
$r>1$. Complete all phases independently to compare the
sum without the reserved primes to $G$ as in
Section~\ref{sec:visits}. Every missed index is larger
than $X^{1-o(1)}$, so the error on a fixed compact cell
is bounded by a negative power of $X$ off an event of
probability bounded by another negative power. This holds
for the derivative too, and even after division by $w$,
since $T=o(L)$. It is sufficient for the probability
of our visits and much smaller than $d$. At an ordinate $v$
in the interval, the conditions above use the phases
rotated by $p^{-\ii v}$.

By integration over $v$ away from the endpoints we can
choose one realization with length
$\gg Y d^2(u/T)\e^{-J}$ of successful visits. Each gives
relative distance between $d$ and $2d$ in the sum without
the reserved primes. Within any unit interval the length
of successful visits is $O(d/\Ve)$, since one success
supplies the good geometry on the interval for the same
completed product. Use \eqref{eq:cover} for this product
and $dT\to0$. The reserved phases of that completion can
now be forgotten. On a disc of radius $c d/\Ve$ about
each successful ordinate the relative slow distance in
the restricted sum remains comparable to $d$, and the
derivative divided by $w$ is $O(\Ve)$. This follows by
the compact comparison and \eqref{eq:relgood} for the
product with $c$ sufficiently small.

Keeping one class of unit intervals modulo three, we
have $\gg Y d u R_w\e^{-J}$ separated centres. Take
\[
                         \left\lfloor c_*YE/d^2\right\rfloor
\]
of them for a small fixed $c_*>0$, possible by
\eqref{eq:exactprice}. The quantity inside the floor tends
to infinity since $Y=X^{2-2s+o(1)}$ and $J=o(L)$.
Apply Lemma~\ref{lem:align} with weights 1, normalization
by $w$ and parameter $\sqrt{YE}$. For $r<1$ use the
last-prime sums of Section~\ref{sec:visits} divided by $w$.
For $r>1$ use the sums with cofactors in
Section~\ref{sec:large}, including the fixed rotation
$M/w$. The two hypotheses follow exactly from the bounds
there since $\log D_0\asymp R_w$ and \eqref{eq:arcsrel}
gives real parts at least $1/2$ for the cofactor phases
at the chosen centres.

Thus a fixed positive fraction of the centres have
relative rapidly varying amplitude comparable to
$c_*^{-1/2}d$ with the derivative of the coefficient
bounded on a fixed disc at the same scale. For $c_*$
sufficiently small the quotient in \eqref{eq:local} then
has modulus between 2 and a fixed constant on the discs
of radius $c d/\Ve$. Its logarithmic derivative is
$O(\Ve/d)=o(L)$ by \eqref{eq:relbalance}. This gives
$\gg Ld/\Ve$ simple points per retained centre at
displacements in $(0,C/L)$. A single translation realizes
all these points. Their number is
\[
                  \gg \frac{YLE}{\Ve d}
                        \asymp Y a_1^{-2/3}\cD_b(w).
\]
The lower estimate of Section~\ref{sec:boundary} on the
very same interval, with that strip removed, now proves
the lower bound in \eqref{eq:relexcess}.

\subsection{From a fixed ratio to the equivalence}
If $Y/\Xrel\to\infty$, partition into intervals with lengths
between $a_1\Xrel$ and $2a_1\Xrel$ for a large fixed $a_1$.
The preceding bounds are uniform over that compact interval
of ratios by extraction, with constants independent of $a_1$.
Add them and let $a_1$ tend to infinity. This proves uniform
relative convergence. On a subsequence where the ratio
tends to a finite positive number, \eqref{eq:relexcess}
precludes relative convergence even for the supremum.
If the ratio tends to zero, for every fixed $a_1>0$ use
\[
       Z(w;a_1\Xrel)\le\lceil a_1\Xrel/Y\rceil Z(w;Y).
\]
Using the lower bound and then letting $a_1$ decrease shows
that $Z(w;Y)/(Y\cD_b(w))$ tends to infinity on this subsequence.
This completes Theorem~\ref{thm:relative}.

\subsection{Questions at the transitions}
At the first length, \eqref{eq:boundarylaw} expresses
the displacement through the joint law of two amplitudes.
A description of the attainable laws could help determine
the best constant for saturation. At the second length
we have bounds for the surplus, leaving open its precise
coefficient. A further problem is to follow the change
from the many speeds of Section~\ref{sec:visits} to the
concentrated speed in \eqref{eq:curvature} for targets
moving so slowly that $(\log L)/u$ becomes unbounded.
At zero, pushing the depth estimate much beyond
$H\log H\ll L$ would require a comparison able to use
longer tests than in \eqref{eq:transfer}, or a different
way of obtaining the requisite large deviations.

\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, searched the
literature, wrote the manuscript and prepared the sources.
Lean was used for finite moment inequalities in the choice
of common phases, a weighted selection bound, a duration
estimate for a concave arc, an angular comparison and algebraic
identities for the thresholds. It also checked the criterion
for choosing a smoothed cutoff and the limit of the
horizontal displacement given the local Taylor equation
and its analytic estimates. Computations checked
coefficient identities for finite sections and compared
two evaluations of cumulants for finite Euler products.
The analytic estimates, distributional limits and point
counts are written proofs. No independent review or human
verification is claimed.

\phantomsection

\end{document}